\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{darkblue}{rgb}{0,0,0.7}
\definecolor{darkred}{rgb}{0.68,0,0}
\definecolor{darkgreen}{rgb}{0,0.38,0}
\usepackage[colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdfencoding=auto,bookmarksnumbered=true,
 pdftitle={A finite roadmap to the 1/3--2/3 Conjecture},
 pdfauthor={Minhao Bai and Swee Hong Chan}]{hyperref}
\newcommand{\defnb}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defna}[1]{\emph{\color{darkred}#1}}
\newcommand{\defng}[1]{\emph{\color{darkgreen}#1}}
\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{conj}{Conjecture}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\Eb}{\mathbf{E}}
\newcommand{\Pb}{{\text{\bf P}}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\inc}{\parallel}
\newcommand{\bef}{\mathrel{\triangleleft}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ve}{\varepsilon}
\newcommand{\ep}{\varepsilon}
\DeclareMathOperator{\Max}{Max}
\DeclareMathOperator{\Min}{Min}
\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}
\title[A finite roadmap to the $1/3$--$2/3$ Conjecture]{A finite roadmap to the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture }

\begin{document}

	\author[Minhao Bai]{Minhao Bai}
\address[Minhao Bai]{Department of Mathematics, Rutgers University, Piscataway, NJ 08854.}
	\email{\texttt{mhbai@math.rutgers.edu}}

	\author[Swee Hong Chan]{Swee Hong Chan}
	\address[Swee Hong Chan]{Department of Mathematics, Rutgers University, Piscataway, NJ 08854.}
	\email{\texttt{sweehong.chan@math.rutgers.edu}}

	\date{\today}



	\begin{abstract}
The $\frac{1}{3}$--$\frac{2}{3}$ Conjecture asserts that every finite
poset that is not a chain contains two elements $x$ and $y$ such that
$x$ precedes $y$ in at least one third and at most two thirds of its
linear extensions.
We present an algorithm that produces a proof of the conjecture in finite time, provided that a slightly stronger version of the conjecture holds for a large but finite family of posets.
As evidence that this approach may lead to a resolution of the conjecture, we also report two results due to ChatGPT. The first establishes the stronger conjecture for posets of width at most \(5\), and the second for posets of width at least \(30\). We claim no credit for either of these two results. We have chosen to share them on Hexagonmath because we believe they are of interest to the mathematical community.
The present version of this paper was written with the aid of AI. A unified human-digested exposition of this work  with  hexagon:2612.02085   is forthcoming.

	\end{abstract}

	\maketitle

	\section{Introduction}\label{s:proof-crit-simp}

	\smallskip

	\subsection{Background}\label{ss:intro-back}
	Let \. $P:=(X,\prec)$ \. be a finite poset, where $X$ is a finite set of size $n:=|P|:=|X|$, and
	\. $\prec$ \. is a partial order on~$X$. We write $[n]:=\{1,\ldots,n\}$.
	A \defnb{linear extension} of $P$ is a bijection $f:X \to [n]$ that is order preserving:
	\. $x \prec y$ \. in $P$ implies $f(x)<f(y)$ for all $x,y \in X$.
	Let $\cE(P)$ denote the set of linear extensions of~$P$.

	\begin{conj}[{\rm \defnb{$\frac{1}{3}$--$\frac{2}{3}$ \. Conjecture}}{}] \label{conj:1323}
		Let \. $P:=(X,\prec)$ \. be a finite poset that is not a chain. Then there exist
		elements \ts $x,y\in X$ such that
		\begin{equation}\label{eq:conj-1323}
			\frac{1}{3} \ \leq \ \Pb[ f(x) \. < \. f(y)] \ \leq \ \frac{2}{3}\,,
		\end{equation}
		where $f$ is chosen uniformly at random from $\cE(P)$.
	\end{conj}

	The conjecture is a central open problem in order theory. It was independently proposed by
	Kislitsyn~\cite{Kis68} and Fredman~\cite{Fre75}
	in connection with sorting with partial information (see also~\cite{Lin84}).
	The conjecture has been described as ``one of the most intriguing problems in the combinatorial theory of posets''~\cite{BFT95}.
	The \defna{simplicity and elegance} of the \. $\frac{1}{3}$--$\frac{2}{3}$ \. Conjecture
	have attracted much attention, and numerous special cases of the conjecture have
	been established in the literature.
We refer to \cite[$\S$13]{CP-LE} and \cite{ACPP26}
	for an introduction to the problem, additional special cases, and further references.

In these notes, we seek to prove the conjecture, however
\defna{inelegant} the proof may be.
We draw inspiration from the computer-assisted proof of the
\defnb{Four Color Theorem} by Appel and Haken~\cite{AH77,AHK77},
which states that every planar graph admits a proper vertex
coloring with at most four colors.
The key idea of their proof was to reduce the theorem to the
\emph{finite problem} of verifying that each of $1482$
configurations satisfies a property known as \defnb{reducibility}.
Together with Koch, they carried out this verification
with the aid of computers.
We seek to emulate this strategy for the
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture, albeit with a
considerably larger number of cases to check.

	To describe our approach, we first define
the \defnb{balance constant} of a pair of elements $x,y\in X$ of a finite poset $P=(X,\prec)$ by
\[ \delta(P;x,y) \ := \ \min \big \{ \. \Pb[f(x) < f(y)], \, \Pb[f(y) < f(x)] \. \big \}, \]
and that of the poset itself by
\[\delta(P) \ := \ \max_{{x,y\in X,\ x\neq y}} \. \delta(P;x,y).
\]
	In this notation, the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture asserts
that $\delta(P)\geq 1/3$ for every finite poset $P$ that is not a chain.

\medskip

\subsection{Finite reduction approach}
We begin by dividing the problem into cases according to the
\defnb{width} $w(P)$ of the poset~$P$. Recall that an antichain
in~$P$ is a set of pairwise incomparable elements and that $w(P)$
is the maximum size of such a set.
More than 40 years ago, Linial~\cite{Lin84} gave an elegant proof of the \(\frac{1}{3}\)--\(\frac{2}{3}\) Conjecture for posets of width two.

\smallskip

\begin{thm}[\defna{Width two case}~\cite{Lin84}]\label{fr:two}
For every finite poset $P$ with width $w(P)=2$,
\[\delta(P) \ \geq \ \frac{1}{3}. \]
\end{thm}

\smallskip

At the other extreme, Aires--Chan--Pak--Panova~\cite[Thm~1.4]{ACPP26}
recently proved it for posets of width greater than $6 \times 10^{410}$.
These results leave only finitely many widths to consider.
However, even for a fixed width, there are infinitely many pairwise
nonisomorphic posets of that width.
The following result allows us to reduce the conjecture to the
\emph{finite problem} of checking that each of a finite
(albeit large) number of posets satisfies a certain property.

\smallskip

\begin{thm}[\defna{Finite reduction approach}]\label{t:finite-reduction}
	Let $\ve \in (0,\tfrac{1}{100}]$.
	There exists an integer $N(\ve)$ such that if
	\begin{equation}\label{eq:FR-cond}\tag{$\ve$-Hyp}
		\delta(Q) \ \geq \ \frac{1}{3}+\ve \quad \text{for every finite poset $Q$ with $w(Q)\geq 3$ and $|Q| \leq N(\ve)$},
	\end{equation}
	then
	\begin{equation*}
		\delta(P) \ \geq \ \frac{1}{3}\quad \text{for every finite poset $P$ that is not a chain}.
	\end{equation*}
\end{thm}

\smallskip

The main ingredient in the proof of Theorem~\ref{t:finite-reduction}
is what we call the \defnb{salami lemma}. Suppose that $P$ is
a counterexample to the conjecture, so that $\delta(P)<\tfrac{1}{3}$.
The idea is to trim $P$, slice by slice, until we obtain a poset
$Q$ of the same width with at most $N(\ve)$ elements.
The key is to choose our cuts so as to avoid creating a
 better balanced pair that increase the balance constant by more than $\ve$. We show that such a cut
is always possible as long as more than $N(\ve)$ elements remain.
Moreover, the cost of these cuts does not accumulate.
Thus, the resulting poset $Q$ satisfies
$\delta(Q) \. \leq \. \delta(P)+\ve \. < \. \tfrac{1}{3}+\ve$.
Since $w(P)=w(Q)\geq 3$, this contradicts~\eqref{eq:FR-cond},
as desired.

The constant $N(\ep)$ in
Theorem~\ref{t:finite-reduction} is computable but extremely large.
For $\ep=\tfrac{1}{1\,500\,000}$ (a choice that will become clear
shortly) it can be shown that
$N(\ep) < 2^{2^{10^{106}}}$.
To put this bound in perspective, even its base-two logarithm
taken twice far exceeds the estimated number of atoms in the
observable universe, which is of the order of
$10^{78}$~\cite[p.~10]{Sil05}.
It seems unlikely that an exhaustive verification up to this
bound will be completed in our lifetime.
We therefore turn to two complementary approaches.
These two approaches were discovered by AI, and the authors claim no credit for their discovery.

\medskip

\subsection{Initial segment approach}
This approach is related to the work of Fathi~\cite{Fat26} and Long~\cite{Lon26} on posets of width three.
We may assume without loss of generality that $P$ has at least two minimal elements,
since otherwise we can remove its unique minimum without changing $\delta(P)$.
To illustrate the main idea behind our approach, we begin with
a simplified branching procedure.
Note that the actual procedure used in the proof is somewhat more involved,
but the underlying principle is the same.

We perform a breadth-first search on the tree of possible
\defnb{initial segments} of a uniformly random linear
extension $f$ of $P$.
Starting from the root, we successively branch according to
the values of $f^{-1}(1),f^{-1}(2),\ldots$.
Since each newly revealed element must be minimal in the
remaining poset, every node has at most $w(P)$ children.

At each node of the tree, we condition on the event that $f$
begins with the corresponding initial segment.
This yields a collection of inequalities involving the comparison
probabilities $\Pb[f(x)<f(y)]$ for incomparable elements $x,y\in P$.
We use these inequalities as constraints in a series of
optimization problems, much in the spirit of the breakthrough
paper of Kahn and Saks~\cite{KS84}, who obtained the first
nontrivial uniform lower bound $\delta(P)\geq 3/11$ towards
the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture.
If the inequalities obtained so far suffice to establish
$\delta(P)\geq \tfrac{1}{3}+\tfrac{1}{1\,500\,000}$,
we need not explore the branch any further.
Otherwise, we extend the initial segment by one element
and repeat the procedure for each possible extension,
taking advantage of the additional inequalities thus obtained.
It turns out that, for posets of width between 3 and 5, the branching procedure
terminates after a bounded number of steps, independently of
the size of $P$. This yields the following result.

\smallskip
\begin{thm}[\defna{Initial segment approach}]\label{t:initial-segment}
For every finite poset $P$ with $w(P)\in \{3,4,5\}$,
\[ \delta(P) \ \geq \ \frac{1}{3} \. + \. \frac{1}{1\,500\,000}. \]
\end{thm}

\smallskip

Note that the number of cases grows rapidly with the width of $P$,
making this approach practical only for small widths.
Even for posets of width five, the case analysis is already far too
extensive to carry out by hand, necessitating the assistance of computers.
Thus the case of large width requires the following different approach.

\medskip

\subsection{Vanguard probability approach}
We build on the work of Aires--Kahn~\cite{AK25a}
and Aires--Chan--Pak--Panova~\cite{ACPP26} on posets of
large width.

Let $f$ be a uniformly random linear extension of $P$.
We define the \defnb{vanguard probability} $p_x$ of an element
$x$ of $P$ to be the probability that $x$ appears as soon as
all its predecessors have appeared, that is,
\[
p_x:=\Pb\left[f(x)=1+\max_{y\prec x}f(y)\right],
\]
where the maximum over the empty set is taken to be zero.
It follows from the classical antichain inequality of
Edelman--Hibi--Stanley~\cite{EHS89} and
Stachowiak~\cite{Sta89a} that there exists an element $x\in P$
with
\[
p_x\leq \frac{1}{w(P)}.
\]
Our strategy is therefore to obtain a uniform lower bound
on the vanguard probabilities under the assumption that
$\delta(P)\leq \tfrac{1}{3}+\tfrac{1}{1\,500\,000}$.
To this end, we introduce a series of increasingly refined
estimates on $p_x$, motivated by the window estimates of
Aires--Kahn~\cite{AK25a}.
This yields the following result.

\smallskip
\begin{thm}[\defna{Vanguard probability approach}]\label{t:vanguard-probability}
	For every finite poset $P$ with $w(P)\geq 30$,
	\[ \delta(P) \ \geq \ \frac{1}{3} \. + \. \frac{1}{1\,500\,000}. \]
\end{thm}

\smallskip

Arriving at the bound $p_x>1/30$ requires a delicate combination
of numerous inequalities and a series of computer-assisted
optimization problems.
Note that our earlier choice of $\ep=\tfrac{1}{1\,500\,000}$ is made
to ensure that certain numerical inequalities in the proof of
Theorem~\ref{t:vanguard-probability} hold.

\medskip

\subsection{Concluding remarks}
In this paper, we present three approaches to the
\mbox{$\frac{1}{3}$--$\frac{2}{3}$} Conjecture.
Given the rapid advances in artificial intelligence, it seems
likely that the conjecture will soon be settled in full,
perhaps through a combination of the three approaches outlined
above or by an entirely different method.
In particular, the initial segment approach
(Theorem~\ref{t:initial-segment}) and the vanguard probability
approach (Theorem~\ref{t:vanguard-probability}) appear especially
well suited to computer-assisted proofs, as many of the
calculations involved are far too extensive to carry out by hand.

	Yet the question of \defna{why} a conjecture is true is often just as interesting as the question of \defna{whether} it is true.
	This is particularly so for the $\frac{1}{3}$--$\frac{2}{3}$
	Conjecture, whose charm lies in part in the \defna{simplicity and
	elegance} of the constant $1/3$.
	In this respect, perhaps the most satisfying explanation
	will instead come from the finite reduction approach
	(Theorem~\ref{t:finite-reduction}).
	For posets of width two, Linial's elegant proof~\cite{Lin84}
	offers a satisfying explanation for the bound
	$\delta(P)\geq \frac{1}{3}$.
	For posets of width at least three, perhaps what we are witnessing
	is simply an instance of the ``law of small numbers,'' even if  calling $2^{2^{10^{106}}}$
	a small number admittedly requires some imagination.
	It may simply happen that all ``small'' posets satisfy the
	conjecture with enough room to spare for the finite reduction
	theorem to take care of the rest.

Finally,
the second author feels that the following quote
may well capture his hope for a resolution of the
 $\frac{1}{3}$--$\frac{2}{3}$ Conjecture~\cite{Dum46}:
\begin{quote}
	\emph{``All human wisdom is summed up in these two words,---`Wait and hope.'\,''}
\end{quote}

	\medskip

		\subsection{Use of AI}
On September~19, 2026, the second author discovered a finite-time
algorithm for resolving the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture,
as a byproduct of several arguments that later appeared in the joint paper with Aires, Pak, and Panova~\cite{ACPP26}.
After a series of refinements and simplifications, this algorithm
eventually evolved into Theorem~\ref{t:finite-reduction} (the finite reduction approach).
AI played no role in the original discovery of the proof,
and its use in this part of the paper was limited to light editing.

	The proof of the $\frac{1}{3}$--$\frac{2}{3}$ Conjecture for
	posets of width three was originally discovered by ChatGPT 6.2
	Astra in response to a prompt from the second author on
	November~25, 2026.
	The ideas underlying this proof are remarkably similar to those
	in an independent paper by Long~\cite{Lon26}, which appeared
	on December~8, 2026.
	Building on the November~25 draft, the first
	author subsequently prompted ChatGPT 6.3 Astra, which produced
	the proof of Theorem~\ref{t:initial-segment} (the initial segment approach), establishing
	the conjecture for posets of width at most five.
Neither author claims credit for the proof of this theorem.

The vanguard probability approach
(Theorem~\ref{t:vanguard-probability}) grew out of the first
author's initial prompt to ChatGPT 6.3 Astra, asking it to
characterize the cases of equality in the
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture, namely to show that
$\delta(P)=1/3$ can occur only when $P$ is an ordinal sum
of singletons and copies of the poset $2+1$.
Although this question remains open for general posets,
ChatGPT 6.3 Astra succeeded in ruling out equality for posets
of width greater than $32$.
Upon examining the proof, the authors realized that the AI
had in fact established the stronger conclusion that
$\delta(P)>1/3$ for all such posets.
With further prompting, the AI managed to lower the width
threshold to $30$, yielding
Theorem~\ref{t:vanguard-probability}.
Neither author claims credit for the proof of this theorem.
While preparing this paper, the authors learned from Max Aires
that, building on the arguments developed here, ChatGPT 6.3
Astra had, at his prompting, further lowered the width threshold
to $22$.

The authors regret to acknowledge that they have not yet fully
verified the proofs of Theorems~\ref{t:initial-segment}
and~\ref{t:vanguard-probability}.
They intend to devote their efforts to producing fully
human-verified  versions of both proofs
as soon as possible.
We emphasize once again that neither author claims, or will
claim, credit for either theorem.

Finally, the second author considers the finite
reduction theorem (Theorem~\ref{t:finite-reduction}) a
``proof'' of the still-open
$\frac{1}{3}$--$\frac{2}{3}$ Conjecture.
Indeed, the second author is firmly convinced that
hypothesis~\eqref{eq:FR-cond} holds, which would settle
the conjecture.
Unfortunately, although the verification of this hypothesis
is a finite task, it is unlikely to be completed by brute
force within the second author's lifetime.
The second author thus resorts to
the assistance of AI, ultimately leading to
Theorems~\ref{t:initial-segment} and~\ref{t:vanguard-probability}.

		\subsection{Acknowledgements}
		We are grateful to Max Aires, Steve Heilman, Jeff Kahn,  Igor Pak, and Greta Panova for insightful discussions.
		The second author  was partially supported
		by the National Science Foundation.
The second author was granted access to the ChatGPT for Academic Researchers program and is grateful to Steven Heilman for applying to the program and making this access possible.

\subsection{Paper structure}
We begin with the finite reduction approach. In Section~\ref{fr:range},
we  reduce
Theorem~\ref{t:finite-reduction} to the salami lemma. In
Section~\ref{sec:local}, we use a coupling of linear extensions to
show that the balance constant of a pair can be approximated locally.
In Section~\ref{sec:words}, we encode posets by words and prove the
salami lemma. This completes the proof of Theorem~\ref{t:finite-reduction},
independently of the other two approaches.

The proofs of Theorems~\ref{t:initial-segment}
and~\ref{t:vanguard-probability} have a common starting point.
In Sections~\ref{sec:flow}--\ref{run}, we bound the difference between
the height of an element and its position in the height order.
We then turn to the initial segment approach. In
Sections~\ref{bounds}--\ref{rates}, we obtain a series of inequalities
for comparison and vanguard probabilities. In
Sections~\ref{records}--\ref{coverage}, we apply these inequalities
to initial segments and prove Theorem~\ref{t:initial-segment}.
In Section~\ref{sec:vanguard}, we prove Theorem~\ref{t:vanguard-probability}
by combining the displacement bound with an antichain inequality.
Section~\ref{sec:verify} describes the two computer verifications.

\section{The finite reduction approach}\label{fr:range}

Throughout the paper, $P=(X,\prec)$ is a finite poset, $n:=|P|$,
and $f$ is a uniformly random linear extension of $P$. We write
$e(P):=|\cE(P)|$, and use $\Pb$ and $\Eb$ for the corresponding
probability and expectation. We write $x\inc y$ if $x$ and $y$
are incomparable, and identify a subset of $X$ with the subposet
it induces.

\subsection{Posets of small range}
For $x\in X$, let $\pi(x)$ be the number of elements incomparable
to $x$. Following~\cite{AK25a,ACPP26}, define the \defnb{range} of $P$ by
\[
                  \pi(P):=\max_{x\in X}\pi(x).
\]

For an integer $D\ge2$ and $0<\eta<1$, let
\begin{equation}\label{eq:parameters}
  \begin{gathered}
    b:=2D,\qquad C:=\binom{2D}{D},\qquad
    r:=C\left\lceil\log_2(2/\eta)\right\rceil,\\
    H:=(r+4)b,\qquad \ell:=2H+1,\qquad
    F(D,\eta):=2\cdot 2^{b(\ell-1)}+\ell .
  \end{gathered}
\end{equation}
For fixed $D$, we have $\ell=O_D(\log(2/\eta))$, so $F(D,\eta)$ is
polynomially bounded in $1/\eta$.

\begin{lemma}[{\rm\defna{Salami lemma}}]\label{fr:salami}
Let $P$ be a finite poset with $w(P)\geq 3$ and $\pi(P)\leq D$.
Then there exists a poset $Q$ such that
\begin{equation}\label{eq:short}
 w(Q)=w(P),\quad |Q|\leq F(D,\eta),\quad \pi(Q)\leq D,
 \quad \delta(Q)\leq\delta(P)+\eta.
\end{equation}
\end{lemma}

\subsection{Posets of large range}

\begin{prop}[{\rm Consequence of~\cite[Thm.~1.4]{ACPP26} and~\cite[Thm.~1.6]{AK25b}}]\label{fr:range-lemma}
There exists an absolute integer $D_0\geq2$ such that every finite
poset $P$ with $\pi(P)>D_0$ satisfies $\delta(P)>14/39$.
\end{prop}

\begin{proof}
By the theorem of Aires--Chan--Pak--Panova, there is an
absolute constant $K$ such that
\[
            w(P)>K\quad\Longrightarrow\quad
            \delta(P)>e^{-1}-10^{-100}>\frac{14}{39}.
\]
For $w(P)\leq K$, the theorem of Aires and Kahn
gives a constant $D_0\geq 2$ such that
\[
 w(P)\leq K,\quad\pi(P)>D_0
       \quad\Longrightarrow\quad
 \delta(P)>\frac12-\frac18=\frac38>\frac{14}{39}.
 \qedhere
\]
\end{proof}

As noted in~\cite[\S1.5]{ACPP26}, the constants in both results
can be made explicit. In particular, $D_0$ is computable.

\begin{example}[Why $14/39$?]\label{ex:seven}
  Let $R$ be the poset on $\{v_1,\ldots,v_7\}$ in which the incomparable
  pairs are listed in the first row below. All other pairs are ordered
  by increasing subscript. The second row gives the number of linear extensions
  in which $v_j$ precedes $v_i$.
  \[
  \begin{array}{c|rrrrrrrr}
    ij & 12&23&24&34&45&46&56&67\\ \hline
    |\{f\in\cE(R):f(v_j)<f(v_i)\}| &11&14&9&12&12&9&14&11
  \end{array}
  \]
Indeed, let $c(S)$ be the number of ways to complete an initial
segment whose set of elements is the ideal $S$. Abbreviating
$\{v_1,v_2,v_3\}$ to $123$, and similarly for other sets, we have
\[
\begin{aligned}
 c(1234)&=c(1235)=3, &c(1236)&=2, & c(124)&=c(134)=3,\\
 c(123)&=8, &c(12)&=c(13)=11, & c(14)&=6.
\end{aligned}
\]
Here we sum over the possible choices of the next minimal element.
Thus $e(R)=c(1)+c(2)=28+11=39$. The first four entries of the
second row are
\[
 c(2),\quad c(13)+c(134),\quad c(14)+c(134),\quad c(14)+2c(124),
\]
respectively. The other four follow by duality, reversing the labels.
The antichain $\{v_2,v_3,v_4\}$ and the chain partition
$\{v_1,v_3,v_5,v_7\},\{v_2,v_6\},\{v_4\}$ give $w(R)=3$. Thus
\[
                    \delta(R)=\frac{14}{39}=\frac13+\frac1{39}.
\]
\end{example}

\subsection{Approximating the infimum}
For $n\geq 3$, let
\[
 m_n:=\min_{\substack{w(P)\geq3\\ |P|\leq n}}\delta(P),
 \qquad
 m:=\inf_{w(P)\geq3}\delta(P).
\]
By definition, $m_n$ decreases to $m$. The salami lemma gives a
rate of convergence.

\begin{thm}[{\rm\defna{Finite approximation}}]\label{fr:approx}
For $0<\eta<1$, we have
\begin{equation}\label{fr:approx-bound}
 m_n-\eta\leq m\leq m_n\qquad\text{for all }n\geq F(D_0,\eta).
\end{equation}
\end{thm}

\begin{proof}[Proof of Theorem~\ref{fr:approx} assuming Lemma~\ref{fr:salami}]
Fix $n\geq F(D_0,\eta)$ and let $P$ be a poset of width at least
three. If $\pi(P)>D_0$, then Example~\ref{ex:seven} and
Proposition~\ref{fr:range-lemma} give
\[
             m_n\leq\delta(R)=\frac{14}{39}<\delta(P).
\]
Otherwise, Lemma~\ref{fr:salami} gives a poset $Q$ of the same
width on at most $n$ elements, with
\[
             m_n\leq\delta(Q)\leq\delta(P)+\eta.
\]
Taking the infimum over $P$ proves the first inequality
in~\eqref{fr:approx-bound}. The second follows from the definition of $m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:finite-reduction} assuming Theorem~\ref{fr:approx}]
It suffices to take $N(\ve)=F(D_0,\ve/2)$. Indeed, by~\eqref{eq:FR-cond},
we have $m_{N(\ve)}\geq 1/3+\ve$. Applying~\eqref{fr:approx-bound}
with $\eta=\ve/2$, we obtain
\[
               m\geq m_{N(\ve)}-\frac{\ve}{2}
                \geq\frac13+\frac{\ve}{2}.
\]
This proves the desired bound for posets of width at least three.
For posets of width two, apply Theorem~\ref{fr:two}.
\end{proof}

\section{Comparison probabilities in posets of small range}\label{sec:local}

Fix a linear extension $v_1,\ldots,v_n$ of $P$. If $\pi(P)\le D$, then
$v_i$ and $v_j$ are comparable whenever $|i-j|\ge2D$. One might hope,
therefore, to compute $\delta(P;v_i,v_j)$ for an incomparable pair by
restricting $P$ to a short interval containing the pair. This works
remarkably well. We show that the error decreases exponentially in the
distance from the pair to the ends of the interval.

There is a difficulty with using this observation to estimate $\delta(P)$.
We can approximate the balance constant of the given pair as closely as
we wish and still have a much better balanced pair at one of the two
new ends. This is precisely what happens for the Fibonacci posets,
see~\cite[\S1.3]{ACPP26}.

Instead, we look for two intervals on which the poset relations are
identical. We superimpose the intervals and delete the part in between.
The advantage is that every short interval of the resulting poset,
including one across the join, already occurred in $P$. Thus \emph{every}
pair of the new poset can be compared with a pair of the original poset.
Since we seek an upper bound on the new balance constant, this is exactly
what we need.

\subsection{The ordering of the elements}\label{sub:ordering}
Let $P=(X,\prec)$ be a finite poset with $\pi(P)\le D$, and write
$X=\{v_1,\ldots,v_n\}$, where $v_i\prec v_j$ implies $i<j$.
For example, one can order the elements by nondecreasing height
$h(x):=\Eb[f(x)]$, as in~\cite{ACPP26}. It is important here that
\emph{any} fixed linear extension will do, since the ordering we obtain
after shortening need not be the height order.

For every $f\in\cE(P)$, we have
\begin{equation}\label{eq:distance}
  |f(v_i)-i|\le D,\qquad
  v_i\inc v_j\ \Longrightarrow\ |i-j|\le 2D-1.
\end{equation}
Indeed, only elements incomparable to $v_i$ can change sides with $v_i$.
For the second inequality, suppose $i<j$. Each of the $j-i-1$ elements
strictly between $v_i$ and $v_j$ in our ordering is incomparable to at
least one of them. Since $v_i$ and $v_j$ are themselves incomparable,
we have $j-i-1\le 2(D-1)$.

Whenever we need additional elements at either end of this ordering, we
adjoin a chain below $P$ and another above $P$, both sufficiently long,
translating indices and ranks accordingly. This operation preserves the
range and all comparison probabilities in $P$. All posets considered
below are finite.

\subsection{Order ideals}
An \defnb{ideal} is a set containing every predecessor of each of its
elements. Let $X_k:=\{v_1,\ldots,v_k\}$ and $I_k:=f^{-1}([k])$, with
$X_0=I_0=\varnothing$. The possible
values of $I_k$ are exactly the order ideals of size $k$ in $P$. Denote
the family of these ideals by $\cI_k$. By~\eqref{eq:distance},
\begin{equation}\label{eq:cut}
  X_{k-D}\subseteq I_k\subseteq X_{k+D}.
\end{equation}
In particular, after deleting $X_{k-D}$, the possible values are the
$D$-element ideals of the induced poset on $X_{k+D}\setminus X_{k-D}$.
Conversely, adjoining $X_{k-D}$ to any such ideal gives an ideal of $P$,
since every predecessor has smaller index.

Let $I\in\cI_u$ and $J\in\cI_v$, where $u<v$ and $I\subset J$.
Conditioned on $I_u=I$ and $I_v=J$, the elements in positions
$u+1,\ldots,v$ form a uniform linear extension of $P[J\setminus I]$.
Indeed, any linear extension of this induced poset can be preceded by
any linear extension of $P[I]$ and followed by any linear extension of
$P[X\setminus J]$. In particular, $(I_k)$ is a Markov chain, also
when the ideal at a later time is prescribed.

\begin{lemma}\label{lem:middle}
  For every $I\in\cI_{k-D}$ and $J\in\cI_{k+D}$, we have
  \begin{equation}\label{eq:middle}
    \Pb\bigl[I_k=X_k\mid I_{k-D}=I,\,I_{k+D}=J\bigr]
    \ \ge\ \binom{2D}{D}^{-1}.
  \end{equation}
\end{lemma}

\begin{proof}
  By~\eqref{eq:cut}, we have $I\subset X_k\subset J$, so the conditioning
  event has positive probability. Write $U:=X_k\setminus I$ and
  $V:=J\setminus X_k$. For any fixed linear extensions of $P[U]$ and
  $P[V]$, there are at most $\binom{2D}{D}$ ways to interleave them.
  One of these always works, namely, placing all of $U$ before all of $V$,
  since $X_k$ is an ideal. This is exactly the interleaving for which
  $I_k=X_k$.
\end{proof}

\subsection{Coupling two linear extensions}
Let $b,C,r$ be as in~\eqref{eq:parameters} and let $\rho:=1-1/C$.
Fix an ideal $J$ at time $v$. Start two copies of the chain at time $u$
from ideals $I,I'\in\cI_u$ contained in $J$, conditioning both to end
at $J$. We claim that if $u+rb\le v$, then they can be coupled so that
\begin{equation}\label{eq:couple}
  \Pb[I_{u+rb}\ne I'_{u+rb}]\le\rho^r.
\end{equation}

To see this, first condition on the ideal at time $u+b$. By
Lemma~\ref{lem:middle}, the probability of visiting $X_{u+D}$ at time
$u+D$ is at least $1/C$, for every possible ideal at $u+b$. Averaging
over the latter gives the same lower bound for each
of the two chains conditioned to end at $J$.

Thus, with probability $1/C$ we put both chains at $X_{u+D}$. With
the remaining probability we sample from their respective residual
distributions. We fill in the intervening steps conditionally on the
chosen ideals. When the chosen ideals agree, we use the same continuation,
since both have the same terminal ideal. Otherwise we continue each chain
to time $u+b$ with its own conditional law. Repeating this construction
on $r$ successive intervals of length $b$ proves~\eqref{eq:couple}.
Reversing the linear extensions and passing to the dual poset gives the
same estimate backwards in time, with the initial ideal fixed.

\subsection{A local estimate}
We now compare two posets which agree on an interval of indices.
By this we mean that the correspondence $v_k\leftrightarrow v'_k$ is
an isomorphism of the two induced posets on the interval, after translating
indices if necessary. We use the convention on adjoining chains from
\S\ref{sub:ordering}.

\begin{lemma}[{\rm\defnb{Locality}}]\label{lem:local}
  Let $P$ and $P'$ have range at most $D$ and agree on $[i-H,i+H]$.
  Suppose that $i<j$ and $v_i\inc v_j$. Then
  \begin{equation}\label{eq:local}
    \bigl|\Pb[f(v_i)<f(v_j)]-\Pb[f'(v'_i)<f'(v'_j)]\bigr|
    \le 2\rho^r\le\eta ,
  \end{equation}
  where $f'$ is a uniform random linear extension of $P'$.
\end{lemma}

\begin{proof}
  Let
  \[
  s:=i-b,\qquad t:=i+2b,\qquad u:=s-rb,\qquad v:=t+rb.
  \]
  By~\eqref{eq:distance}, both $v_i$ and $v_j$ occur in positions
  $s+1,\ldots,t$ in every linear extension. The same holds in $P'$.

  For $I\in\cI_u$ and $J\in\cI_v$, let
  \[
  q(I,J):=\Pb\bigl[f(v_i)<f(v_j)\mid I_u=I,\,I_v=J\bigr].
  \]
  There are two useful observations about this array. First, every entry
  is defined, since $v-u\ge2D$ implies $I\subset J$ by~\eqref{eq:cut}.
  Second, the array is the same for both posets. Indeed, the ideals at
  the two ends are identified by~\eqref{eq:cut} after the fixed initial
  segments are removed. The conditional probability depends only on
  $P[J\setminus I]$, all of whose indices belong to
  \[
  [u-D+1,v+D]\ \subseteq\ [i-H,i+H].
  \]

  In any one column, the entries differ by at most $\rho^r$. To see this,
  fix $J$ and apply~\eqref{eq:couple} up to time $s$. If the ideals agree at
time $s$, we use the same continuation, so the two comparisons have
the same outcome. Similarly,
  fixing $I$ and coupling backwards up to time $t$ shows that the entries
  in any one row differ by at most $\rho^r$. Consequently,
  \[
  |q(I,J)-q(I',J')|
  \le |q(I,J)-q(I',J)|+|q(I',J)-q(I',J')|\le 2\rho^r.
  \]
  The two probabilities in~\eqref{eq:local} are averages of the entries
  of this same array, possibly with different weights. This proves the
  first inequality. The second follows from $\rho^C\le e^{-1}<1/2$
  and the choice of $r$.
\end{proof}

\section{Proof of the salami lemma}\label{sec:words}

\subsection{Encoding a poset}
Keep the notation of Section~\ref{sec:local}. Associate to $P$ a word
$W=a_1\cdots a_n$ over the alphabet $\Sigma:=2^{[b]}$ by setting
\begin{equation}\label{eq:word}
  a_i:=\{d\in[b]:i+d\le n,\ v_i\inc v_{i+d}\}.
\end{equation}
By~\eqref{eq:distance}, this word determines $P$. Indeed, for $i<j$ we have
$v_i\inc v_j$ if $j-i\in a_i$, and $v_i\prec v_j$ otherwise.
Let $\mathbf 0$ denote the empty letter. Adjoining chains to the two ends
of $P$ amounts to adding copies of $\mathbf 0$ at the two ends of $W$.

A \defnb{factor} of a word is a string of consecutive letters. Our aim is
to find a short word all of whose factors of length $\ell$ occur in $W$,
where we allow extra zeroes at either end. This condition alone would
allow us to take the all-zero word, which encodes a chain. To rule this
out we insist on keeping one particular factor.

Fix a maximum antichain $A$ of $P$. By~\eqref{eq:distance}, the
indices of any two elements of $A$ differ by less than $b$. Thus
one factor of length $\ell$ of the padded word contains all the
elements of $A$. Mark this occurrence of the factor.

\subsection{Shortening a word}
We use the usual construction of a de Bruijn graph. Take as vertices the
factors of length $\ell-1$ of the padded word $W$. Each factor of length
$\ell$ gives a directed edge from its prefix of length $\ell-1$ to its
suffix of the same length. The number of vertices is at most
\[
V:=|\Sigma|^{\ell-1}=2^{b(\ell-1)}.
\]
Reading $\mathbf 0^{\ell-1}W\mathbf 0^{\ell-1}$ gives a walk from the
all-zero vertex to itself. The marked factor gives a marked edge.
In the part of the walk before this edge, whenever
a vertex is visited twice, delete the portion between the two visits.
Do the same in the part after the marked edge. Each of the two remaining
paths has at most $V-1$ edges.

Write down the initial vertex and then the last letter of each successive
edge of the shortened walk. The resulting word $W'$ has length at most
\[
(\ell-1)+(V-1)+1+(V-1)=2V+\ell-2\le F(D,\eta).
\]
It begins and ends with $\ell-1$ zeroes and contains the marked factor.
Most importantly, every factor of length $\ell$ of $W'$ is a factor of
the padded word $W$, since it is an edge of the original walk. This
remains true upon adding any number of zeroes at either end.

\subsection{From words back to posets}
It remains to check that $W'$ encodes a poset with all the required properties.

\begin{proof}[Proof of Lemma~\ref{fr:salami}]
  Write $W'=a'_1\cdots a'_m$. Define a relation on $v'_1,\ldots,v'_m$
  by declaring, for $i<j$, that $v'_i\prec v'_j$ if $j-i\notin a'_i$,
  and $v'_i\inc v'_j$ otherwise. Since the last $\ell-1$ letters
  are zeroes and $\ell-1\ge b$, no letter refers to a position past the
  end of $W'$.

  Suppose that transitivity fails, say $v'_i\prec v'_j\prec v'_k$ and
  $v'_i\inc v'_k$. Then $k-i\le b$, so all three indices lie in a
  single factor of length $\ell$. The same failure of transitivity would
  occur in the corresponding factor of $W$, a contradiction. Thus we
  have a poset $Q$. All elements incomparable to $v'_i$ have indices in
  $[i-b,i+b]$, so the same argument gives $\pi(Q)\le D$.
  The marked factor gives $w(Q)\ge w(P)$, while any larger antichain would again
  be contained in a single factor, giving a contradiction.

  Finally, let $v'_i\inc v'_j$ in $Q$, where $i<j$. The factor of
  length $\ell=2H+1$ centered at $i$ occurs in the padded word of $P$,
  say centered at $k$. Thus the corresponding intervals agree as ordered
  lists of elements with their induced poset relations. The elements
  $v_k$ and $v_{k+j-i}$ belong to $P$ itself, since each added element
  is comparable to every other element. By Lemma~\ref{lem:local} and the
  fact that $p\mapsto\min\{p,1-p\}$ is $1$-Lipschitz, we obtain
  \[
  \delta(Q;v'_i,v'_j)
  \le \delta(P;v_k,v_{k+j-i})+\eta
  \le \delta(P)+\eta .
  \]
  Taking the maximum over all incomparable pairs in $Q$ proves~\eqref{eq:short}.
  We have applied Lemma~\ref{lem:local} only once, comparing the final
  word directly with the original word. This explains why the number
  of cuts does not enter the error term.
\end{proof}

\clearpage
\section{Heights and displacements}\label{sec:flow}
We now turn to Theorems~\ref{t:initial-segment}
and~\ref{t:vanguard-probability}. Suppose that the elements of
$P$ are listed in order of increasing expected rank. How far can
the expected rank of the $i$-th element be from $i$? For a general
poset the difference can be arbitrarily large, as the example of
an antichain shows. Under a restriction on the balance constant,
we have the following bound.

\subsection{Notation}
Set
\begin{equation}\label{eq:main}
 q:=\frac13+\frac1{1\,500\,000}=0.333334\,.
\end{equation}
All terminating decimals in the proofs denote exact rational numbers.

Following~\cite{AK25a,ACPP26}, we call $h(x):=\Eb[f(x)]$ the
\defnb{height} of $x$. Order the elements $v_1,\ldots,v_n$ by
nondecreasing height, breaking ties arbitrarily. We write $h_x=h(x)$,
and identify $v_i$ with its label $i$ when no confusion can arise.
Thus $h_i=h(v_i)$ and $p_i=p_{v_i}$. Put $h_0=0$ and $h_{n+1}=n+1$.
We will be interested in the maximum absolute \defnb{displacement}
\[
 D_*:=\max_{1\leq i\leq n}|h_i-i|\,.
\]

\begin{thm}[{\rm\defna{Bounded displacement}}]\label{geom:main}
For every finite poset $P$ with $\delta(P)\leq q$, we have
\[
                             D_*\ \leq\ 1.63932\,.
\]
\end{thm}

We prove Theorem~\ref{geom:main} in Sections~\ref{app:wait}--\ref{run}.
We first record some properties of individual ranks and their differences.

\subsection{Uniform insertion}
For $x\in X$ write $D_x=\{z:z\prec x\}$ and $U_x=\{z:x\prec z\}$.
Use the ranks $0,n+1$ for the maximum of an empty predecessor set
and the minimum of an empty successor set, respectively. Define
\[
 T_x=\max_{z\in D_x}f(z),\qquad S_x=\min_{z\in U_x}f(z),\qquad
 p_x=\Pb(f(x)=T_x+1).
\]
For a minimal point, $p_x$ is its first-place probability. We also use
\[
 h_x=\Eb f(x),\qquad w_x=\Eb(f(x)-T_x),\qquad \mu_x=1/p_x .
\]
Here $w_x$ denotes an expected \defnb{waiting time}, while $w(P)$ denotes width.

\begin{lemma}[{\rm\defnb{Uniform insertion}}]\label{lem:insert}
Erase $x$ from the random extension. Let $J_x$ be the number of slots
in the resulting list in which $x$ can legally be inserted. Then
\begin{align}
 p_x&=\Eb(1/J_x)=\frac{e(P\setminus\{x\})}{e(P)}
     =\Pb(f(x)=S_x-1),\label{eq:early}\\
 w_x&=\Eb(S_x-f(x))=(1+\Eb J_x)/2\ge(1+\mu_x)/2.\label{eq:wait}
\end{align}
For any other $y$ and integer $k\ne0$,
\begin{equation}\label{eq:cap}
            \Pb(f(y)-f(x)=k)\le\min(p_x,p_y).
\end{equation}
\end{lemma}
\begin{proof}
Conditional on the erased list, the original extension is uniform
over the $J_x$ consecutive slots between its two constraints. Each
extreme slot has probability $1/J_x$. Moreover, every extension
of $P\setminus\{x\}$ admits at least one legal slot, since every
predecessor of $x$ precedes every successor. Inserting $x$ in the
first legal slot gives exactly one extension counted by $p_x$.
This proves~\eqref{eq:early}. The distances from the two
constraints have the same conditional mean $(1+J_x)/2$. Average
and use Jensen's inequality. Each specified nonzero distance to $y$
can occur in at most one slot, giving the cap $p_x$. Erasing $y$
instead gives the other cap. All expectations here use the distribution
of the erased list induced by the original uniform extension.
\end{proof}

\section{The difference of two ranks}\label{sec:dist}

It will be useful to pass from the ranks of the elements in a random
linear extension to continuous random variables. To this end, place
independent exponential spacings of mean one along $f$, including
an initial spacing from zero and a final one to a variable ceiling $R$.
Write $Z_v$ for the time of $v$ and $u_+:=\max\{u,0\}$.

\begin{lemma}[{\rm\defnb{Exponential spacings}}]\label{lem:spacings}
The joint density of the times and the ceiling is
\[
 \frac{e^{-R}}{e(P)}\,\mathbf{1}\{0\le Z_v\le R\ (v\in X),\
                       Z_u\le Z_v\ \text{if }u\prec v\}.
\]
On translating all times so that a specified element is at zero,
the fixed floor is replaced by a variable floor $l$ and the factor
$e^{-R}$ by $e^{l-R}$.
\end{lemma}
\begin{proof}
Each of the $e(P)$ possible orderings has probability $1/e(P)$.
For a fixed ordering, the product of the exponential densities
is $e^{-R}$, and the change of variables from spacings to ordered
coordinates has determinant one. Translating the times also has
Jacobian of absolute value one, and the original ceiling is now
$R-l$.
\end{proof}

It follows that integrating the unnormalized density $e^{-R}$
over the order cone gives $e(P)$. Conditionally on the order,
the difference between any two times at rank distance $k\ge1$,
taken in increasing order, is a sum of $k$ independent exponentials.
Its density at $t>0$ is $e^{-t}t^{k-1}/(k-1)!$, by induction on
$k$ using convolution. In particular, $\Eb Z_x=h_x$.

\subsection{An upper bound on the waiting time}
We use the following special case of Pr\'ekopa's theorem.

\begin{thm}[{\rm\defna{Pr\'ekopa}~\cite{P}}]\label{thm:prekopa}
Let $\mathcal D\subseteq\mathbb R^d\times\mathbb R^k$ be convex
and let $L$ be affine and nonnegative on $\mathcal D$. Then
\[
 F(t):=\int_{\{z:(z,t)\in\mathcal D\}}e^{-L(z,t)}\,dz
\]
is log-concave, provided the integrals are finite.
\end{thm}

Here is a useful complement to~\eqref{eq:wait}.
\begin{lemma}\label{lem:upper-wait}
For every $x\in X$ we have $w_x\le\mu_x$.
\end{lemma}
\begin{proof}
Let $V$ be the time from the last predecessor of $x$ to $x$,
using the floor when $x$ is minimal. The function $S(t):=\Pb[V\ge t]$
is log-concave by Theorem~\ref{thm:prekopa},
since the condition $V\ge t$ is given by linear inequalities.
We have $S(0)=1$ and $S'(0+)=-p_x$, since only rank distance one
contributes to the density at zero. It follows that $S(t)\le e^{-p_xt}$
for $t\ge0$. Integrating gives $w_x=\Eb V\le1/p_x$, as desired.
\end{proof}

\subsection{The two tails}
\begin{thm}[{\rm\defna{Kahn--Saks inequality}~\cite[Thm.~2.5]{KS84}}]\label{thm:rank-lc}
Let $x,y$ be distinct elements of $P$ with $y\not\prec x$.
For $b_j:=\Pb[f(y)-f(x)=j]$, we have
\[
                      b_j^2\ge b_{j-1}b_{j+1}\qquad (j\ge2).
\]
\end{thm}

The sequence $(b_j)_{j\ge1}$ also has no internal zeros.
Indeed, after imposing $x\prec y$, any two linear extensions
are connected by adjacent interchanges of incomparable elements,
each of which changes the rank difference by at most one.

For incomparable points $x,y$ put
\[
 D=f(y)-f(x),\qquad d=h_y-h_x,\qquad p=\Pb(D<0),\qquad b_j=\Pb(D=j).
\]
Here $p$ denotes a comparison probability for the given pair, while
$p_x,p_y$ are the two vanguard probabilities.
A list with $x$ immediately before $y$ exists by first listing
$D_x\cup D_y$, then $x,y$. Interchange gives $b_1=b_{-1}>0$.
Write $\ell=p/b_1\ge1$ and $r=1+1/\ell$.

\begin{lemma}[{\rm\defnb{The two tails}}]\label{geom:mad}
For $j\ge1$ one has $b_j\le b_1r^{j-1}$. For every integer $j\ge0$,
\begin{equation}\label{geom:growth}
 \Pb(D\le j)\le pr^j,\qquad \Eb\pos{j-D}\le p\ell r^j .
\end{equation}
Moreover $p<1/e$ implies $d>0$.
\end{lemma}
\begin{proof}
The distribution function $F(t)$ of $Z_y-Z_x$ is log-concave
by Theorem~\ref{thm:prekopa}, applied with the additional
constraint $Z_y-Z_x\le t$.
Conditional on $D=j>0$, the difference is a sum of $j$ exponential
spacings. Thus $F(0)=p$, and for $t>0$,
\[
             F'(t)=e^{-t}\sum_{j\ge1} b_j\,t^{j-1}/(j-1)! .
\]
The two one-sided derivatives agree at zero. We have $F'(0)=b_1$ and
$F''(0+)=b_2-b_1$. The tangent inequality for $\log F$ and its
right second derivative give
\[
              F(t)\le pe^{t/\ell},\qquad p(b_2-b_1)\le b_1^2 .
\]
It follows that $b_2\le b_1r$. By Theorem~\ref{thm:rank-lc},
the ratios $b_{j+1}/b_j$ are nonincreasing as long as $b_j>0$.
Since there are no internal zeros, $b_j\le b_1r^{j-1}$ for all $j\ge1$.

Summing gives the first bound in~\eqref{geom:growth}. Conditional on $D$, the time
difference has mean $D$ and the same sign. Hence
\[
          \Eb\pos{-D}=\int_{-\infty}^0 F(t)\,dt\le p\ell .
\]
Adding $\sum_{k=0}^{j-1}\Pb(D\le k)$ gives the second bound.
Finally $F(t)\le\min(1,pe^{t/\ell})$ says that $Z_y-Z_x$ stochastically
dominates $\ell(\log(1/p)-E)$, where $E$ is exponential of mean one.
Thus $d\ge\ell(\log(1/p)-1)$.
\end{proof}

Here and through Section~\ref{run}, we
assume that $\delta(P)\leq q$ unless otherwise specified.
Since $q<1/e$, for each
incomparable pair the more likely order is the one prescribed by
the heights. Indeed, choose the names $x,y$ so that $p\le q$ and
apply Lemma~\ref{geom:mad}. In particular the heights are distinct.
Comparable pairs are already in the prescribed order. Thus the
labels $1,\ldots,n$ in order of increasing height form a linear
extension. Put $w_0=w_{n+1}=1$. For $x\inc y$ with $h_x<h_y$ set
$U_j^*:=q r^j$. For all integers $j\geq0$,
\begin{equation}\label{tails}
 \Pb(D\le j)\le U_j^*,\qquad b_{j+1}\le U_j^*/\ell,\qquad
 \Eb\pos{j-D}\le\ell U_j^*.
\end{equation}

\subsection{The spacing between heights}

For incomparable $x,y$ with $h_x<h_y$, use $D,d,p,b_j,\ell,r$
from Lemma~\ref{geom:mad}. Put
\[
 L_j(\ell)=j-q\ell(1+1/\ell)^j\quad(j\ge1),\qquad
 L_0(\ell)=2.5-q(\ell+2.5+2/\ell).
\]
The index zero denotes a separate bound.

\begin{lemma}\label{lem:one}
We have $d\ge L_j(\ell)$ for every $j\ge0$. Also
\begin{equation}\label{eq:input}
                d\ge0.49+0.0986\ell,\qquad d>0.6666 .
\end{equation}
\end{lemma}
\begin{proof}
For $j\ge1$, the inequality follows from
$d\ge j-\Eb\pos{j-D}$ and~\eqref{geom:growth}.
For $j=0$ we prove $b_2\le b_1+b_3$. From each list with $D=1$,
count legal ways to move $x$ one place earlier or $y$ one place
later by an adjacent swap. Every list with $D=2$ is reached, since
the point between $x$ and $y$ is incomparable with at least one of
them. If both moves are possible, performing both gives a list with
$D=3$ from which the original list is recovered by reversing both
moves. Thus the number of legal moves is at most the number of lists
with $D=1$ plus the number with $D=3$.

It follows that $b_2\le(1-p)/2$. Hence
\[
 \Eb D_+\ge2(1-p)-b_1+\Pb(D\ge3)
       \ge2.5(1-p)-2b_1 .
\]
Subtract $\Eb\pos{-D}\le p\ell$ and use $b_1=p/\ell$ to get $d\ge L_0(\ell)$.

For the linear bound consider the upper envelope of $L_j$ for $j\ge1$.
Each $L_j$ is concave in $\ell$, and $L_{j+1}-L_j=1-qr^j$.
Thus the envelope consists of concave arcs with endpoints $1$ and
$\ell_j=(q^{-1/j}-1)^{-1}$ for $j\ge2$. The envelope takes the value
$0.666664$ at $1$ and $j-\ell_j$ at $\ell_j$.
For real $j\ge2$ put $v=\log(1/q)/j$. Then
\[
 \frac{d\ell_j}{dj}=
 \frac{1}{\log(1/q)}\left(\frac{v}{2\sinh(v/2)}\right)^2
 \le\frac1{\log(1/q)}<\frac1{1.0986}.
\]
Consequently $j-1.0986\ell_j$ increases and its value at $2$ exceeds
$0.49$. Concavity now gives the linear bound on each arc.

Finally if $d\le0.6666$, the linear bound gives $\ell<2$.
On $[1,1.005]$, $[1.005,1.62]$, $[1.62,2]$ use $L_2,L_0,L_3$
respectively. Each is concave and exceeds $0.6666$ at both endpoints.
\end{proof}

For a comparable pair the gap is at least one. Thus $h_{i+1}-h_i
\ge0.6666$ holds throughout, including the two boundary gaps.

\section{How waiting times control the gaps}\label{app:wait}

We turn to the proof of Theorem~\ref{geom:main}.
Suppose $x\prec y$. Since $S_x\le f(y)$ and $f(x)\le T_y$,
it follows from~\eqref{eq:wait} that $h_y-h_x\ge\max(w_x,w_y)$.
What can we say when $x$ and $y$ are incomparable? For our purposes
it is important to have a bound in terms of the \emph{sum} of the
waiting times, as well as one in terms of their maximum.

\begin{prop}[{\rm\defna{Waiting times and heights}}]\label{imp:main}
Suppose $\delta(P)\le q$. If $h_x<h_y$, then
\[
 h_y-h_x\ge\max\{0.387+0.0735(w_x+w_y),\ 0.44+0.0938\max(w_x,w_y)\}.
\]
\end{prop}
When $x\prec y$, the gap is at least $\max(w_x,w_y)\ge1$,
which suffices. Assume henceforth that $x,y$ are incomparable.
Throughout this section, write $W=w_x+w_y$ and $a=b_1=p/\ell$.
By Lemmas~\ref{geom:mad} and~\ref{lem:one}, for $j\ge1$,
\begin{equation}\label{imp:growth}
 b_j\le ar^{j-1},\quad \Eb\pos{j-D}\le p\ell r^j,\quad
 d\ge\max\{L_j(\ell),L_0(\ell)\}.
\end{equation}
\subsection{Two random insertions}
For $1/2\le\theta<1$ and $s=1-\theta$ put
\[
 \Phi(t)=\theta\pos t+s\pos{-t},\qquad
 C=s\left(1-\tfrac23\sqrt{2s}\right).
\]
Take $h=j+u$ with integer $j\ge1$ and $0\le u<1$. Define
\[
 G= r^j(\ell+u)+\frac{r^{j-1}}{6\ell}
                   \big((1-u)^3+ru^3\big).
\]

Let $G_*=G-c(r^j-1-j/\ell)$ for $c$ as in the next lemma.
\begin{lemma}[{\rm\defnb{Erasing two elements}}]\label{imp:slots}
For every $0<c\le C$,
\begin{equation}\label{imp:slotineq}
 c\big(W-2-2p+a\big)\le
          pG_*+\theta(d-h)-s\big(2p+a(h-1)\big).
\end{equation}
\end{lemma}
\begin{proof}
Condition on the relative order of the elements other than $x,y$.
As $x\inc y$, neither element constrains the insertion of the
other. Each has an interval of legal slots in this shorter list.
The two intervals have numbers of slots $m\le L$ and overlap
$o$. Write
\[
 K=(m+L)/2,\qquad \varepsilon=o/(mL+o).
\]
There are $mL+o$ equally likely placements, since a common slot
allows both orders. Let $V$ be the difference of the slots if chosen
independently, with the slot for $x$ subtracted from that for $y$.
A placement using two distinct slots contributes one to $|D|$
in addition to their distance. A tie contributes $D=1$ or $D=-1$.
Conditional on the shorter list, this gives the following mixture law.
With probability $1-\varepsilon$ use $V+\operatorname{sgn}(V)$,
choosing a fair sign at zero. With probability $\varepsilon$ use
a fair sign alone. In particular
\[
 \Eb\varepsilon=a,\qquad
 \Eb\big[(1-\varepsilon)\Pb_0(V=j-1)\big]=b_j\quad(j\ge1),
\]
where the subscript zero denotes the conditional law given the shorter list.

Here the identity at $j=1$ uses the two half-contributions from
the tied placements. For either point $v$, the unconditional mean of $(S_v-T_v)/2$
is $w_v$ by~\eqref{eq:wait}. The sum of the two expected half-lengths of the intervals between
the bounding predecessor and successor in the full extension is
$(K+1)(1+\varepsilon)$ conditional on the shorter list. Indeed
the rank distance across the interval of $m$ slots is $m+1$ plus
one when the other point falls in the overlap, which has probability
$o(m+1)/(mL+o)$. The same computation applies to $L$.
Thus $W=\Eb[(K+1)(1+\varepsilon)]$.

We now bound $\Eb[(1-\varepsilon)K]$ from below. This is the
quantity which will occur when we smooth the independent slot choices.
The square of the common slots contributes zero to the conditional
mean sign. Consequently
\[
 2\big[1-(K+1)\varepsilon\big]-\Eb_0\operatorname{sgn}(D)
 \ge 2\big[1-(K+1)\varepsilon\big]
 -(1-\varepsilon)\left(1-\frac{o^2}{mL}\right)
 =\frac{(m-o)(L-o)}{mL+o}.
\]
This last fraction is at least
$\sum_{k=2}^j(\Pb_0(D=k)-\varepsilon)$.
Indeed let $C_t$ count the ordered pairs of slots with difference $t$.
Then $C_0=o$ and $\Pb_0(D=k)=C_{k-1}/(mL+o)$ for $k\ge2$.
As $t$ varies, the sequence $C_t$ rises by unit steps from zero to
$m$, stays there for $L-m+1$ terms, and falls by unit steps to zero.
Hence $\sum_{t\in\mathbb Z}(C_t-o)_+=(m-o)(L-o)$.
Since the mean sign is $1-2p$, we obtain
\begin{equation}\label{imp:sign}
 \Eb[(1-\varepsilon)K]
 =W-3+a+2\Eb[1-(K+1)\varepsilon]
 \ge W-2+a-2p+\sum_{k=2}^j (b_k-a).
\end{equation}

To estimate the loss $\Phi$, add to $V$ the sum $N$ of two independent
uniforms on $[-1/2,1/2]$. This turns the slot difference into a difference
of continuous uniforms. For any real $z$,
\[
                   \Eb_0\Phi(V+N-z)\ge CK .
\]
Indeed after centering each continuous uniform, for a fixed offset the
expectation is convex and symmetric in the two lengths, since the two
centered unit uniforms are independent and symmetric in law. Thus the
minimum for fixed sum occurs at equal lengths $K$. In that case their
difference has density $(K-|v|)_+/K^2$. Minimizing over the offset
gives the $\theta$-quantile $K(1-\sqrt{2s})$, at which integration gives
the value $CK$.

Take $z=h-1$. At fixed $V$, the increase in expected loss from adding
$N$ equals $(1-|V-z|)_+^3/6$ by the triangular density of $N$.
Only the slots $j-1,j$ contribute. Also passing from $V-z$ to $D-h$
in the first part of the mixture leaves the loss unchanged for positive
sign and increases it by $2s$ for negative sign. In the second part,
the loss is $s(h-1)$ plus $2s$ for negative sign. Therefore
\[
 \Eb\Phi(D-h)\ge c\,\Eb[(1-\varepsilon)K]
        -\frac{(1-u)^3 b_j+u^3 b_{j+1}}6
        +s\big(2p+a(h-1)\big).
\]
On the other hand, $\Eb\Phi(D-h)=\theta(d-h)+\Eb\pos{h-D}$,
and $\Eb\pos{h-D}\le p\ell+ph+\sum_{k=1}^j(h-k)b_k$.
Substitute~\eqref{imp:sign} above and move the sum involving $b_k$ to
the right in the resulting upper bound for $c(W-2+a-2p)$.
The coefficients of all $b_k$ are nonnegative. For the term $k=j$
use $u+(1-u)^3/6\ge1/6\ge c$.
Thus we may use $b_k\le ar^{k-1}$ everywhere.
With these replacements the upper bound for $\Eb\pos{h-D}$ becomes
$pr^j(\ell+u)$, and $\sum_{k=2}^j(b_k-a)$ becomes $p(r^j-1-j/\ell)$.
This gives~\eqref{imp:slotineq}.
\end{proof}

\begin{lemma}[{\rm\defnb{Erasing one element}}]\label{imp:single}
For $w=\max(w_x,w_y)$ we have
\[
 \theta s(w-1/2)\le pG+\theta(d-h)-sp .
\]
\end{lemma}
\begin{proof}
Erase the endpoint with waiting time $w$ and condition on the
remaining order. There are $k$ equally likely slots for this endpoint, with
$\Eb k=2w-1$ since $k+1$ is the full rank distance between the
bounding predecessor and successor. The variable
$V=D-\mathbf 1_{D>0}$ is uniform on $k$ consecutive integers and
\[
 \Phi(D-h)=\Phi(V-(h-1))+\mathbf{1}_{D<0}s.
\]
On averaging over the shorter lists, adding an independent uniform on
$[-1/2,1/2]$ to $V$ increases the expected loss by
at most $((1-u)^3 b_j+u^3 b_{j+1})/6$, as in the preceding argument.
Indeed at $V=j-1$ the increase is $(1/2-u)_+^2/2\le(1-u)^3/6$, and
at $V=j$ the same holds with $1-u$ in place of $u$.
The smoothed variable is uniform on an interval of length $k$.
At its $\theta$-quantile the expected loss is $\theta sk/2$, which is
the minimum over all offsets. Average and use~\eqref{imp:growth} as
in Lemma~\ref{imp:slots}.
\end{proof}

\subsection{Choosing the offset}
Rearranging~\eqref{imp:slotineq} gives
\begin{equation}\label{imp:bound}
 d\ge \frac c\theta W+I(\ell),\qquad
 I(\ell)=h-\frac1\theta\left[
 qG_*-sq\left(2+\frac{h-1}{\ell}\right)
       +c\left(2+2q-\frac q\ell\right)\right].
\end{equation}
Here we have used $p\le q$. This replacement is valid since
$G_*\ge(\ell-c)r^j+c\ge \ell+5j/6$, whereas
$s(2+(h-1)/\ell)\le 1+j/2$ and $c(2-1/\ell)>0$. Similarly Lemma~\ref{imp:single} gives
\begin{equation}\label{imp:one}
 d\ge s w+I_1(\ell),\qquad I_1(\ell)=h-s/2-q(G-s)/\theta .
\end{equation}

\subsection*{The range \texorpdfstring{$1\le\ell\le4$}{from 1 to 4}}
For each row of the table below take $\rho=0.0735\theta/c<1$
and $\rho_1=0.0938/s\le1$.
Combining~\eqref{imp:bound} and~\eqref{imp:one} with $d\ge L_k(\ell)$ gives
\begin{align*}
        d-0.0735W&\ge \rho I(\ell)+(1-\rho)L_k(\ell),\\
        d-0.0938w&\ge \rho_1 I_1(\ell)+(1-\rho_1)L_k(\ell).
\end{align*}
Both right sides are concave in $\ell$. To check this for $I$, expand
$G_*$ in powers of $1/\ell$. The coefficient of $1/\ell$ is at least
$\binom j2+ju\ge h-1$. This is at least $s(h-1)+c$, since
$h\ge1.95$, $s\le1/2$ and $c\le1/6$. The higher coefficients are
nonnegative as well. Indeed in
$(\ell+u)r^j$ the coefficient of $1/\ell^k$ for $2\le k\le j-1$
is at least $\binom j{k+1}$. This dominates $c\binom jk$ for $j\le5$.
At $k=j\ge2$ use $u+(1-u)^3/6\ge c$. The coefficient of
$1/\ell^{j+1}$ is $u^3/6$.
The last two columns give lower bounds on these expressions at both endpoints, obtained
by direct rational substitution. The listed $c$ satisfy $c\le C$
by squaring.
\[
\begin{array}{ccccccc}
 \toprule
 \text{interval}&h&\theta&c&k&d-0.0735W&d-0.0938w\\ \midrule
 {[1,1.56]}&1.95&0.68&0.149333&0&0.387450&0.440466\\
 {[1.56,1.88]}&2.375&0.765&0.127594&3&0.387079&0.447378\\
 {[1.88,1.935]}&2.675&0.81&0.111917&3&0.387187&0.458391\\
 {[1.935,2.195]}&3&0.87&0.085808&3&0.387158&0.440754\\
 {[2.195,2.31]}&3.175&0.905&0.067393&4&0.387026&0.440196\\
 {[2.31,2.53]}&3.3&0.89&0.075603&4&0.387178&0.442825\\
 {[2.53,2.845]}&3.575&0.87&0.085808&4&0.387054&0.448729\\
 {[2.845,3.345]}&4.025&0.905&0.067393&5&0.387044&0.440048\\
 {[3.345,3.915]}&4.6&0.905&0.067393&5&0.387138&0.442499\\
 {[3.915,4]}&5&0.9062&0.066715&3&0.404945&0.457672\\ \bottomrule
\end{array}
\]

For example, the first row uses $L_0$ with
$\rho=0.0735(0.68)/0.149333$ and $\rho_1=0.0938/0.32$.
The checker uses exact fractions throughout these substitutions.
Concavity ensures the same lower bounds throughout each interval.
This proves the proposition for $1\le\ell\le4$.

\subsection*{The range \texorpdfstring{$\ell\ge4$}{above 4}}
Set $h=\ell+1$, $\theta=0.9062$ and $c=0.0735\theta\le C$.
We show that
\begin{equation}\label{imp:round}
                         G\le \ell\exp(1+1/(2\ell)).
\end{equation}
Put $x=1/\ell$, so $r=1+x$. From the formula for $G$,
\[
 \log(G/\ell)=\frac{1+x}{x}\log(1+x)
      +\log(1+ux)-u\log(1+x)
      +\log\left(1+\frac{x^2((1-u)^3+ru^3)}{6r(1+ux)}\right).
\]
The first term equals
\[
 1+\frac x2-x^2\int_0^1\frac{v(1-v)}{1+vx}\,dv
 \le 1+\frac x2-\frac{x^2}{6(1+x/2)}
\]
by Jensen's inequality. Differentiating the next difference in $x$
and integrating gives
\[
 \log(1+ux)-u\log(1+x)
 \le u(1-u)\big(x-\log(1+x)\big)
 \le\frac{u(1-u)x^2}{2+x},
\]
where we used $\log(1+x)\ge2x/(2+x)$. Finally
\[
 \frac{(1-u)^3+ru^3}{r(1+ux)}
       \le\frac{(1-u)^3+u^3}{1+x/2}.
\]
After clearing denominators this follows from
$(1-u)^3(u+1/(2r))+u^3(u-1/2)\ge0$, using
$u(1-u)^3\ge u^3(1/2-u)$ if $u\le1/2$.
Use $\log(1+v)\le v$ for the last logarithm. The errors cancel
since $(1-u)^3+u^3+3u(1-u)=1$. This proves~\eqref{imp:round}.

Since $j\ge\ell\ge4$, we have
$r^j-1-j/\ell\ge r^\ell-2\ge(5/4)^4-2>0.44$.
For the first step use convexity of $r^z-1-z/\ell$ and its zeros
at $0,1$. For the second use monotonicity of $(1+1/\ell)^\ell$.
Now $qe<\theta$, and~\eqref{imp:bound} gives
\[
 d-0.0735W\ge
 1-\frac{e^{x/2}-1}{x}+\frac{3sq}{\theta}
                  -0.0735(2+2q-qx-0.44q).
\]
This decreases in $x$ because the derivative of $(e^{x/2}-1)/x$
is at least $1/8$ by its power series. At $x=1/4$ the displayed
quantity exceeds $0.391$, using $e^{1/8}<1.1332$.
Similarly~\eqref{imp:one} gives
\[
 d-0.0938 w\ge 1-\frac{e^{x/2}-1}{x}+\frac{sq}{\theta}-s/2>0.454.
\]
This finishes the proof of Proposition~\ref{imp:main}. \hfill$\square$

At the bottom and top the boundary gaps are $w_1$ and $w_n$ by
Lemma~\ref{lem:insert}. Since each waiting time is at least one,
the same two bounds remain valid on giving the artificial neighbor
waiting time one.

\section{A weighted count on an ideal}\label{displacement}

We write $\Max I$ and $\Min I$ for the sets of maximal and
minimal elements of $I$, respectively.
For an ideal $J$, let $\rho_J(S)$ denote the probability that a
uniform linear extension of $J$ ends at a member of $S$, with
$\rho_\varnothing(S)=0$. We use the following consequence of
Fishburn's inequality.

\begin{lemma}[{\rm\defnb{Deleting a maximal element}~\cite[Lem.~4.4]{H}}]\label{lem:deletion}
Let $J$ be an ideal and let $c\in\Max J$. For every
$S\subseteq J\setminus\{c\}$ we have
\[
              \rho_{J\setminus\{c\}}(S)\ge\rho_J(S).
\]
\end{lemma}

\subsection{Counting maximal elements}
We follow the weighted ideal method of Haqi~\cite[\S4]{H},
restricting attention to maximal elements.
The point is to count each maximal element only while it can still
be last in the observed ideal. In a fixed extension this interval
begins at the element itself and ends just before its first successor.

Let $I$ be a nonempty ideal of $P$ of size $m$. Put $A=\Max I$
and $U=P\setminus I$. For $a\in A$ let
$\lambda_a=e(I\setminus\{a\})/e(I)$, the probability that $a$
is last in a uniform extension of $I$ itself. This law on $\cE(I)$
can differ from the restriction of the uniform law on $\cE(P)$.
The $\lambda_a$ sum to one.

Let $J_k$ be the ideal of the first $k$ elements in a uniform extension.
Define
\[
     \Gamma_a=\sum_{k=1}^n\Eb\min\{\lambda_a,\rho_{J_k}(\{a\})\}.
\]

\begin{lemma}[{\rm\defnb{Counting maximal elements}, cf.~\cite[Thm.~4.1]{H}}]\label{geom:localized}
We have
\[
             m+1-\sum_{a\in A}\lambda_a h_a
                      \le\sum_{a\in A}\Gamma_a,\qquad
             \Gamma_a\le\min\{1,\lambda_a w_a\}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:deletion}, removing a maximal element cannot
lower the probability that a remaining element is last.
Conversely, adjoining a maximal element and including it in a
distinguished set cannot lower the probability of ending in this
set, by applying the same observation to its complement.

For every $B\subseteq A$ we claim that
\begin{equation}\label{geom:point}
         \sum_{a\in B\cap J}\lambda_a\le \rho_J(B\cup U).
\end{equation}
First delete $I\setminus J$ from $I$ in reverse linear extension order,
which cannot lower the probability of ending in $B\cap J$. Then add
$J\setminus I$ in linear extension order, which cannot lower the probability
of ending in $(B\cap J)\cup U$. If $I\cap J$ is empty the assertion
is immediate. Taking $B$ to consist of the indices with positive
summands gives
\[
 \sum_{a\in A}\pos{\lambda_a\mathbf 1_{a\in J}-\rho_J(\{a\})}
                           \le \rho_J(U).
\]
Apply this to the ideal $J_k$ of the first $k$ points of the random
extension, take expectations and sum over $k=1,\ldots,n$. Conditional
on $J_k$ the first $k$ entries are a uniform extension of $J_k$.
Thus the sum of the right sides is $n-m$, and
$\sum_k\Eb \rho_{J_k}(\{a\})=1$. The sum of
$\Eb\mathbf 1_{a\in J_k}$ is $n+1-h_a$. Finally
\[
 \sum_k\Eb\min\{\lambda_a\mathbf 1_{a\in J_k},\rho_{J_k}(\{a\})\}
                    \le\min\{1,\lambda_a w_a\}.
\]
Indeed a nonzero contribution requires $a\in\Max J_k$. The number of
such ranks is exactly the distance from $a$ to its first successor,
counting the end as $n+1$. Now expand each positive part as the
first argument minus the minimum and rearrange.
\end{proof}

\subsection{Using a label with largest displacement}
To prove Theorem~\ref{geom:main}, recall the definition of $D_*$ and put
\[
             D_* = \max_i |i-h_i|,\qquad W_* = \max_i w_i.
\]
Reversing the partial order sends label $i$ to label $n+1-i$ and
changes $i-h_i$ to its negative. It preserves $w_i$ at the corresponding
point by~\eqref{eq:wait}. Thus we may pass to the dual if necessary and
choose $m$ with $m-h_m=D_*$. Put $I=[m]$, an ideal since mean rank
increases along the order.

The choice of $m$ gives an upper bound on every partial span.
For $0\le j\le m$,
\begin{equation}\label{rank:max}
 t_j:=h_m-h_{m-j}\le j .
\end{equation}
Indeed $m-j-h_{m-j}\le D_*$. The case $j=m$ uses $h_0=0$.
For $0\le j<m$ write $u_j=w_{m-j}$.
Reindex the weights in Lemma~\ref{geom:localized} by distance from $m$,
so that $\lambda_j,\Gamma_j$ now refer to label $m-j$. Set both to zero
for labels outside $\Max I$. Since $\sum_j\lambda_j=1$, we have
\[
 m+1-\sum_{j=0}^{m-1}\lambda_j h_{m-j}
       =D_*+1+\sum_{j=0}^{m-1}\lambda_j t_j .
\]
For any $\tau\ge0$, that lemma gives
\begin{equation}\label{rank:main}
 D_*+1\le\tau+\sum_{j=0}^{m-1}F_j,\qquad
 F_j:=\Gamma_j-\lambda_j(t_j+\tau)
        \le \left(1-\frac{t_j+\tau}{u_j}\right)_+.
\end{equation}
Here and throughout, the term with $j=0$ corresponds to the
top label $m$ of the ideal, not to the artificial bottom.
The last inequality follows by maximizing
$\min(1,\lambda_j u_j)-\lambda_j(t_j+\tau)$.

\subsection{An initial bound on all waiting times}
First take $\tau=0$. If $m\le2$ we have $D_*\le1$.
For $m\ge3$ and $j\ge2$, the bound $t_j-t_{j-1}\ge0.0938 u_j$ gives
\[
 F_j\le\frac{t_j-t_{j-1}}{0.0938}\,
             \frac{(1-t_j/u_j)_+}{u_j}
     \le\frac{1}{0.3752}\int_{t_{j-1}}^{t_j}\frac{dv}{v}.
\]
Here $(1-t_j/u_j)_+/u_j\le1/(4t_j)$ by completing the square.
Only $t_j<W_*$ can contribute positively. Since $t_1>0.66$, using
$F_0,F_1\le1$ gives
\[
 D_*\le 1+\frac{\log(W_*/0.66)}{0.3752}.
\]
This also holds when $m\le2$, since $W_*\ge1$.

Choose a label $i$ with $w_i=W_*$. Add the two gap estimates on
either side of this point from Proposition~\ref{imp:main}, using the
floor or ceiling if needed. We obtain
\[
   2(0.44+0.0938W_*)\le h_{i+1}-h_{i-1}\le2+2D_*.
\]
Thus
\begin{equation}\label{eq:bootstrap}
               0.0938W_*-0.56\le D_*\le1+\frac{\log(W_*/0.66)}{0.3752}.
\end{equation}
At $W_*=200$ the left side is $18.20$, whereas the right side is
less than $1+6/0.3752<17$. The left side has larger derivative
thereafter. This proves $W_*<200$.

\section{Stopping at the first successor}\label{succ}
We have seen how the bound $\Gamma_j\leq\min\{1,\lambda_j u_j\}$
arises from counting possible last elements. What is lost in this
bound? If we know that a specified element is still to come, we can
stop the count as soon as either that element is sufficiently close
or the first successor has appeared. In general these stopping rules
give different answers. Their difference is useful to us.

Fix $1\le j<m$ with $F_j>0$ and let $a=m-j$, $b=a+1$.
Then $a\in\Max I$, so $a\inc b$. Write $D=f(b)-f(a)$,
$d=\Eb D=t_j-t_{j-1}$, $\lambda=\lambda_j$, $R=t_{j-1}+\tau$,
$p=\Pb(D<0)$, $\ell=p/\Pb(D=1)$ and $U_i^*=q(1+1/\ell)^i$.
We abbreviate $\rho_J(\{a\})$ to $\rho_J(a)$. Our aim is to bound
$F_j=\Gamma_j-\lambda(d+R)$. Set $B=f(b)-S_a$.

\begin{lemma}[{\rm\defnb{The first successor}}]\label{stop}
For any integer $i\ge0$,
\begin{equation}\label{stopbound}
 \Gamma_j-\lambda d
 \le U_i^*-\lambda\big(i-\ell U_i^*+\Eb\pos{B-i}\big).
\end{equation}
For integers $s,h\ge0$ and $N\ge1$ with $h+N\ge s+2$,
\begin{equation}\label{loss}
 \Pb(B>s)\ge 1-U_s^*-(h+N-1-s)U_s^*/\ell
                       -\frac{d-h+\ell U_h^*}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the set $J_k$ and the ordered suffix. The prefix
is uniform and the event $f(b)>k+i$ is determined. Thus
\[
 \Pb(D>i)=\sum_k\Eb[\mathbf{1}_{\{f(b)>k+i\}}\rho_{J_k}(a)].
\]
Replace $\rho_{J_k}(a)$ by $\lambda\mathbf{1}_{\{a\in\Max J_k\}}$.
The sum can drop by at most $\sum_k\Eb(\rho_{J_k}(a)-\lambda)_+
=1-\Gamma_j$. The new count, divided by $\lambda>0$, is the
expected number of integers $k$ satisfying
\[
                f(a)\le k<S_a,\qquad k<f(b)-i.
\]
It equals $\Eb\pos{D-i}-\Eb\pos{B-i}$. Use \eqref{tails} and
$\Eb\pos{D-i}=d-i+\Eb\pos{i-D}$ to get \eqref{stopbound}.

For \eqref{loss}, condition on the list with $a$ erased.
The rank $S_a$ is fixed through all legal insertions. If $b$
is after the first successor, $B$ is fixed and positive, and the
positive values of $D$ begin at $B+1$. Otherwise $B<0$ throughout,
and if positive values of $D$ occur they begin at $1$. In either
case, the positive values form an interval and each takes one slot.
Consequently, if $B\le s$ and any $D>s$ occurs, $D=s+1$ occurs.
It follows by counting slots and then averaging that
\[
 \Pb(s<D<h+N,\ B\le s)\le(h+N-1-s)\Pb(D=s+1).
\]
Since $\{B>s\}$, $\{s<D<h+N,\ B\le s\}$ and $\{D\ge h+N\}$
cover $\{D>s\}$, the union bound gives
\[
 \Pb(D>s)\le\Pb(B>s)+(h+N-1-s)\Pb(D=s+1)
                 +\frac{\Eb\pos{D-h}}{N}.
\]
Apply \eqref{tails} to obtain \eqref{loss}.
\end{proof}

In \eqref{stopbound} we may replace $\Eb\pos{B-i}$ by a finite
sum of nonnegative lower bounds for $\Pb(B>s)$ with distinct
$s\ge i$. Counting all ranks up to $f(b)-i$ even after $S_a$
would lose precisely the term that this sum estimates.

\section{Proof of Theorem~\ref{geom:main}}\label{run}

\subsection{The three estimates}
We are now ready to bound the sum in~\eqref{rank:main}. Throughout
this section a \defnb{pass} takes as input an upper bound $W$ on the
largest waiting time $W_*$ and returns an upper bound $M$ on
$\sum_{j=0}^{m-1}(F_j)_+$. Thus, by~\eqref{rank:main}
and~\eqref{eq:bootstrap},
\begin{equation}\label{eq:feedback}
 D_*\leq M+\tau-1\,,\qquad W_*\leq\frac{D_*+0.56}{0.0938}\,.
\end{equation}
The parameters $b,\varepsilon$ in the table specify the mesh for
waiting times and heights, respectively.
\begin{equation}\label{eq:passes}
\begin{array}{c|rrrr|rr}
\toprule
 &W&\tau&b&\varepsilon&10^5 M&D_*\text{ at most}\\
\midrule
 {\rm I}&200&0.625&0.100&0.01000&336826&2.99326\\
 {\rm II}&38&0.485&0.020&0.00334&221822&1.70322\\
 {\rm III}&26&0.485&0.020&0.00334&215432&1.63932\\
\bottomrule
\end{array}
\end{equation}
Here and below, the numbers in the last two columns are upper bounds
on the indicated quantities. In particular, the entries in the table
need not be attained by a poset.

Let us explain the reason for the first pass. At this stage we only
know that $W_*<200$. Even the crude estimate in~\eqref{rank:main}
allows us to get $D_*<3$. Thus, for \emph{every} pair of successive
heights, and for the parameter $\ell$ when the pair is incomparable,
\begin{equation}\label{eq:box}
   d\leq1+2D_*<7,\qquad
   \ell\leq\frac{d-0.49}{0.0986}<67.
\end{equation}
This makes it convenient to use the more precise estimate from
Lemma~\ref{stop} in the next two passes. By~\eqref{eq:feedback},
the first line of~\eqref{eq:passes} gives $W_*<38$, and the second
gives $W_*<26$. The last line proves Theorem~\ref{geom:main}.
It remains to justify the finite calculation giving the column $10^5M$.

\subsection{The recurrence}\label{ss:states}
We describe the recurrence first, postponing the evaluation of
one summand to the next subsection. Write $\lfloor x\rfloor_r$ and
$\lceil x\rceil_r$ for rounding down and up to multiples of $10^{-r}$.
We use the gap function
\[
 g(u,w):=\max\big\{L,\ \lfloor 0.387+0.0735(u+w)\rfloor_6,\
          \lfloor 0.44+0.0938\max(u,w)\rfloor_6\big\},
       \qquad L:=0.6666.
\]
By Lemma~\ref{lem:one} and Proposition~\ref{imp:main}, this is a
lower bound on a gap if the waiting times at its endpoints are at
least $u,w$, respectively. Starting at $u=1$, take successive
waiting time intervals $[u,v]$ with
\[
 v=\min\left\{W,\ u+b+
       \left\lfloor\frac{(u-5)_+}{\lfloor10/b\rfloor}\right\rfloor_6\right\}.
\]

A state at step $j$ is a triple $(u,y,A)$ giving a lower bound $u$
on $u_j$, a lower bound $y$ on $t_j$ and an upper bound $A$ on
$\sum_{i=0}^j(F_i)_+$. Round heights down to the grid
$jL+\varepsilon\mathbb Z_{\geq0}$, and new contributions up to
multiples of $10^{-5}$. For $j=0$ start with
\[
          \big(u,0,\lceil1-\tau/v\rceil_5\big)
\]
for every interval $[u,v]$. This is valid by~\eqref{rank:main}.
At step $j\geq1$ proceed from a state $(u,y,A)$ at $j-1$ as follows.

\smallskip
\noindent
$\circ$ \ \defnb{Zero contribution.}
If $F_j\leq0$, put $x=y+g(u,1)$. Keep $(1,x,A)$, rounding $x$
as above, provided $x\leq j$ and $x<W-\tau$. A height at least
$W-\tau$ rules out any subsequent positive term, so it suffices
to record the preceding value of~$A$ in that case.

\smallskip
\noindent
$\circ$ \ \defnb{Positive contribution.}
Try each new waiting time interval $[w,v]$. In all cases below
retain a transition only if
\begin{equation}\label{eq:keep}
                x\leq j,\qquad x+g(w,1)\leq j+1,\qquad x+\tau<v.
\end{equation}
The first two inequalities follow from~\eqref{rank:max}, even for
$j=m-1$ since $t_m$ is defined. The third follows from
\eqref{rank:main}. Store $(w,x,A+C)$ with rounded height $x$, where
$C$ is the indicated upper bound on $F_j$.

In pass I take $x=y+g(u,w)$ and
\[
                       C=\lceil1-(x+\tau)/v\rceil_5\,.
\]
In passes II and III we shall compute $C_v(y)$, an upper bound
for any gap, and $C_{v,[a,G]}(y)$, an upper bound when
$d\in[a,G]$. The following two rules specify which of them to use.
\begin{itemize}
\item For $1\leq j\leq3$ and $v\leq14$, try every interval $[a,G]$
of the gap partition below for which $g(u,w)\leq G$.
Take $x=y+a$ and
$C=\min\{C_v(y),C_{v,[a,G]}(y)\}$.
\item Otherwise take $x=y+g(u,w)$ and
$C=\min\{C_v(y),\lceil1-(x+\tau)/v\rceil_5\}$.
\end{itemize}
The first rule keeps track of the gap in the height update as well
as in the estimate of $F_j$. The cutoffs $3$ and $14$ are for
convenience. The second rule is valid at every step.

\smallskip
\noindent
\defng{Example.}
Consider the initial interval $[1,1.1]$ in pass~I. Its state is
$(1,0,0.43182)$. Take $[w,v]=[3.4,3.5]$ at the next step. We get
\[
 x=g(1,3.4)=0.75892,\qquad
 C=\left\lceil1-\frac{0.75892+0.625}{3.5}\right\rceil_5=0.60460.
\]
All three tests in~\eqref{eq:keep} hold. The grid at this step starts
at $0.6666$, so the new state, before discarding redundant states, is
$(3.4,0.7566,1.03642)$. Note that we used the unrounded $x$ to
compute $C$, and rounded down only for the next step.

\subsection{Two bounds for a summand}\label{ss:lines}
For clarity, the only inequality from Section~\ref{succ} we use in
the calculation is a family of affine upper bounds on
$\Gamma_j-\lambda d$. The coefficient of $\lambda$ includes a
correction for the part of the count beyond the first successor.

Use the following three grids, including the first point at or
above the upper limit in each case.
\begin{itemize}
\item For $d$ start at $L$, with increments $0.00334$ below $1.6$
and $0.008$ thereafter, up to $7$. The gap partition for the first
three steps starts at $L$, advances two grid indices at a time until
reaching or passing $1.6$, then appends the very last grid point.
\item For $\ell$ start at $1$ and iterate
$e\mapsto e+\lfloor e/1050\rfloor_6$ up to $67$.
\item For $\lambda$ start at $0$ and iterate
$z\mapsto\min\{1,z+0.00009+\lfloor z/145\rfloor_6\}$ up to $1$.
\end{itemize}
There are $956$, $4419$ and $635$ grid points, respectively.
The ranges follow from~\eqref{eq:box} and $0\leq\lambda\leq1$.

Fix a gap upper endpoint $G>L$ on the grid and an $\ell$ interval
$[e,f_+]$. Put $U_0=q$,
$A_i=\lceil U_i/e\rceil_6$, $U_{i+1}=U_i+A_i$ and
$Z_i=\lceil f_+ U_i\rceil_6$. Stop at the first $J$ with
$U_J\ge1$. Then $U_i,A_i,Z_i$ bound $U_i^*,U_i^*/\ell,\ell U_i^*$
from above. Discard this interval for $d\le G$ if
\[
 G<\max\{L,\,\lfloor0.49+0.0986e\rfloor_6,\,\max_{0\le i\le J}(i-Z_i)\}.
\]
This follows from \eqref{eq:input} and $d\ge i-\Eb\pos{i-D}$.
For $0\le s<J$ and $1\le N\le16$, start at $h=J$, decrement
while $h>0$ and $U_{h-1}\ge1-NA_s$, then replace $h$ by
$\max(h,s+2-N)$. The search before this replacement can reuse
its preceding start as $N$ increases. Any admissible $h$ suffices.
The resulting $h$ satisfies $h\leq J$ and $h+N\geq s+2$.
By~\eqref{loss} set
\begin{align*}
 P_s&=\max\left(0,\ \max_N\left\lfloor
 1-U_s-(h+N-1-s)A_s-\frac{G-h+Z_h}{N}\right\rfloor_6\right),\\
 T_i'&=i-Z_i+\sum_{s=i}^{J-1}P_s .
\end{align*}
In the formula for $P_s$, a negative numerator may be rounded
towards zero before taking the maximum with zero. Since $B$ is
integer valued, $\Eb\pos{B-i}=\sum_{s\ge i}\Pb(B>s)$.
Consequently~\eqref{stopbound} gives the affine bounds
\begin{equation}\label{line}
             \Gamma_j-\lambda d\le U_i-\lambda T_i'
                        \qquad(0\le i<J).
\end{equation}

\smallskip\noindent\defnb{From lines to a score.}
On a weight cell $[\lambda_-,\lambda_+]$ choose one line
\eqref{line} per surviving $\ell$ interval. The code starts at $i=0$
and advances $i$ while the next line has lower midpoint value,
carrying $i$ forward across weight cells for that interval.
Take the maximum at each endpoint over the chosen lines and zero.
The chord joining these two maxima, denoted $H_G$, dominates
$\Gamma_j-\lambda d$ throughout this weight cell for $d\le G$.
Indeed, the particular line corresponding to the true $\ell$ is
bounded at both endpoints and hence everywhere in between. No
optimality of the midpoint search is required.

Let $[w,v]$ be the current wait interval. We need two kinds of bounds.
\begin{itemize}
\item For an unrestricted gap choose any grid point $G$. For
$d\le G$ use $H_G$ and for $d\ge G$ use $\lambda(v-G)$.
Join the larger values at each endpoint. At the first grid point use
only the second bound, and at the last use only the first. To
specify the choice, start at the two extreme grid indices. At the
middle index (rounded down) compare the values of $H_G$ and
$\lambda(v-G)$ at the midpoint of the weight cell. Replace the
lower index by the middle index if the first value is smaller, and
replace the upper index otherwise. When the indices are consecutive,
choose the one whose resulting chord is lower at the midpoint,
breaking ties in favor of the lower index. This defines $C_v(y)$
via~\eqref{smax} below.
\item For a prescribed gap interval $[a,G]$ choose one of the three lines
$H_G,\lambda(v-a),1-\lambda a$ with smallest midpoint value.
In a tie give precedence to the second line, then the third.
Use the same line at both endpoints to obtain $C_{v,[a,G]}(y)$. These bounds follow from
\eqref{rank:main} and \eqref{line}.
\end{itemize}
For either calculation let $Y_k$ be the maximum of the incident
endpoint values and zero at the weight grid point $\lambda_k$.
With $R_0$ a lower bound on $R$, the score is bounded above by
\begin{equation}\label{smax}
 \left\lceil\max_k(Y_k-\lambda_k R_0)\right\rceil_5 .
\end{equation}
Here $R_0$ is the stored lower bound $y$ on $t_{j-1}$ plus $\tau$,
rounded down to a multiple of $0.0025$. Linearity on each cell proves
\eqref{smax}. The upper hull computation removes a point if it is no
higher than an earlier point, or lies on or below a chord between two
others. Neither removal changes the maximum for $R_0\ge0$.
On the remaining chain slopes decrease, so for increasing
$R_0$ a maximizing index can move only to the left.

\subsection{Why the computation is exhaustive}
The only information retained about the past is a lower bound on
the most recent waiting time, a lower bound on the accumulated
height difference, and an upper bound on the sum. Suppose at the
same step we have
\[
    u'\leq u,\qquad y'\leq y,\qquad A'\geq A.
\]
We can discard $(u,y,A)$ in favor of $(u',y',A')$. Indeed $g$
is nondecreasing in both arguments. Every interval allowed by the
first state remains available from the second, and~\eqref{eq:keep}
continues to hold. With the same new interval, each bound on the
contribution can only increase as $y$ decreases, by~\eqref{smax}
and the formula in pass~I. The new rounded height can only decrease.
This proves the assertion by induction. At fixed height, for a given
$w$ and $G$, those $u$ for which $g(u,w)\leq G$ form an initial
segment. Only the largest preceding sum in this segment is needed.

We record the largest sum at \emph{every} step. Since $t_j\geq jL$,
only steps with $jL<W-\tau$ can contribute. In particular, the end of
an actual poset requires no special transition. The last steps of the
three passes are $299$, $56$ and $38$, respectively. Starting with
any poset satisfying the hypotheses, follow its actual waiting times,
gaps and signs of $F_j$. At a grid boundary either of the two
intervals containing the value will do. The preceding argument
shows that a state bounding each partial sum survives, or that
the sum is already bounded by a recorded value. This proves
the bounds in~\eqref{eq:passes}, completing the proof of
Theorem~\ref{geom:main}.\nobreak\hfill$\square$

The details of the computer verification of~\eqref{eq:passes}
are given in Section~\ref{sec:verify}.

\section{The initial segment approach}\label{bounds}

We now turn to the proof of Theorem~\ref{t:initial-segment}.
Here and below, we call $P$ \defnb{connected} if its incomparability
graph is connected. We prove the following stronger result.

\begin{thm}\label{connected}
Let $P$ be a connected finite poset with $w(P)\leq 5$ and
$|P|\geq 4$. Then $\delta(P)>q$.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{t:initial-segment} assuming Theorem~\ref{connected}]
The connected components of the incomparability graph form an ordinal
sum. Indeed, an element outside a component is comparable to every
element of the component, and the direction of comparison is constant
along every edge. Applying this observation to both components gives
a total order on the components. Every linear extension is a concatenation
of linear extensions of the components. Thus both $w(P)$ and $\delta(P)$
are the maxima of the corresponding quantities over all components,
where we set $\delta=0$ on a singleton.

Take a component of width $w(P)\in\{3,4,5\}$. If it has at least four
elements, apply Theorem~\ref{connected}. Otherwise it is a three-element
antichain and has balance constant $1/2$.
\end{proof}

The restriction on the size in Theorem~\ref{connected} is necessary.
Indeed, a two-element chain together with an isolated element is
connected in the above sense and has balance constant exactly $1/3$.
Taking ordinal sums of copies of this example shows why we also need
the connectedness assumption.

\subsection{Two orders on the same set}
Suppose throughout the proof of Theorem~\ref{connected} that
$\delta(P)\leq q$, and label the elements of $P$ in order of increasing
height. Write $x\bef y$ if $f(x)<f(y)$, and put $c:=1-q$.
By Lemma~\ref{geom:mad}, for $i<j$ we have
\[
                  \Pb[j\bef i]\leq q,\qquad \Pb[i\bef j]\geq c.
\]
In particular, $[k]$ is an ideal. In addition to $T_i,S_i$ and $w_i$ we use the quantities
\[
 d_i:=\sum_{j\in D_i}2^{j-1},\qquad M_i:=\Eb T_i,\qquad
 F_k:=\Min(P\setminus[k]).
\]
Here $d_i$ is the \defnb{code} of element $i$. For example, an
element of code $5$ has predecessors $1$ and $3$. The set $F_k$ is
the set of available elements after deleting $[k]$, with $[0]=\varnothing$.
We write $J+i$ for $J\cup\{i\}$.

Let us make precise a point in the discussion in the introduction.
In the actual branching procedure the first $k$ elements in the
\emph{height order} are known. The first $k$ elements of the
\emph{random linear extension} need not be these elements, even as
a set. For example, in two disjoint chains of lengths two and one,
the first element of the longer chain has smaller height than the
singleton, but the singleton comes first with probability $1/3$.
We use the beginning of the height order to specify which elements
to observe in the random linear extension. We stop the latter on
first leaving the observed set. This distinction will be important
in Section~\ref{records}.

\subsection{A bound in terms of the vanguard probability}

Recall that $\mu_i=1/p_i$. For an incomparable pair we use
$D,d,p,b_j,\ell,r$ as in Lemma~\ref{geom:mad}.

\begin{prop}\label{prop:inverse}
Let $h_x<h_y$, put $s=1-q$, and let
$\mu$ be either $\mu_x$ or $\mu_y$. If $x\prec y$, then
$d=h_y-h_x\ge(1+\mu)/2$. If $x,y$ are incomparable, then
\begin{equation}\label{eq:inverse}
 d\ge\max\left\{\frac{s^2\mu}{2}+\frac{s}{2}-q\ell,\
               0.07254\mu+\frac12-\frac{1}{4\ell}\right\}.
\end{equation}
\end{prop}
\begin{proof}
For $x\prec y$, the difference dominates both $S_x-f(x)$ and
$f(y)-T_y$, so apply~\eqref{eq:wait}. Otherwise put $u_j=q r^j$.
Since each positive distance has probability at most $1/\mu$,
\[
 \Eb\pos{D-j}=\sum_{k\ge0}\Pb(D>j+k)
 \ \ge\sum_{k\ge0}\pos{1-u_j-k/\mu}
 \ \ge\frac{\mu}{2}\pos{1-u_j}^{\,2}+\frac12\pos{1-u_j}.
\]
The last inequality is the trapezoid bound for a convex function,
integrated over the nonnegative half-line. Subtract
$\Eb\pos{j-D}\le\ell u_j$ and add $j$ to obtain
\begin{equation}\label{eq:packed-small}
 d\ge j-\ell u_j+\frac{\mu}{2}\pos{1-u_j}^{\,2}+\frac12\pos{1-u_j}.
\end{equation}
The first bound in~\eqref{eq:inverse} is the case $j=0$.

For the second take $t=0.6191$. Choose a random index $J$ on the
two consecutive integers for which the values $u_j$ bracket $t$,
with $\Eb u_J=t$. Averaging~\eqref{eq:packed-small} and using convexity gives
\begin{equation}\label{eq:inter}
 d\ge \Eb J-\ell t+\mu(1-t)^2/2+(1-t)/2.
\end{equation}
If $v$ is the lower of the two values, their difference is $v/\ell$,
so $\operatorname{Var}(u_J)\le v^2/(4\ell^2)$. Taylor's inequality
about $t$, with $(\log u)''\ge-1/v^2$ on the interval, gives
\[
 \Eb J=\frac{\Eb\log u_J-\log q}{\log r}
        \ge\frac{\log(t/q)-1/(8\ell^2)}{\log r}.
\]
We use the elementary bounds
\[
 \log(t/q)>t,\qquad
 \ell+\tfrac12-\frac1{12\ell}\le\frac1{\log r}\le\ell+\tfrac12 .
\]
For the first, take the first five terms of the series
$2\sum_{k\ge0}z^{2k+1}/(2k+1)$ with $z=(t-q)/(t+q)$.
For the other two use $z=1/(2\ell+1)$ in this series for $\log r$.
Bound it between $2z$ and $2z(1+z^2/(3(1-z^2)))$ and invert,
using $1/(1+b)\ge1-b$ for $b\ge0$.
Consequently
\[
 \Eb J\ge t(\ell+\tfrac12)-\frac{t/12+3/16}{\ell}
       >t(\ell+\tfrac12)-\frac1{4\ell}.
\]
Now $(1-t)^2/2=0.072542405>0.07254$, so~\eqref{eq:inter}
gives the second bound.
\end{proof}

\subsection{Bounds used in the computation}
The following estimates will serve as a starting point for the
calculation in Section~\ref{place}.

\begin{prop}\label{rank}
For every label $i$, we have
\[
 |h_i-i|\leq1.63932<1.69,\qquad w_i<24,\qquad p_i>1/31.
\]
\end{prop}
\begin{proof}
The first inequality is Theorem~\ref{geom:main}. By~\eqref{eq:bootstrap},
$0.0938w_i\leq 1.63932+0.56<24\cdot0.0938$.

Suppose $p_i\leq 1/31$, so $\mu_i\geq31$. Consider either neighbor
of $i$ in the height order. If the two elements are incomparable,
then the gap exceeds $2.72$. Indeed, for $\ell\leq10$ the first
bound in~\eqref{eq:inverse} gives
\[
 d\geq 31(1-q)^2/2+(1-q)/2-10q>3.8,
\]
while for $\ell\geq10$ the second gives
$d\geq31\cdot0.07254+1/2-1/40>2.72$.
For a comparable neighbor, or at an artificial endpoint, the gap
is at least $w_i\geq16$ by~\eqref{eq:wait}. Adding the two gaps gives
\[
 5.44<h_{i+1}-h_{i-1}\leq 2+2D_*\leq 5.27864,
\]
a contradiction.
\end{proof}

For later use, denote the unrounded lower bound on a gap between
successive heights by
\[
 g_0(u,v):=\max\{0.6666,\ 0.387+0.0735(u+v),\ 0.44+0.0938\max(u,v)\},
\]
where $u,v$ are lower bounds on the waiting times. This is valid by
Lemma~\ref{lem:one} and Proposition~\ref{imp:main}, including at the
two endpoints where the artificial waiting time is one.

\section{Comparing elements with nested predecessor sets}\label{nest}

Suppose that $x<y$ and $D_y\subseteq D_x$. As soon as $x$ is
available, so is $y$, unless $y$ has already appeared. On the other hand,
$x$ precedes $y$ with probability at least $c$. What does this tell us
about the vanguard probabilities of $x$ and $y$? In this section we
give two answers, one in terms of the heights and the other in terms
of the ratio $p_y/p_x$.

Recall that a nonnegative function $W$ is \defnb{log-supermodular} if
\[
       W(x)W(y)\le W(x\wedge y)W(x\vee y),
\]
where $x\wedge y$ and $x\vee y$ are the coordinatewise minimum
and maximum, respectively.

\begin{thm}[{\rm\defna{FKG inequality}~\cite{FKG}}]\label{thm:fkg}
Let $Z$ be a random vector with a log-supermodular density
with respect to a product measure. If $F$ and $G$ are both
coordinatewise nondecreasing or both coordinatewise nonincreasing,
then
\[
                \Eb[F(Z)G(Z)]\ge\Eb[F(Z)]\,\Eb[G(Z)]
\]
whenever the expectations are finite.
\end{thm}

The exponential densities in Lemma~\ref{lem:spacings} are
log-supermodular, since their supports are closed under
coordinatewise minima and maxima and their logarithms are
affine on their supports.

\subsection{Two insertion inequalities}
We begin with an estimate which holds for an arbitrary finite poset.
The ideal in this estimate will typically be $D_y$.

\begin{lemma}[{\rm\defnb{Insertion after an ideal}}]\label{aux-insertion}
Let $D$ be an ideal, and let $u,v$ be two distinct elements outside
$D$. Condition on the event that $T_D:=\max_{i\in D}f(i)$ is
less than both $f(u)$ and $f(v)$, where $T_\varnothing=0$. Write
\[
 N=f(u)-T_D,\quad L=f(v)-T_D,\quad m_0=\Eb\min(N,L),\quad
 p_0=\Pb[L<N],\quad b_0=\Pb[L=1].
\]
Then
\begin{equation}\label{auxiliary}
 b_0m_0\le p_0,\qquad m_0\ge(1-p_0)\Eb N,\qquad
 p_0\ge\Eb[1-(1+b_0)^{-N}].
\end{equation}
In particular $p_0\ge b_0\Eb N/(1+b_0\Eb N)$.
\end{lemma}
\begin{proof}
Use the exponential spacings of Lemma~\ref{lem:spacings}. Write $X,Y$
for the times of $u,v$ measured from the last appearance of an element
of $D$, or from the floor if $D=\varnothing$. Thus $X,Y$ have
conditional expectations $N,L$ given $f$. For $s,t\ge0$, let
\[
 G(s,t):=\Eb\big[\min(X-s,Y-t)_+\big].
\]
We claim that $(w,s,t)\mapsto G(s-w,t-w)$ is log-supermodular
for $w\le0$, $s,t\ge0$. Indeed, integrate $e^{l-R}$ over all
point coordinates $Z_i$, the floor $l$ and the ceiling $R$,
subject to the order constraints and
\[
 l\le w\le R,\quad Z_i\le w\ (i\in D),\quad
 Z_u\ge s,\quad Z_v\ge t.
\]
The support, including the three parameters, is closed under
coordinatewise maxima and minima. 
Since log-supermodularity is preserved under integration
over any subset of the variables, a standard consequence
of the FKG inequality (Theorem~\ref{thm:fkg}), the resulting
integral is log-supermodular in $(w,s,t)$. 
To express this integral in terms of $G$, we translate
the floor to zero and integrate first with respect to $w-l$. Its lower limit is
the last time in $D$, and its upper limit is the smaller of the
translated times of $u,v$ decreased by $s-w,t-w$, respectively.
An empty interval gives zero. Thus we obtain $G(s-w,t-w)$ times
the number of extensions satisfying the conditioning.

Write $H=-\partial_t\log G$ and $\rho=p_0/m_0=H(0,0)$, using
right derivatives at the boundary. Log-supermodularity in $s,t$
and in $w,t$, respectively, gives
\[
                  H(s,0)\le\rho,\qquad H(s,s)\ge\rho .
\]
Here $-\partial_tG(s,t)=\Pb[0<Y-t<X-s]$. On the diagonal the
latter probability is $\Pb[Y>s,\,Y<X]$. Its right derivative
at zero equals $-b_0$. Indeed, given $f$, the variable $Y$ is
a sum of $L$ independent exponential spacings, and only $L=1$
contributes to the derivative. In that case $L<N$. Also,
$G(s,s)$ has right derivative $-1$ at zero. It follows that
\[
 0\le\left.\frac{d}{ds}H(s,s)\right|_{s=0+}
       =\frac{p_0-b_0m_0}{m_0^2},
\]
which proves the first inequality in~\eqref{auxiliary}.

For $S(s)=\Pb[X>s]$ and $g(s)=G(s,0)$, we have
$g'(s)=-S(s)+H(s,0)g(s)$. Thus
$(e^{-\rho s}g(s))'\le-e^{-\rho s}S(s)$. Integrating and using
$\Eb[e^{-\rho X}\mid f]=(1+\rho)^{-N}$, we obtain
\[
 I:=\int_0^\infty e^{-\rho s}S(s)\,ds\le m_0,\qquad
 \Eb[1-(1+\rho)^{-N}]=\rho I\le p_0 .
\]
Since $\rho\ge b_0$, this proves the last inequality
in~\eqref{auxiliary}. Finally, the conditioning and the threshold
on $X$ impose linear inequalities, so $S$ is log-concave by
Theorem~\ref{thm:prekopa}. Since $S(0)=1$, we have
$S(s+t)\le S(s)S(t)$ for all $s,t\ge0$. Integrating against
$\rho e^{-\rho s}\,ds\,dt$ gives
$\Eb X-I\le\rho I\Eb X\le p_0\Eb X$, also valid for $\rho=0$.
Now $m_0\ge I\ge(1-p_0)\Eb N$, as desired.
\end{proof}

\begin{lemma}[{\rm\defnb{Conditional first slot}}]\label{aux-slot}
Let $\mathcal{A}$ be a family of subsets of
$P\setminus\{y\}$ closed under taking supersets. Condition on $\{x:x\bef y\}\in\mathcal{A}$,
assuming this event has positive probability. Then the probability
that $y$ occupies the first legal slot satisfying the condition
is at least $p_y$.
\end{lemma}
\begin{proof}
Translate the time of $y$ to zero. The conditioning event is
decreasing in the remaining coordinates. The time to the first
successor of $y$, or the ceiling if there is none, is increasing.
By Theorem~\ref{thm:fkg}, its survival probability can only
decrease under conditioning. Both survival functions take the
value one at zero. As in the preceding proof, their negative
right derivatives there give the respective probabilities of
using the last legal slot. Thus the conditional probability of
using this slot is at least the unconditional probability $p_y$,
by Lemma~\ref{lem:insert}. On erasing $y$, the legal slots
satisfying the condition form a final interval of all legal slots.
The first and last slots in this interval are equally likely.
\end{proof}

\subsection{A bound on the negative part}
For the rest of this section, fix $x<y$ with $D_y\subseteq D_x$.
We use the notation
\[
 m=\#\{i\in D_x:D_y\subseteq D_i\},\quad
 p=\Pb[y\bef x],\quad b=\Pb[f(y)=f(x)+1],\quad H=h_x-M_y .
\]
The elements $x,y$ are incomparable, since $y\prec x$ contradicts
the labeling and $x\prec y$ would give $x\in D_y\subseteq D_x$.
Put $\Delta=f(y)-f(x)$. By interchanging adjacent elements,
$\Pb[\Delta=-1]=\Pb[\Delta=1]=b>0$.

\begin{lemma}\label{save}
Assume $\delta(P)\le q$. For $p\le t\le0.334$, put $s=1-t$,
$d=s^2/2-t^2$. Then
\begin{align}
 H&\le t\mu_y+t^2/b-tm/2\le t\mu_y/s-tm/2,\label{eq:H}\\
 h_y-h_x&\ge d/b+s/2+tm/2.\label{eq:D}
\end{align}
In particular, $h_y-h_x$ is bounded below by each of the quantities
\[
 0.33333+0.2499H+0.2083m,\quad
 0.6666+0.4999m,\quad
 0.33333+0.111110\mu_y+0.16666m.
\]
\end{lemma}
\begin{proof}
Use \eqref{auxiliary} with $D=D_y$, $u=x$ and $v=y$.
The conditioning is automatic, so
\[
                 p_y\Eb(\min(f(x),f(y))-T_y)\le p .
\]
Applying Lemma~\ref{aux-slot} to $x\bef y$ gives $b\ge(1-p)p_y$.
Indeed, when a slot after $x$ is legal for $y$, the slot immediately
after $x$ is legal as well. Also, $b\le p_y$ by~\eqref{eq:cap}. Thus
\[
 H\le p\mu_y+\Eb(-\Delta)_+,
 \qquad (1-p)p_y\le b\le p_y .
\]
For each $j\ge1$, moving $y$ from distance $j$ after $x$ to the
slot immediately after $x$ gives $\Pb[\Delta=j]\le b$. Hence
\begin{equation}\label{aux-pack}
 \Eb\Delta_+\ge\sum_{j\ge0}(1-p-jb)_+
 \ge\frac{(1-p)^2}{2b}+\frac{1-p}{2}.
\end{equation}
The last inequality follows by integrating the piecewise linear
function $(1-p-bu)_+$ using the trapezoidal rule and convexity.
The same bound holds for a total mass $1-p$ on the positive
integers with each atom at most $b$.

The key observation is that we gain a term depending on $m$
when we bound $\Eb(-\Delta)_+$ from above.
Each of the first $m+1$ negative distances has mass at least $b$.
Indeed, in a list with $y$ immediately before $x$, all $m$ indicated
predecessors of $x$ occur after the last predecessor of $y$ and
before $y$. Moving $y$ left by $j$ places is therefore legal for
$0\le j\le m$. For fixed $j$ the original list is recovered by
putting $y$ immediately before $x$. In particular $p/b\ge m+1$.

Compare the masses $\Pb[\Delta=-j]$, $j\ge1$, with the sequence
equal to $b$ on the first $m+1$ indices and geometric thereafter
with ratio $(p/b-m-1)/(p/b-m)$. Both sequences have sum $p$.
By Theorem~\ref{thm:rank-lc} and the observation following it,
the first sequence is log-concave with interval support. From index
$m+1$ on, its ratio to the comparison sequence is log-concave
and starts at least one. Thus the difference of the two sequences
is first nonnegative and then nonpositive. If the geometric ratio
is zero, equality follows from the total mass. Comparing first
moments gives
\[
 \Eb(-\Delta)_+\le p^2/b-pm+m(m+1)b/2
 \le p^2/b-pm/2\le t^2/b-tm/2 .
\]
Together with~\eqref{aux-pack} and $b\ge s p_y$, this proves
\eqref{eq:H} and~\eqref{eq:D}. Note that the saving of $tm/2$
occurs in \emph{both} inequalities. Since $\mu_y\le1/b$,
$H+tm/2\le(t+t^2)/b$. Use this lower bound on $1/b$, and then
the bounds $1/b\ge(m+1)/t$ and $1/b\ge\mu_y$, separately
in~\eqref{eq:D} with $t=q$.
\end{proof}

\subsection{Two bounds on the vanguard probability}
We will also use the following two inequalities.
\begin{equation}\label{eq:nested}
 1-p\le(1-p_y)^{m+1},\qquad
 p_y<0.875(1-0.84p_y)p_x .
\end{equation}
\begin{proof}[Proof of the first inequality in~\eqref{eq:nested}]
More generally, let $B$ be a set of elements incomparable with $y$
and above every member of $D_y$. Write $N_B=|\{v\in B:v\bef y\}|$.
Condition on $N_B\ge j$. In the first slot satisfying this condition
exactly $j$ members of $B$ precede $y$, since all of them follow
$D_y$. Thus Lemma~\ref{aux-slot} gives
\begin{equation}\label{aux-block}
 \Pb[N_B\ge j+1]\le(1-p_y)\Pb[N_B\ge j],\qquad
 \Pb[N_B\ge j]\le(1-p_y)^j.
\end{equation}
Take $B$ to consist of $x$ and the $m$ predecessors counted above.
All are incomparable with $y$ by transitivity and the definition
of $m$. On $x\bef y$, every member of $B$ precedes $y$.
This gives the first inequality. We also have
$p\ge H/(\mu_y+H)$ by Lemma~\ref{aux-insertion}.
\end{proof}

\begin{lemma}[{\rm\defnb{The ratio estimate}}]\label{aux-ratio}
Let $x\inc y$ with $D_y\subseteq D_x$. If
$p=\Pb[y\bef x]\le q':=0.33334$, then
$p_y<0.875(1-0.84p_y)p_x$.
\end{lemma}
\begin{proof}
We prove the second inequality in~\eqref{eq:nested} under a
slightly weaker hypothesis. We have made this distinction because
we will use the lemma in a subposet whose balance constant is unknown.

First suppose $D_x=D_y$. Write $a=p_x$, $b'=p_y$, and take
$u=x$, $v=y$, $D=D_y$ in~\eqref{auxiliary}. For each $j\ge1$,
moving $x$ to the first legal slot gives an injection from
$\{N=j\}$ to $\{N=1\}$. Hence $\Pb[N>j]\ge(1-ja)_+$, and
the last inequality in~\eqref{auxiliary} gives
\[
 p\ge \sum_{j\ge0}\frac{b'(1-ja)_+}{(1+b')^{j+1}}
 \ge 1-\frac{a}{b'}\left(1-(1+b')^{-1/a}\right).
\]
Indeed, set $k=\lfloor 1/a\rfloor$, $\xi=1/a-k$ and
$r=(1+b')^{-1}$. The sum on the left equals
$1-(a/b')[1-(1-\xi)r^k-\xi r^{k+1}]$, and
$(1-\xi)r^k+\xi r^{k+1}\ge r^{1/a}$ by convexity.

In general, condition on the completion of $D_x$ before $y$,
an event of probability $s_0\ge1-p$. This gives a uniform
extension of the poset obtained by imposing $D_x\prec y$.
The predecessor sets of $x$ and $y$ now coincide. The new
vanguard probability of $x$ is at most $p_x/s_0$, while that of
$y$ is at least $p_y$ by Lemma~\ref{aux-slot}. The upper bound
for $1-p$ obtained above increases with $a$ and decreases with
$b'$ by concavity of $1-e^{-t}$ and $1-(1+t)^{-1/a}$, respectively.
Apply it to $(1-p)/s_0$ and then use $s_0\le1$ to obtain
\[
 1-p\le \frac{p_x}{p_y}(1-(1+p_y)^{-s_0/p_x})
      \le\frac{p_x}{p_y}(1-(1+p_y)^{-1/p_x}).
\]
Now $b'=p_y\le p$ since using the first slot puts $y$ before $x$.
Put $t=(7/8)(1-0.84b')$. If $p_y/p_x\ge t$ we would have
$1-q'\le(1-(1+b')^{-t/b'})/t$. In fact
\[
 -\frac{\log(1-(1-q')t)}{t}-\frac{\log(1+b')}{b'}
 \ \ge\ \sum_{i=0}^{10}\frac{(1-q')^{i+1}t^i}{i+1}
             -\sum_{i=0}^4\frac{(-b')^i}{i+1}>0 .
\]
Substitute $b'=0.334z/(1+z)$ and multiply the
right side by $(1+z)^{10}$. All eleven coefficients exceed
$0.00019$ by direct rational substitution, checked in
\texttt{scalars.py}. This contradiction proves the lemma.
\end{proof}

\section{Two neighbors and a movable origin}\label{shift}

Suppose $x<y<z$ and $D_y\subseteq D_x$. We allow $z$ to be
the ceiling. The preceding section bounds the height of $x$ in
terms of the vanguard probability of $y$. We now bring $z$ into
the picture. Our aim is to bound $h_x$ in terms of $h_z$, even
when we have very little information about $y$.

We will use the following immediate consequence of the moment
inequalities of Lov\'asz and Vempala, both here and in
Section~\ref{rates}.

\begin{lemma}[{\rm\defnb{Moment inequalities}, see Lov\'asz--Vempala~\cite[Lem.~5.3(c,d)]{LV07}}]\label{lem:log-moments}
Let $Z$ be a positive random variable with a log-concave survival
function. Then the sequence
\[
             \left(\frac{\Eb Z^j}{j!}\right)^{1/j}
\]
is nonincreasing in the positive integer $j$. In particular,
$\Eb Z^2\le2(\Eb Z)^2$.
\end{lemma}

Keep the notation $p,b,m,H,\Delta$ from Section~\ref{nest} and let
\[
 K=\Eb(f(z)-T_y)_+,\qquad W=w_y,\qquad \mu=\mu_y.
\]
It is convenient to think of the last predecessor of $y$ as the
origin. We consider two cases. In the first, $D_y$ is empty or has
a greatest element, so the origin is fixed. In the second,
$D_y=\{1,2\}$, the only minimal elements are $1,2$, and
$1\prec i$ for all $i\ge3$. Here either $1$ or $2$ can serve
as the origin.

\begin{lemma}[{\rm\defnb{The two neighbors}}]\label{shifted}
In both cases $c\mu\le K$, even without any assumption on $x$.
For $x<y$ with $D_y\subseteq D_x$, we have
\[
 H\le 0.6896K-0.16666-0.16666m .
\]
When the origin is fixed, we also have
\[
 H\le0.67933K-0.0974-0.167m .
\]
\end{lemma}
\begin{proof}
We divide the proof into four steps.

\smallskip\noindent
\emph{Step 1. Changing the origin.}
Let $Q=P\setminus\{y\}$ and take a \emph{uniform} linear extension
of $Q$ with independent exponential spacings of mean one. Recall
that this law can differ from the one obtained by erasing $y$ in
a uniform extension of $P$. Measure all times from the last
predecessor of $y$, or from the floor if $y$ is minimal. Denote by
$X,Z$ the times of $x,z$, respectively, and by $T$ the time of
the first successor of $y$, using the ceiling if necessary. Then
\[
 \Eb_Q T=\mu,\qquad \Eb_Q T^2=2\mu W,\qquad
 \Eb_Q(TX)=\mu H,\qquad \Eb_Q(TZ_+)=\mu K.
\]
Indeed, integration over the possible times of $y$ multiplies the
weight of a configuration by $T$, and integration of the time of
$y$ itself gives $T^2/2$. The ratio of normalizing constants is
$e(P)/e(Q)=\mu$. Similarly,
\[
 p\mu=\Eb_Q\min(X,T),\qquad b\mu=\Pb_Q[X<T].
\]
For the second identity, observe that we can insert $y$ immediately
after $x$ in exactly those extensions of $Q$ for which $X<T$.

We claim that in both $P$ and $Q$ the positive parts of the times
measured from our origin are positively associated. For a fixed
origin this follows at once from Theorem~\ref{thm:fkg}
applied to the translated cone. For the two possible origins
$1,2$, consider the positive parts of the other point coordinates.
Write $I$ for the set on which these coordinates vanish, and
$R$ for the translated ceiling. With respect to Lebesgue measure
on each nonnegative point coordinate augmented by a unit mass at
zero, and Lebesgue measure on $R$, the joint density on the order
cone is proportional to
\[
 e^{-R}K_0(I),\qquad
 K_0(I)=
 \begin{cases}
 2,& I=\varnothing,\\
 e(I),&I\ne\varnothing,\ I\cap U_2=\varnothing,\\
 0,&\text{otherwise}.
 \end{cases}
\]
In fact, every possible order on $\{1,2\}\cup I$ ending in
$\{1,2\}$ contributes one, since the spacings up to the origin
integrate to one. When $I$ is nonempty, $1$ must precede its
members and $2$ must be last. This proves the formula.

The allowable sets $I$ are ideals of the remaining poset and are
closed under union and intersection. For such ideals $A,B$,
Fishburn's inequality~\cite[p.~130]{Fis84} implies
\[
 e(A\cup B)e(A\cap B)\ge e(A)e(B).
\]
Doubling the weight at
$\varnothing$ preserves the inequality. Since taking coordinatewise
minima and maxima corresponds to taking unions and intersections
of zero sets, the density is log-supermodular. This proves the
claim by Theorem~\ref{thm:fkg}. The measure on each nonnegative point
coordinate is the image of Lebesgue measure on $[-1,\infty)$ under
the map $t\mapsto t_+$, which preserves minima and maxima.

In particular, by positive association and insertion,
\[
 K=\frac{\Eb_Q(TZ_+)}{\mu}\ge\Eb_Q Z_+
 \ge\Eb_Q\min(T,Z_+)=\mu\,\Pb_P[y\bef z]\ge c\mu .
\]
This part of the proof did not use $x$.

\smallskip\noindent
\emph{Step 2. The later neighbor.}
Fix $v\in\{1.596526,1.3432\}$ and put
\[
 A(t)=(1+t)/2+t/\log v,\qquad B(t)=t(1-tv)/\log v .
\]
For $q\le t\le0.334$, we claim that
\begin{equation}\label{eq:late}
                   W+B(t)\mu\le A(t)K .
\end{equation}
First suppose $Z>0$ almost surely. Let
$Y=(T-Z)_+$ and $p'=\Eb_Q Y/\mu=\Pb_P[z\bef y]\le t$.
If $p'=0$, then $T\le Z$ and $2W\le K$, $\mu\le K$, which
suffice. Otherwise put $r'=1/\Pb_Q[T>Z]$. The survival function
of $T-Z$ is log-concave by Theorem~\ref{thm:prekopa}, since the
threshold imposes linear constraints on the original times.
For $r'>1$, a supporting line at zero to its logarithm gives the upper
bound $\min(1,e^{-\kappa u}/r')$ at $u\in\mathbb R$.
Here $\kappa>0$, since the survival probability tends to one as
$u\to-\infty$. Integrating on both sides of zero gives
\[
 p'\mu\le\frac1{r'\kappa},\qquad
 \Eb_Q(Z-T)_+\ge\frac{\log r'-1+1/r'}{\kappa}
 \ge p'\mu(1-r'+r'\log r').
\]
The last lower bound also holds for $r'=1$. Applying the
tangent inequality for $u\log u$ at $v$ now gives
\[
 K\ge\Eb_Q Z\ge\mu(1-p'v+p'r'\log v).
\]
Next we have $\Eb_Q(ZY)\le\Eb_Q Z\,\Eb_Q Y$. To see this, move
the origin to $z$. In the new coordinates $Z$ is the negative
of the time of the old origin, hence decreasing, while $Y$ is
increasing. Apply Theorem~\ref{thm:fkg}. This argument
works for either choice of origin. The case in which $z$ is the
ceiling was already covered by $p'=0$.

Applying Lemma~\ref{lem:log-moments} to $Y$ conditional on $Y>0$
gives $\Eb_Q Y^2\le2r'(\Eb_Q Y)^2$. Since $T^2\le TZ+ZY+Y^2$,
we conclude that
\[
 2W\mu\le\Eb_Q(TZ+ZY+Y^2)
 \le (1+t)K\mu+2r'(p'\mu)^2 .
\]
Now $p'r'\mu\log v\le K-(1-p'v)\mu\le K-(1-tv)\mu$.
Using $p'\le t$ gives~\eqref{eq:late}. Observe that this proof
requires only $p'\le t\le0.334$, even when $t<q$.

If $Z$ can be negative, condition on $Z>0$ by adjoining the
relations $D_y\prec z$. Write $\rho=\Pb_P[Z<0]$ and
$s=(t-\rho)/(1-\rho)$. Since $Z<0$ implies $z\bef y$,
the new probability of $z\bef y$ is at most $s$. The event
$Z>0$ is increasing in the positive parts of the coordinates.
Thus the conditional waiting time in $P$ and the conditional
expectation of $T$ in $Q$ are at least $W$ and $\mu$,
respectively, by Step~1. The normalization in the new insertion
argument is exactly this latter expectation, and the new value
of $K$ is $K/(1-\rho)$. Since $B(s)\ge0$, we have
$W+B(s)\mu\le A(s)K/(1-\rho)$. Equivalently,
\[
 W\le \frac{(1+s)K}{2(1-\rho)}+
     \frac{s}{\log v}\left(\frac K{1-\rho}-(1-sv)\mu\right).
\]
For fixed $K,\mu$ with $K\ge(1-t)\mu$ the right side is
nondecreasing in $s$ after substituting $1/(1-\rho)=(1-s)/(1-t)$.
Indeed the derivative, times $\log v$, is
$(1-2s-s\log v)K/(1-t)-(1-2sv)\mu$.
Since $1-2s-s\log v>0$ and $2v-2-\log v>0$, the derivative
is nonnegative. Taking $s=t$ proves~\eqref{eq:late}.

\smallskip\noindent
\emph{Step 3. The earlier neighbor.}
Let $\alpha=b\mu$, $\theta=1/\alpha-1$ and $s=1-t$.
For the first bound on $H$ take $t=q$, $v=1.596526$ and use
\eqref{aux-pack}. For the second bound take $t=0.334$,
$v=1.3432$. In this case the origin is fixed and we can improve
\eqref{aux-pack} as follows.
\[
 \Eb\Delta_+\ge s^2\mu/(2\alpha)+
             \frac{s^3}{12t}\mu\theta+0.258 .
\]
Recall that $\alpha\ge1-p$. We first show that
\[
 \Eb_Q(X-T)_+\le(1-\alpha)\Eb_Q X.
\]
Fix $u>0$. Conditional on $X>u$ and $T>u$, subtract $u$ from
all coordinates. We claim that
\[
 \Eb_Q[X-u\mid X>u,\,T>u]\le\Eb_Q X.
\]
Indeed, the translated origin now has coordinate $-u$. Allow this
coordinate to take either of the values $-u,0$, with counting
measure. Keep the time of $x$, all successor times of $y$, and
the ceiling positive. The weight $e^{l-R}$ with the order and
positivity constraints is log-supermodular. Positive association
of the time of $x$ with the indicator of the larger origin
coordinate proves the claim, since at zero the extra constraints
are automatic. The same argument applies when the origin is the floor.

At fixed origin $-u$, the further condition $T\le u+\ve$
is decreasing, so it can only decrease this expectation.
On $T\in(u,u+\ve]$ and $X>u$ the excess
$(X-T)_+$ is at most $X-u$. Sum this estimate over
$u=0,\ve,\ldots$ and let $\ve\downarrow0$. The union of
these events converges up to null sets to $X>T$, since ties have
probability zero. This proves the bound on $\Eb_Q(X-T)_+$.

To see the effect on the second atom, put $S_0(u)=\Pb_Q[T-X>u]$.
Its logarithm is concave, since the threshold on the minimum of
the successor times minus $X$ imposes linear inequalities, as in
Step~2. We have $S_0(0)=\alpha$. Suppose $\alpha<1$, and set
$\kappa=-S_0'(0+)/\alpha$. The right tangent gives
$S_0(-v)\le\min(1,\alpha e^{\kappa v})$ for $v\ge0$. Since the
left side tends to one, $\kappa>0$. Integrating up to
$\log(1/\alpha)/\kappa$ gives
\[
 \frac{(1-\alpha)^2}{2\kappa}
 \le\frac{\log(1/\alpha)-(1-\alpha)}{\kappa}
 \le\Eb_Q(X-T)_+\le(1-\alpha)\Eb_Q X .
\]
The identity $p\mu=\Eb_Q\min(X,T)$ now implies
$\alpha\Eb_Q X\le p\mu$, whence
\[
 \kappa\ge\frac{\alpha(1-\alpha)}{2p\mu}
       \ge\gamma:=\frac{\alpha(1-\alpha)}{2t\mu}.
\]
Conditional on a shorter order with $T>X$, the difference $T-X$
is a sum of independent exponential spacings. Only a single spacing
contributes to $-S_0'(0+)$. It occurs exactly when the first
successor of $y$ (or the ceiling) immediately follows $x$.
These are precisely the orders with a legal first slot after $x$
but no second slot. Counting both slots under $Q$ gives
\[
 \Pb[\Delta=2]=\frac{\alpha+S_0'(0+)}{\mu}
             =b(1-\kappa)\le b(1-\gamma).
\]
By Theorem~\ref{thm:rank-lc} and the observation following it, the
mass at distance $j\ge1$ is at most
$b(1-\gamma)^{j-1}$. Consequently $\Eb\Delta_+$ is at least
the sum over integers $u\ge0$ of the convex function
$\phi(u)=(s-b(1-(1-\gamma)^u)/\gamma)_+$.
By the trapezoidal rule, this sum is at least
$s/2+\int_0^\infty\phi(u)\,du$.
For $z=s\gamma/b$ we have $\gamma/b\le1/2$ and $\gamma\le1/3$,
since $\alpha\ge1-p$ and $b\le p\le t$. Direct integration gives
\[
 \int_0^\infty\phi(u)\,du
 =\frac{b[z+(1-z)\log(1-z)]}{\gamma[-\log(1-\gamma)]}
 \ge\frac{s^2}{2b}(1-0.6\gamma)(1+z/3).
\]
Indeed the numerator in brackets is at least $z^2/2+z^3/6$.
Also $-\log(1-\gamma)/\gamma\le1+\gamma/2+
\gamma^2/[3(1-\gamma)]\le1/(1-0.6\gamma)$ on this interval.
The loss due to the term $0.6\gamma$ is at most
$0.6(s^2/4)(1+s/6)<0.075$, whereas $s/2=0.333$.
Using $\gamma/b^2=\mu\theta/(2t)$ proves the desired estimate.
For $\alpha=1$,~\eqref{aux-pack} suffices.

\smallskip\noindent
\emph{Step 4. Combining the bounds.}
In both cases put $d=s^2/2-t^2$ with $s=1-t$.
Let $(a,e)$ equal $(0,s/2)$ in the first and $(s^3/(12t),0.258)$
in the second. By Lemma~\ref{save} and the improved packing when used,
\[
 H+tm/2\le(t+t^2)\mu+t^2\mu\theta,\qquad
 W-H-tm/2\ge d\mu+(d+a)\mu\theta+e .
\]
Put $\eta=t^2/(d+a+t^2)$. Taking the two bounds on $H+tm/2$
with weights $1-\eta$ and $\eta$ eliminates $\theta$. Apply
\eqref{eq:late}, then $\mu\le K/s$ when its coefficient is
positive, to get
\[
 H\le \left(\eta A(t)+
 \frac{\pos{(1-\eta)(t+t^2)-\eta d-\eta B(t)}}s\right) K
       -\eta e-tm/2 .
\]
Substitution gives the two asserted inequalities. For clarity,
all logarithms in the numerical checks of this section can be
bounded rationally. For $v>1$ put $z=(v-1)/(v+1)$. Then
\[
 0\le\log v-2\sum_{k=0}^{10}\frac{z^{2k+1}}{2k+1}
 \le\frac{2z^{23}}{23(1-z^2)}.
\]
The two substitutions are checked in \texttt{scalars.py}.
\end{proof}

\subsection{Two refinements}\label{aux-refine}
The proof of Lemma~\ref{shifted} gives a little more. Both
refinements below will be useful in Section~\ref{place}.

First, given an upper bound $A_y\ge p_y$, we may subtract an
additional $m\pos{q-(m+1)A_y}/2$ from either bound on $H$.
Indeed, the first estimate on $\Eb(-\Delta)_+$ in the proof of
Lemma~\ref{save} gives at most
$t^2/b-tm+m(m+1)b/2$, by monotonicity in $p\ge(m+1)b$.
Using $b\le A_y$ and $t\ge q$ gives the improvement in both
inequalities of Step~4, hence also in their weighted average.
If only a lower bound on $m$ is known, we can use that many
shifts in the proof instead.

Second, keep $\rho=\Pb_P[f(z)<T_y]$ in Step~4 and put
$s'=(t-\rho)/(1-\rho)$. Use $W+B(s')\mu\le A(s')K/(1-\rho)$
before taking the maximum over $s'$. With
$L=(v-1)/\log v-1/2$ and $C_0=(1-\eta)(t+t^2)-\eta d$, the
coefficient of $K$ is then at most the maximum of
\[
 \frac{\eta(1-s')A(s')}{1-t},\qquad
 \frac{\eta\big(\tfrac12+L(s')^2\big)+C_0}{1-t}.
\]
Here we used $(1-s')A(s')-B(s')=1/2+L(s')^2$.
Since $t-s'=(1-s')\rho\ge(1-t)\rho$, the first expression
decreases from its value at $t$ by at least
$\eta[(1-2t)/\log v-t]\rho$. The decrease for the second is
at least $\eta Lt\rho/(1-t)$, since
$t^2-(s')^2=(1-s')(t+s')\rho\ge t\rho$.
Both decreases are at least $0.125\rho$ for either choice of
parameters, as checked in \texttt{scalars.py}.

Let $B$ denote the corresponding slope in Lemma~\ref{shifted},
and suppose $h_z\le Z_0$, $M_y\le V$. We have
$K\le Z_0-M_y+\rho V$. Indeed, stop just after $z$ whenever
$f(z)<T_y$. The expected residual rank of the greatest
predecessor, or of $2$ in the two-point case, is at most $V$
by Lemma~\ref{aux-deletion} below. Since $\rho\le q$ and
$0.18B<0.125$, we have
\begin{align*}
 M_y+(B-0.125\rho)K
 &\le (1-B)M_y+BZ_0+\rho\big[BV-0.125(Z_0-M_y)\big]\\
 &\le (1-B)V+B\big[Z_0+q\big(V-0.18(Z_0-V)_+\big)_+\big].
\end{align*}
Thus the last expression may replace $M_y+BK$ in the original
upper bound on $h_x$. This refinement concerns $h_x$ only.
We continue to use the original value of $K$ in $c\mu\le K$.

\subsection{How late can a minimal element appear in height order?}
If $m\ge2$ is minimal, apply Lemma~\ref{shifted} to
$x=m-1$, $y=m$, $z=m+1$. By Proposition~\ref{rank},
\[
 m-2.69\le h_{m-1}\le0.67933(m+2.69)-0.0974.
\]
It follows that $m\le13$. With $2.8$ in place of $2.69$ we
obtain the weaker bound $m\le14$, also used in the computation.

Suppose the only minimal elements are $1,2$ and no element
has code $2$. Then every element with label at least $3$ is
above $1$, since the first exception would have predecessor
set $\{2\}$. Thus $h_1\le1+q$. If $D_m=\{1\}$ and $m\ge4$,
the same argument gives
\[
 m-2.69\le h_1+0.67933(m+2.69-h_1)-0.0974,
\]
so $m\le15$. For any $i<m$ we have
$h_i\le h_{m-1}-0.6666(m-1-i)$, and the resulting upper bound
increases with $m$. Finally, applying Proposition~\ref{imp:main}
to $m,m+1$ gives $1.0938h_m\le m+2.69-0.44+0.0938M_m$.

\subsection{An element whose only predecessor is the first label}\label{delay}
We now allow elements with predecessor set $\{2\}$. In this
case we must account for the possibility that the preceding
label $m-1$ fails to lie above $1$.

\begin{lemma}\label{child}
Suppose $w(P)\le5$, $\delta(P)\le q$, and the only minimal
elements are $1,2$. If $D_m=\{1\}$, then $m\le17$. If $m\ge9$,
then $h_7<8.44$ and $h_8<9.14$. Moreover, for $7\le j\le9$,
$j<m$ and $1\prec i$ for every $3\le i\le j$, we have
$h_j<A_j$, where $(A_7,A_8,A_9)=(8.05,8.69,9.33)$.
\end{lemma}
\begin{proof}
We use two monotonicity properties under ideal deletion, proved
independently in Lemmas~\ref{moment} and~\ref{aux-deletion}.
Since $2\bef1$ precisely when $2$ is first, $p_1\ge c$.
At each step before $1$ has appeared, its probability of being
next remains at least $c$. Write $X=1.501$, $Y=3.69$, so that
$h_1\le1/c<X$ and $h_2\le Y$. Each $z\ge3$ has a predecessor.
Thus $z\bef1$ requires $1$ to be absent from the first two
positions and has probability at most $q^2$. Stopping after $z$
gives $\Eb(f(1)-f(z))_+\le q^2/c<0.166668$.

Put $x=m-1$, $W=h_m-h_1$, $H=h_x-h_1$, $\mu=1/p_m$.
We may restrict attention to $9\le m\le27$, since $W<24$
and $|m-h_m|\le1.69$. The gap after $m$ and Lemma~\ref{shifted}
applied to $y=m,z=m+1$ give
\[
 W\le\frac{m+2.69-h_1-0.44}{1.0938},\qquad
 \mu\le M:=\frac{m+1.69+q^2/c}{c}.
\]
For the second bound, use
$K=h_{m+1}-h_1+\Eb(f(1)-f(m+1))_+$ and $h_1\ge1$.
When $1\prec x$, Section~\ref{aux-refine} gives
\[
             h_x\le0.67933(m+2.69)+0.32067X-0.0974 ,
\]
since $0.18(m+2.69-X)>X$.

Suppose now $1\not\prec x$. Then $2\prec x$. To rule out a
proposed lower bound $h_x\ge L$ we use $G=L-Y>0$,
$g=0.6666$ and an integer $k\le1+|D_x|$. Put
\[
 Q=P\setminus\{m\},\quad B=\Pb_P[x\bef1],\quad \sigma=\Pb_Q[x\bef1],
 \qquad a=c-\frac1{L-X+g}.
\]
We claim
\begin{equation}\label{miss}
 B\le b:=\min\{q^k,q/(1+cG)\},\qquad
 \sigma\le s:=\min\{(1-a)^k,(1-a)/(1+aG/2)\}.
\end{equation}
To see this, let $a'$ be the probability that $1$ is first
in $Q$. We first prove $a'\ge p_1-1/\mu\ge a$. For the second
inequality note that $\mu\ge W\ge L-X+g$. On the exponential
cone of $Q\setminus\{1\}$, let $K_1,J$ be the first times
of the remaining successors of $1,m$, respectively, with the
usual ceiling convention. Then $K_1\le J$. Inserting first
$1$ alone, then $m$ alone, then both, gives
\[
 \Eb K_1=1/a',\qquad \Eb J=p_1\mu/a',\qquad
 \mu/a'=\Eb(K_1J-K_1^2/2)\ge(p_1\mu-1)/(a')^2 .
\]
Here the last insertion area is $\int_0^{K_1}(J-u)\,du$.
The inequality follows from positive association of $K_1,J$
and the bound $\Eb K_1^2\le2(\Eb K_1)^2$ in
Lemma~\ref{lem:log-moments}, since $K_1$ has a log-concave survival
function. Thus $a'\ge p_1-1/\mu$. The two power bounds
in~\eqref{miss} follow by monotonicity of the probability of
choosing $1$ up to the earliest possible position of $x$.

In either poset $x\bef1$ requires starting with $2$. The mean
rank of $x$ after deleting $2$ is at least the original mean
of $V=Z_x-Z_2$. Indeed, pin $2$ at zero and condition on its
being first, an increasing event. Apply Theorem~\ref{thm:fkg}
to the time of $x$ in these coordinates. In $P$ the original
mean is at least $G$. In $Q$ it is at least $G/2$, since for
the insertion length $T$ of $m$ in $Q$ we have
\[
 G\le\Eb_Q(TV)/\mu\le
 \sqrt{\Eb_Q T^2\,\Eb_Q V^2}/\mu\le2\Eb_Q V.
\]
For the last inequality, apply Lemma~\ref{lem:log-moments} to $T$
and $V$, whose survival functions are log-concave, and use $\Eb_Q T=\mu$.
After removing $2$, apply Lemma~\ref{aux-insertion} with empty
ideal and $u=x,v=1$. It bounds the probability of $x\bef1$ by
$1/(1+\pi h)$, where $\pi$ is the new first-place probability of
$1$ and $h$ the new mean rank of $x$. Multiplying by the probability
of starting with $2$ proves~\eqref{miss}.

Set $p=\Pb_P[m\bef x]\le q$ and
$\alpha=\mu\Pb_P[f(m)=f(x)+1]$. Under the uniform law on $Q$,
$\alpha$ is the probability that $x$ follows $1$ and precedes
every successor of $m$. Inserting $m$ immediately after $1$ gives
\[
 \Pb_P[f(m)=f(1)+1\mid 1\bef x]
     =\frac{1-\sigma}{(1-B)\mu}.
\]
Apply~\eqref{auxiliary} with $D=\{1\}$, $u=x$, $v=m$. The
conditional probability of $m\bef x$ is $p/(1-B)$. On multiplying
the resulting bound by $1-B$, we obtain
\[
 \Eb(\min(f(m),f(x))-f(1))_+\le p\mu(1-B)/(1-\sigma).
\]
Also, $x\inc m$, since $D_m=\{1\}$ and $x<m$. By
Lemma~\ref{geom:mad}, $\Eb(f(x)-f(m))_+\le p^2\mu/\alpha$.
Together with $\Eb(f(1)-f(x))_+\ge B$ this gives
\[
 H+B\le q\mu(1-B)/(1-\sigma)+q^2\mu/\alpha .
\]
On $1\bef x\bef m$ the probability of any positive distance
$f(m)-f(x)$ is at most $\alpha/\mu$. On $x\bef1$ the distances
start at two, with each probability at most
$\sigma/\mu\le(1-\alpha)/\mu$. Both bounds follow by counting
one slot per distance in a fixed extension of $Q$. The two
events have masses at least $c-B$ and exactly $B$, respectively.
Apply~\eqref{aux-pack} to each, shifting the second by one,
and subtract the negative moment. This yields
\[
 W-H\ge c/2+B+
 \mu\left(\frac{(c-B)^2/2-q^2}{\alpha}
               +\frac{B^2}{2(1-\alpha)}\right).
\]
If $\alpha=1$, then $B=0$ and we interpret $B^2/(1-\alpha)$ as zero.

Use $\lambda=1/4$. Add $\lambda$ times the first upper bound to
the upper bound for $H+B$ given by the second inequality.
Cauchy--Schwarz with weights $\alpha,1-\alpha$ gives
\begin{align*}
 (1+\lambda)(H+B)&\le W-c/2+\mu F(B),\\
 F(z)&=\frac{\lambda q(1-z)}{1-s}
       -\frac12\left(z+\sqrt{(c-z)^2-2(1+\lambda)q^2}\right)^2 .
\end{align*}
This $F$ is convex on $[0,b]$. With $J=c-z$ and $R$ the square
root (positive in our checks), the second derivative of
$(z+R)^2/2$ is
$(1-J/R)^2-(z+R)(J^2-R^2)/R^3\le0$, since $J\ge R>0$.
Thus it suffices to take the endpoints of $[0,b]$. Applying the
upper bounds on $W,\mu$ and then $h_1\le X$ (its coefficient
is positive) gives
\begin{equation}\label{delaycheck}
 h_x\le X+\max_{z=0,b}\left\{
 \frac{(m+2.69-X-0.44)/1.0938-c/2+M\pos{F(z)}}{1+\lambda}-z
 \right\}.
\end{equation}

It remains to check the following finite list of inequalities,
implemented in \texttt{scalars.py}. For $18\le m\le27$ take
$L=m-2.69$ and $k=2$. Both the direct bound for $1\prec x$
and~\eqref{delaycheck} give $h_x<L$, a contradiction.
For $9\le m\le17$ suppose $h_j\ge A$, where $j<m$ and $A$ is
the corresponding bound from the statement. Put
$L_0=A+(m-1-j)g,\ L=\max(L_0,m-2.69)$. The direct bound
is again below $L$. Thus $1\not\prec x$.

For a bound requiring $1\prec i$ through $j$, the first label
$r\ge3$ not above 1 must satisfy $j<r\le m-1$ and $D_r=\{2\}$.
If there is no such position we are done. The gaps before and
after $r$, using $w_r=h_r-h_2$, give
\[
 h_r\ge J_r:=\frac{A+(r-1-j)g+0.44-0.0938Y}{0.9062},
\]
\[
 h_x\ge
 \begin{cases}
 J_r,&r=m-1,\\
 J_r+0.44+0.0938(J_r-Y)+(m-2-r)g,&r<m-1 .
 \end{cases}
\]
Replace $L$ by the maximum of its current value and the
minimum of these bounds over $r$.
If $|D_x|\ge3$ take $k=4$. Otherwise $D_x$ is $\{2\}$ or
$\{2,v\}$ with $D_v=\{2\}$. When $j<x$, one gap from $j$ to $x$
is at least $0.44+0.0938\,w$ where
$w=\min\{L-j-1.69,(L-Y)/2\}$. Indeed if the last predecessor
has label at most $j$, then $w_x\ge L-j-1.69$. Otherwise
$v>j$ and $w_x+w_v=h_x-h_2$. Use the gap immediately before
the larger wait. Thus when $|D_x|\le2$ and $j<x$, replace
$L$ by $\max\{L,L_0+0.44+0.0938\,w-g\}$. For both cases with
$|D_x|\le2$, take $k=2$. In each test of~\eqref{delaycheck},
rounding the square root down to a multiple of $10^{-10}$ gives
an upper bound strictly below $L-0.027$. This proves the lemma.
\end{proof}

The calculation uses the weaker cutoff $m\le18$ and the bound
$p_m\ge c/(18+1.69+0.166668)$. The latter follows from $c\mu\le K$
as above, also for $m<9$.

\section{Counting insertion slots}\label{slot}
In Section~\ref{nest}, we counted the predecessors of $x$ that
must occur after the last predecessor of $y$. We can do better
if we know the label of $x$. Indeed, many elements with smaller
labels will also lie between the last predecessor of $y$ and $x$
in a random linear extension.

As before, suppose $x<y$ and $D_y\subseteq D_x$. Write $i$ for
the label of $x$, $D=D_y$ and $l=|D|$. Let $A$ be any known
subset of $D_x$ containing $D$. Put
\[
 B=i-l,\qquad b=1+|A|-l,\qquad
 a=1+\#\{v\in A:D\subseteq D_v\}.
\]
Erase $y$ in a uniform extension of $P$, and let $C$ count
the elements of $[i]$ after $T_y$ and at or before $x$. This
count is unchanged by the erasure. We have
\[
 a\le C\le B,\qquad \Eb C\ge cB+qb+l-M_y .
\]
Indeed, $x$ and the $a-1$ indicated predecessors always count.
Of the $B$ elements of $[i]\setminus D$, at least $b$ are
certain to occur at or before $x$, and each of the others does
so with probability at least $c$. At most $T_y-l$ of these
elements occur at or before $T_y$.

At least $\min(C,J_y)$ insertion slots put $y$ before $x$.
For $0<t\le1/(2\sqrt B)$ this gives
\[
 \Pb[y\bef x\mid\text{erasure}]\ge\min(1,C/J_y)
 \ge2t\sqrt C-t^2 J_y.
\]
For $C\le J_y$, the second inequality follows by completing
the square. Otherwise use $2t\sqrt B\le1$. Bounding the square
root from below by its chord on $[a,B]$ gives
\[
 \Eb\sqrt C\ge z(M_y):=\sqrt a+
       \frac{\pos{cB+qb+l-M_y-a}}{\sqrt a+\sqrt B}.
\]
By~\eqref{eq:wait}, $\Eb J_y=2w_y-1$. Averaging the slot
bound and using $\Pb[y\bef x]\le q$, we obtain
\[
 h_y\ge M_y+\tfrac12+z(M_y)/t-q/(2t^2).
\]
Maximizing over $t$ gives $h_y\ge M_y+1/2+G(z(M_y))$ with
\[
 G(z)=\begin{cases}
 z^2/(2q)&z\ge2q\sqrt B,\\
 2\sqrt B\,z-2qB&z<2q\sqrt B .
 \end{cases}
\]
Since $G'(z)\ge2\sqrt B$, this lower bound is nonincreasing
in $M_y$ up to $cB+qb+l-a$ and increasing thereafter. Thus it
suffices to use the point of the known interval for $M_y$ closest
to this breakpoint. In the routine \texttt{schedule}, square
roots in the numerator are rounded down to millionths and
those in the denominator are rounded up. The second expression
for $G$ is a lower bound everywhere and can also be used when
rounding leaves the comparison with $2q\sqrt B$ undecided.

\subsection{An application to long initial segments}\label{aux-tail}
Suppose $(d_1,d_2,d_3)=(0,0,1)$ and no further element has
code $0,1$ or $2$. The only possible starts of a linear
extension are $21,12,13$. Each has probability in $[1-2q,q]$.
Indeed, the starts $21$ and $12$ are equinumerous by interchange,
and the starts $21$ and $13$ imply $2\bef1$ and $3\bef2$,
respectively.

Suppose that $r\ge8$, that all labels $4,\ldots,r$ are above
$[3]$, and that $r$ is above $[r-1]$. Let $y$ be the element
of smallest label in $F_{r-1}\setminus\{r\}$ and suppose its
code is $3$ or $5$. Every label strictly between $r$ and $y$
must be above $r$, since it lies above some member of $F_{r-1}$.
Write $m$ for the label of $y$ and take $x=m-1$. We have
$9\le m\le31$ by Proposition~\ref{rank}. Indeed, $M_y=h_1+h_2-1$
for code $3$, $M_y=h_3$ for code $5$, and $h_i\le i+1.8$,
$w_y<24$ suffice.

Erase $y$ and count the elements of $[4,m-1]$ at or before $x$.
Include also the unique element of $[3]\setminus D_y$ if it
follows the last element of $D_y$. All the elements counted in
this way lie after $T_y$ and at or before $x$. Take $B=m-3$,
$a=5$ for $m=9$ and $a=6$ otherwise. At least $a$ elements
of $[4,m-1]$ always count, since $4,\ldots,r$ and $x$ do.
Each of the others counts with probability at least $c$.

For code $3$, the extra element $3$ counts with probability
at least $p_0=c$, since $2\bef3$ suffices. For code $5$, the
extra element $2$ counts with probability at least $p_0=1-2q$,
by considering the start $13$. Corresponding lower bounds on
$M_y$ are $M_0=2.333330$ and $M_0=2.666666$, respectively.
Indeed, $h_1\ge1+(1-2q)$, $h_2\ge1+c+(1-2q)$ and
$h_3\ge2+c$ by the three starts. The chord bound now gives
\[
 z=\sqrt a+\frac{p_0+c(B-1-a)}{\sqrt a+\sqrt B}.
\]
For each of the two codes and every $9\le m\le31$,
the routine \texttt{slot\_tail} in \texttt{coverage.py}
checks $z\ge2q\sqrt B$ and
\[
 M_0+0.44+1.0938(1+z^2/q)/2>m+2.8.
\]
This contradicts $h_{m+1}\le m+2.8$, by the gap bound of
Proposition~\ref{imp:main}. When the order in $F_{r-1}\setminus\{r\}$
is unknown, the calculation uses this test only if the set is
nonempty and every member has code $3$ or $5$.

\section{First-place probabilities after deleting an ideal}\label{rates}
For an ideal $J$, say that $i$ is \defnb{available} after $J$ if
$i\notin J$ and $D_i\subseteq J$. In this case write
$J+i=J\cup\{i\}$ and let
\[
 \pi_i(J)=\frac{e(P\setminus(J+i))}{e(P\setminus J)}
\]
be the probability that $i$ comes first in a uniform extension of
$P\setminus J$. Equivalently, $\pi_i(J)$ is the probability that
$i$ comes next, given any particular initial segment with set
of elements $J$. To quantify how this probability changes as we
extend the initial segment, we use the following volume inequality.

\begin{thm}[{\rm\defna{Brunn--Minkowski inequality}~\cite[Thm.~4.1]{Gar02}}]\label{thm:bm}
Let $A,B$ be nonempty compact convex sets in $\mathbb R^d$,
where $d\ge1$. For $0<t<1$ we have
\[
 |(1-t)A+tB|^{1/d}\ge(1-t)|A|^{1/d}+t|B|^{1/d},
\]
where $|\cdot|$ denotes $d$-dimensional volume.
\end{thm}

\begin{lemma}[{\rm\defnb{Deleting an ideal}}]\label{moment}
If $J\subseteq K$ are ideals and $i$ is available after both, then
\[
 \pi_i(J)\le\pi_i(K)\le(1+|K\setminus J|)\pi_i(J).
\]
Let $R_i=\{x:f(x)\le T_i\}$ be the random ideal at the
appearance of the last predecessor of $i$. For every such $J$,
\[
             p_i\le \pi_i(J)(1+\Eb|R_i\setminus J|).
\]
\end{lemma}
\begin{proof}
The first assertion is immediate when $J=K$. Suppose
$l=|K\setminus J|>0$. Work on the exponential cone for
$P\setminus(K+i)$, with floor zero. Let $X$ be the first
successor time of $i$, or the ceiling, and let $Y^l$ be the
volume of the region of legal times for reinserting $K\setminus J$.
All the elements of $K\setminus J$ are incomparable with $i$,
so the joint insertion volume is $XY^l$. Taking ratios of
extension counts gives
\[
 \frac{\pi_i(K)}{\pi_i(J)}
  =\frac{\Eb(XY^l)}{(\Eb X)(\Eb Y^l)} .
\]
Both $X$ and $Y$ are increasing in the remaining coordinates.
Thus the ratio is at least one by Theorem~\ref{thm:fkg}.

For the reverse bound, note that $Y$ is concave. Indeed, write
$C(z)$ for the region of legal times given the remaining
coordinates $z$. For $0<t<1$ we have
\[
 (1-t)C(z)+tC(z')\subseteq C((1-t)z+tz'),
\]
so the claim follows from Theorem~\ref{thm:bm}.
Since $X$ is concave as well, both $X$ and $Y$
have log-concave survival functions by Theorem~\ref{thm:prekopa}.

By H\"older's inequality and Lemma~\ref{lem:log-moments} applied
to $X$ and $Y$, we obtain
\[
 \Eb(XY^l)\le(\Eb X^{l+1})^{1/(l+1)}
 (\Eb Y^{l+1})^{l/(l+1)}
 \le\frac{(l+1)!}{l!}\,\Eb X\,\Eb Y^l.
\]

Finally, $p_i=\Eb\pi_i(R_i)$, by conditioning on the initial
segment through $T_i$. Since $i$ is available after $R_i\cup J$,
we have
\[
 \pi_i(R_i)\le\pi_i(R_i\cup J)\le(1+|R_i\setminus J|)\pi_i(J).
\]
Take expectations.
\end{proof}

\begin{lemma}\label{aux-deletion}
Deleting an ideal weakly decreases the expected rank of each
remaining element and the expected first rank in each fixed
nonempty set of remaining elements.
\end{lemma}
\begin{proof}
On the smaller exponential cone, reinserting the deleted ideal
multiplies the weight by an increasing volume. The time of
each element and the minimum of a fixed set of times are also
increasing. Apply Theorem~\ref{thm:fkg} and use the
conditional expectations given the order.
\end{proof}

Suppose that $i$ is available after $J$ and that every element
outside $J$ has at least $l$ predecessors in $P$. We obtain
\begin{equation}\label{eq:rates}
 \pi_i(J)\ge\frac1{2(h_i-l)-1},\qquad
 \pi_i(J)\ge\frac1{2h_i-M_i-1}.
\end{equation}
Indeed, the first $l$ elements of $f$ necessarily lie in $J$.
Condition on these elements in order, then delete the remaining
part of $J$. By Lemma~\ref{aux-deletion}, the mean rank of $i$
in $P\setminus J$ is at most $h_i-l$, after averaging over the
initial segments. By Lemma~\ref{lem:insert} it is at least
$(1+1/\pi_i(J))/2$. This proves the first inequality.
For the second, in $P\setminus D_i$ the expected first successor
rank of the minimal element $i$ is twice its mean rank, hence
at least $1+1/\pi_i(D_i)$. By Lemma~\ref{aux-deletion} it is at
most $h_i+w_i$. Now use $\pi_i(J)\ge\pi_i(D_i)$. If $i$ has no
successor, we may adjoin a greatest element.

\subsection{Three possible starts}
\begin{lemma}\label{split}
Let $|P|>3$, $w(P)\le5$ and $\delta(P)\le q$. Suppose $P$ is
connected, the only minima are 1 and 2, the only point of code
1 is 3 and there is no code 2.
The classes of codes 3 and 5 are both nonempty. If one is a
singleton, its member has smaller label than every member of
the opposite class. In particular the classes cannot both be singletons.
\end{lemma}
\begin{proof}
Let $S=P\setminus[3]$. Every member of $S$ is above $1$ and
above at least one of $2,3$. Indeed, a first exception would have
code $0,1$ or $2$. Partition $S$ according as the element lies
above $2$ alone, $3$ alone, or both, among these two points. In
a uniform extension of $S$, let $U,V$ be the lengths of the initial
runs entirely in the first and second parts, respectively. Write
$u=\Eb_S U,\ v=\Eb_S V,\ N=3+2u+v$.
For each such order there are $1+U$ ways to insert 3 after
each of the starts $12,21$ and $1+V$ ways to insert 2 after
$13$. Thus for any event $E$ on the order of $S$,
\[
 \Pb_P[E]=\frac{\Eb_S[(3+2U+V)\ind_E]}{N},\qquad
 (1+u)/N,\ (1+v)/N\in[1-2q,q].
\]
The interval follows from the three starts in
Section~\ref{aux-tail}. In particular, both $(1+u)/(1+v)$
and its reciprocal are at most $\beta=q/(1-2q)<1.000007$.

The minimal elements of $S$ on the first two sides have codes
$3$ and $5$, respectively. Whenever either side is nonempty,
its first-place probability in $S$ exceeds $1/64$. Indeed, an
element $i$ of the corresponding code has $h_i<32$ by $w_i<24$
and the predecessor bounds, so apply~\eqref{eq:rates} at $[3]$
with $l=0$. Both sides cannot be empty by connectedness, and
a zero run on just one side would contradict the ratio bound.
Let $a_0,b_0$ be the two first-place probabilities. Then
$u\le a_0/(1-a_0)$ and $v\le b_0/(1-b_0)$, since throughout
either run the initial minimal elements outside its part remain
available with at least their initial probabilities. As $a_0+b_0\le1$,
this implies $uv\le1$, whence $u,v\le2\beta-1<1.01$ and $N<6.03$.

Let $j$ be the unique element in one of the two code classes,
and $i$ any element of the other. Let $Y,X$ be the corresponding
expected initial run lengths, respectively.
Put $b=\Pb_S[j\text{ first}],\ a=\Pb_S[i\text{ first}]$.
Since $Y>1/64$,
\[
 a\le X\le\beta(1+Y)-1<1.001Y\le1.001b/(1-b).
\]
A positive run on the side of $j$ forces $j\bef i$. Thus, if
$\Pb_P[j\bef i]\le q$, the preceding formula for $\Pb_P$ gives
\[
 \Pb_S[j\bef i]\le(qN-Y)/3
 \le(1+(3q-1)N)/3 < 0.33334 .
\]
Here we used $1+Y\ge(1-2q)N$. Since $i,j$ are minimal in $S$,
Lemma~\ref{aux-ratio} gives $b/a<(7/8)(1-0.84b)$, contradicting
$b/a\ge(1-b)/1.001$ for $b\le0.33334$. These scalar comparisons
are checked in \texttt{scalars.py}. Thus $j$ has the smaller
label, as desired.
\end{proof}

\subsection{An upper bound from earlier labels}
Let $x<y$ and suppose $y$ is available after an ideal
$J\subseteq[x-1]$. Put
\[
 l=1+\#\{v\in D_x:J\subseteq D_v\},\qquad b=|\Max J\setminus D_x|.
\]
The probability that all of $J$ precedes $x$ is at least $c^b$.
Indeed, fix the time of $x$ at zero and apply
Theorem~\ref{thm:fkg} to the $b$ decreasing events
$v\bef x$ for $v\in\Max J\setminus D_x$, each of probability
at least $c$. On completion of $J$ before $x$, either $y$ has
already appeared or at least $l$ positions remain through the
earliest possible appearance of $x$. At each such step the
conditional probability of choosing $y$ while it is missing
is at least $\pi_y(J)$ by Lemma~\ref{moment}. Consequently
\[
 q\ge c^b(1-(1-\pi_y(J))^l).
\]
If $b=0$ one has the stronger
\[
 c\le(1-p_y)^{\#\{v\in J:D_y\subseteq D_v\}}(1-\pi_y(J))^l
\]
since all elements of $J$ precede $x$. Apply~\eqref{aux-block}
to the indicated subset of $J$ before its completion, then use
the same $l$ positions as above.

\subsection{Bounding the excess in Lemma~\ref{moment}}
We give two estimates for $\Eb|R_i\setminus J|$ that will be used
in the calculation. First, we have the identity
\[
 \Eb|R_i\setminus J|=M_i-|D_i|
     -\sum_{j\in J\setminus D_i}\Pb[f(j)\le T_i].
\]
If $D_i=\varnothing$ the excess vanishes. Otherwise let $h=\max D_i$
in label order. Each summand is at least $c$ for $j<h$. For
$j>h$ with $D_j\subseteq D_h$, use~\eqref{eq:nested} on $h,j$.

For the second estimate, suppose we know the elements of
$[r]\cup F_b$ with $b<r$, as in Section~\ref{records}. Call
these elements named. If an element outside $J$ precedes $T_i$,
it is either a named element $v$ which is not above all of $D_i$,
or lies strictly above some $v\in F_b$ which is not above all
of $D_i$. Its rank is at least $1+|D_v|$ in the first case and
$2+|D_v|$ in the second. Let $l$ be the minimum of these bounds.
If neither case is possible, the excess is zero. Otherwise
\[
 \Eb|R_i\setminus J|\le\sum_{j\ge l}\Pb[T_i>j].
\]
When $D_i=\{1\}$ and the only minimal elements are $1,2$, the
sum is at most $\sum_{j\ge l}q^j=q^l/c$. When $D_i=\{1,3\}$
in the three-start case of Section~\ref{aux-tail}, for $l\ge2$
it is at most $2q(0.500002)^{l-2}/0.499998$. Indeed, $3$ is
absent from the first two positions with probability at most
$2q$. The probability of choosing $3$ immediately after an
initial $1$ is at least $(1-2q)/(1-q)>0.499998$, and this lower
bound persists as long as $3$ is missing.

\section{Initial segments with arbitrary continuations}\label{records}

We are now ready to explain the branching procedure in the proof of
Theorem~\ref{connected}. Recall that $1,\ldots,n$ is the order of
increasing height. There are two orders to keep track of here. We
specify the first several elements in the height order. We then ask
how a random linear extension can begin, given this information.
Even the first element in the random extension can have a rather
large label.

\subsection{The records}
At stage $k$ put $r=k+1$. Our \defnb{record} consists of the codes
of $1,\ldots,r$, in this order, followed by the codes of the remaining
elements of $F_k$, in weakly increasing order. We call the elements
in the record \defnb{named}. Recall that
$F_k=\Min(P\setminus[k])$, so $r\in F_k$ and the record has at
most $k+5$ entries. We know the labels of $1,\ldots,r$ exactly.
Among the remaining elements of the record, we may order those with
the same code by increasing label. For two different codes in this
last part of the record, the order of the codes gives us no information
about the order of the labels.

It is often convenient to treat several records at once. To this end,
fix $0\le b\le k$ and consider the \defnb{projection}
\[
                         T=[r]\cup F_b.
\]
It suffices to retain $[r]$ and those of the remaining codes that
are less than $2^b$. Indeed, an element outside $[r]$ is minimal
after deletion of $[b]$ precisely when all its predecessors belong
to $[b]$. We refer to $b$ as the \defnb{cut}. A certificate specifies
$b,r$ in this order, with the cut denoted by \texttt{k} in the program.

Note that $T$ is an ideal, that every predecessor of a member of $T$
has a known label, and that every element outside $T$ lies strictly
above some member of $F_b$. We may always adjoin a chain above the
whole poset so that there is an element outside $T$ and so that all
subsequent labels used in the estimates exist. This preserves the width,
the balance constant and the joint distribution of the ranks of the
original elements. In applying connectedness we always return to the
original poset.

\subsection{The first exit}
Read the linear extension in order and stop as soon as we encounter
an element outside $T$. Call this element the \defnb{mark}. The set
$I$ preceding the mark is an ideal of $T$ and meets $T\setminus[b]$,
since the mark lies above a member of $F_b$. Call the ideals with this
property \defnb{admissible}.

Fix $I$ and a linear extension of $I$. Let $\lambda_I$ be the probability
that $f$ begins with this particular extension and the next element
is the mark. This is independent of the choice of the extension of $I$.
Indeed, even after specifying the identity of the mark, the possible
continuations depend only on the set $I$. Put $\lambda_I=0$ for
inadmissible ideals.

For an ideal $J$ of $T$, let $W_J$ be the probability that $f$ begins
with a given linear extension of $J$. Write $B(J)=\Min(T\setminus J)$,
and recall that $J+i=J\cup\{i\}$. We have
\begin{equation}\label{eq:stopped}
 \begin{aligned}
 &\lambda_I\ge0,\qquad
     1=W_\varnothing=\sum_{I}e(I)\lambda_I,\\
 &W_J=\lambda_J+\sum_{i\in B(J)}W_{J+i}
     =\sum_{I\supseteq J}e(I\setminus J)\lambda_I .
 \end{aligned}
\end{equation}
The first expression for $W_J$ follows by considering the next
element, and the second by considering the ideal just before the mark.
In particular, for $i\in B(J)$,
\[
                     \pi_i(J)=\frac{W_{J+i}}{W_J}.
\]
Note that $W_J>0$ since $J$ is an ideal of $P$. We use $l_i(J)$
and $u_i(J)$ for lower and upper bounds on $\pi_i(J)$, omitting $J$
when it is clear.

The importance of~\eqref{eq:stopped} is that the number of unknowns
is bounded in terms of $k$ alone. The part of $P$ outside $T$ can
be arbitrarily large.

\subsection{An example}
Take $k=2$ and the record $(0,0,1,2,3)$. The projection at $b=1$
consists of $1,2,3$, with the single relation $1\prec3$. The mark
must follow at least one of $2$ and $3$. Thus the admissible ideals
are $2,12,13,123$, where we abbreviate a set of labels by a string.
By~\eqref{eq:stopped},
\[
  1=\lambda_2+2\lambda_{12}+\lambda_{13}+3\lambda_{123},\qquad
  W_1=\lambda_{12}+\lambda_{13}+2\lambda_{123}.
\]
Indeed, of the three orders $123$, $132$ and $213$ of the full ideal,
exactly two begin with $1$. A lower bound $l$ on the probability that
$1$ comes first therefore gives
\[
 l\lambda_2+(2l-1)\lambda_{12}+(l-1)\lambda_{13}
                 +(3l-2)\lambda_{123}\le0 .
\]
This is the simplest of the inequalities we use below.

\subsection{The initial bounds}\label{ss:record-bounds}
We first give upper bounds $H_i$ on the heights of the named elements.
For a known label $i$ take $H_i=i+1.8$. For a remaining name with
$D_i\ne\varnothing$, take $j=\max D_i$ in the height order and put
\[
 H_i=25.2+H_j+q\sum_{t\in(\Max D_i)\setminus\{j\}}H_t,
\]
rounding up to the nearest thousandth. Take $H_i=25.2$ when
$D_i=\varnothing$. To see this, stop at $j$. Each other maximal
predecessor $t$ is still missing with probability at most $q$, and
its conditional expected remaining rank is at most $h_t$ by
Lemma~\ref{aux-deletion}.
Now use $h_i=M_i+w_i$ and Proposition~\ref{rank}. We have deliberately
left some room in these estimates to allow subsequent improvements.

In the first bound in~\eqref{eq:rates}, take $l$ to be the least of
the numbers $|D_i|$ for $i\in T\setminus J$ and the minimum size of
an admissible ideal. Indeed, the predecessors of any element outside
$T$ contain an admissible ideal, namely their intersection with $T$.

A minimal element other than $1$ comes first with probability at
most $q$. If $1,2$ are the only minimal elements, then
$\pi_1(\varnothing)\ge c$ and $\pi_2(\{1\})\le q/c<0.500002$,
by interchanging the first two entries. In the case of the three
possible starts $12,21,13$ in Section~\ref{slot}, the first two
starts have the same probability, which lies in $[c/2,q]$.
Indeed, $13$ implies $3\bef2$, and $21$ implies $2\bef1$.
Consequently $\pi_1(\varnothing)\le2q$, $\pi_2(\varnothing)\ge1-2q$
and the two possible next probabilities after $1$ lie in
$[0.499998,0.500002]$.

A minimal element has label at most $14$ by Section~\ref{shift},
so its height is at most $15.8$. When there are just two minimal
elements, $h_1\le1/c<1.501$. In the three-start case, $h_1\le1+q$ and
$h_3\le2+2q/0.499998<3.336$. Indeed, $3$ is missing after two
entries with probability at most $2q$, and at every subsequent step
while missing it comes next with probability at least $0.499998$.
For an element $i$ available just after $D_i$, use
$\pi_i(D_i)\le p_i\le1/w_i$, $w_i=h_i-M_i$, the displacement bound
and both inequalities in~\eqref{eq:nested}. Finally, if $1,2$ are
the only minimal elements, then
$\Eb\max\{f(1),f(2)\}=h_1+h_2-1$.

\subsection{Improving the intervals}
At every ideal $J$ of $T$ we have
\begin{align*}
 &\sum_{i\in B(J)}\pi_i(J)\le1
   &&\text{(equality if $J$ is inadmissible)},\\
 &\pi_i(J)\le\pi_i(J+h)\le2\pi_i(J)
   &&(i,h\in B(J),\ i\ne h),\\
 &\pi_i(J)\pi_h(J+i)=\pi_h(J)\pi_i(J+h)
   &&(i,h\in B(J),\ i\ne h),\\
 &\sum_{h\in B(J+i)}\bigl(\pi_h(J+i)-\pi_h(J)\bigr)\le\pi_i(J)
   &&(i\in B(J)).
\end{align*}
In the last sum we put $\pi_h(J)=0$ if $h$ is unavailable after $J$.
The first three relations follow from~\eqref{eq:stopped},
Lemma~\ref{moment} and interchange, respectively. For the last,
observe that removing $i$ can only increase the total probability
of starting with an element outside $T$, by Lemma~\ref{moment}.
Every term on the left is nonnegative. To bound one of them from above
we subtract lower bounds for the others from the right hand side.
We also use $\pi_i(J)\le(1+|J|-|D_i|)\pi_i(D_i)$.

These relations improve the intervals by substitution, using division
only with positive denominators. We make at most nine passes in
alternating directions, rounding outwards to multiples of $10^{-6}$.
Every intermediate bound is valid, so convergence is immaterial.

\section{Linear inequalities for a fixed record}\label{tests}

Our aim is to rule out all nonnegative weights $\lambda_I$ satisfying
\eqref{eq:stopped} and the inequalities imposed by $\delta(P)\le q$.
For this purpose we write each inequality as a linear form in $W_J$
and $\lambda_J$ which must be nonpositive. By~\eqref{eq:stopped},
we can eliminate the $W_J$ at the very end. A nonnegative linear
combination with a strictly positive coefficient at every admissible
$I$ will then give the desired contradiction. We describe the
inequalities in turn, giving in parentheses the letters used in the
certificates.

\subsection{First probabilities and the mark (\texttt{M})}
For $i\in B(J)$ we have
\[
 l_iW_J\le W_{J+i}\le u_iW_J,\qquad
 l_i\lambda_J\le\lambda_{J+i}.
\]
For the last inequality, fix the identity of the mark following $J$.
By Lemma~\ref{moment}, the conditional probability that $i$ comes
immediately afterwards is at least $\pi_i(J)$. Interchange $i$ and
the mark. This is an injection since $i$ was already available and
the mark cannot lie below a member of the ideal $T$. Thus the last
inequality holds even with $\pi_i(J)$ in place of $l_i$.

\subsection{Products (\texttt{B})}
For distinct $i,h\in B(J)$, put
\[
 X=W_{J+i}/W_J,\qquad Y=W_{J+h}/W_J,\qquad Z=W_{J+i+h}/W_J.
\]
By Lemma~\ref{moment}, $XY\le Z\le2XY$. If $u,v$ are both lower
bounds or both upper bounds for $X,Y$, respectively, we obtain
\[
             uY+vX-uv\le Z
\]
by expanding $(X-u)(Y-v)\ge0$. With one lower and one upper bound,
we obtain $Z\le2(uY+vX-uv)$. Multiply through by $W_J$.
In the first inequality we may also take $Y=\lambda_J/W_J$ and
$Z=\lambda_{J+i}/W_J$, since the interchange with the mark gives
$XY\le Z$. In this case we bound $Y$ by using
$Y=1-\sum_{h\in B(J)}\pi_h(J)$.

\subsection{Using one probability several times (\texttt{C})}
Fix $J$, an element $i\in B(J)$ and an upper bound $u$ on
$z=\pi_i(J)$. For every ideal $K$ of $T$ containing $J$ and
missing $i$, put $G_K=(u-z)W_K\ge0$. By Lemma~\ref{moment}
and the interchange with the mark, we have
\[
 G_K\ge uW_K-W_{K+i},\qquad
 (u-z)\lambda_K\ge u\lambda_K-\lambda_{K+i}.
\]
These lower bounds can be used recursively. Indeed, let
$A\subseteq B(K)\setminus\{i\}$ and $\eta\in\{0,1\}$. For every
$d>0$ with $d\ge1-\sum_{h\in B(K)\setminus A}l_h(K)$, we have
\[
 dG_K\ \ge\ \sum_{h\in A}G_{K+h}
              +\eta\bigl(u\lambda_K-\lambda_{K+i}\bigr).
\]
To see this, multiply the recursion for $W_K$ in~\eqref{eq:stopped}
by $u-z$ and use $(u-z)W_{K+h}\ge l_h(K)G_K$ for each omitted
element $h$. The term for the mark may be bounded below by zero
or by the preceding inequality.

At each $K$ we may therefore use zero, $uW_K-W_{K+i}$, or the
recursive lower bound. At $K=J$ we have $G_J=uW_J-W_{J+i}$
exactly. Subtracting this expression from any of the resulting
lower bounds gives the required linear inequality. In this way
we can use the same unknown probability $z$ in several different
initial segments.

\subsection{Comparing two elements (\texttt{I})}
Suppose we know that $x<y$ in the height order. We seek a lower bound
on $\Pb[y\bef x]$, which we then compare with $q$. Whenever the
ideal $I$ preceding the mark contains at least one of $x,y$, the
comparison is determined by the order of $I$. We count the orders
in which $y\bef x$ and multiply by $\lambda_I$. Suppose now that
both elements are missing.

For any subsequent initial segment, let $K$ be its intersection
with $T$. Stop this time when the first of $x,y$ appears. Give value
$1$ if this is $y$, and $0$ otherwise. Working backwards from these
values, put
\[
 D=\min_{i\in B(K)} V(K+i),\qquad
 V(K)=D+\sum_{i\in B(K)}l_i(K)\bigl(V(K+i)-D\bigr),
\]
rounding down to multiples of $10^{-6}$. Indeed the probability that
the next \emph{named} element is $i$ is at least the probability
that the very next element is $i$. The latter is at least $l_i(K)$
by Lemma~\ref{moment}, however many exterior elements have appeared.
Assigning the remaining mass to a smallest value proves by induction
that $V(I)\lambda_I$ is a lower bound on the contribution per order
of $I$.

There is a second estimate if $y\in B(I)$. Take $0\le a\le l_y(I)$,
put $s=1-a$, and write
\[
 L_h=1-s^h,\qquad C_h=\sum_{j=1}^{h-1}ja s^{j-1},
 \qquad 1\le h\le32 .
\]
If $x$ is unavailable, we may use $L_h\lambda_I$ whenever
$h\le1+|D_x\setminus I|$. Indeed $x$ cannot appear before the
$h$-th step after the mark, and at each of the first $h$ steps
while missing, $y$ is chosen with probability at least $a$.
If $x$ is available, we may use
\begin{equation}\label{eq:mark-pair}
 L_h\lambda_I-C_h B,\qquad
 B=2u_x(I)\lambda_I\ \ \text{or}\ \ B=\lambda_{I+x}.
\end{equation}

For the proof, fix the identity of the mark and let $b'$ be the
probability that $x$ comes next. Write $c_j$ for the probability
that $x$ appears at step $j$ after the mark and precedes $y$.
We have $c_1=b'$ and $c_{j+1}\le s c_j$. Indeed, move $x$ one place
to the left. This gives an injection into the orders counted by
$c_j$ in which $y$ does not immediately follow $x$. The latter
restriction costs a factor of at most $s$. If $P_j$ is the probability
that $y$ appears by step $j$ and precedes $x$, then $P_0=0$ and
\[
 P_{j+1}\ge P_j+a\left(1-P_j-\sum_{v=1}^jc_v\right).
\]
Thus $P_h\ge L_h-b'C_h$ by iteration, keeping completed events
fixed past the end of the list. After summing over the mark, the
contribution of $b'$ is bounded above by either expression for $B$
in~\eqref{eq:mark-pair}, by Lemma~\ref{moment} or by interchange.

\subsection{Vanguard probabilities (\texttt{Y}, \texttt{V}, \texttt{R})}
If $D_i\subseteq I$, the event $f(i)=T_i+1$ is decided by the
order of $I$ and the occurrence of the mark, even when $i\notin I$.
Otherwise stop when the last predecessor of $i$ appears and put
$K=I\cup D_i$. The conditional probability that $i$ comes next lies
between
\[
 l_i(K)\qquad\text{and}\qquad
 1-\sum_{\substack{j\in B(K)\setminus\{i\}\\D_i\subseteq D_j}}l_j(K).
\]
Indeed, every $j$ in the sum had to wait for the completion of $D_i$.
Now apply Lemma~\ref{moment} to account for any additional deletions.

In test \texttt{Y} we subtract the resulting upper estimate of $p_i$
from a required lower bound. In test \texttt{V} we subtract a required
upper bound from the resulting lower estimate. Initially we use
$p_i\ge\max\{1/32,1/(2(H_i-|D_i|)-1)\}$, by Proposition~\ref{rank}
and~\eqref{eq:wait}, and the first bound in~\eqref{eq:nested}.
For $x<y$ and $D_y\subseteq D_x$, test \texttt{R} uses
\[
 p_y\le0.875(1-0.84t)^2p_x+0.84t^2.
\]
This follows by replacing $u/(1-0.84u)$ by its tangent at $t$
in the second inequality in~\eqref{eq:nested}. Equivalently, the
difference in the tangent inequality is a nonnegative multiple of
$(u-t)^2$. The certificate records $100t$ as an integer between $0$ and $50$. We use a
lower estimate on the left and an upper estimate on the right.

\subsection{Heights and waiting times
(\texttt{H}, \texttt{G}, \texttt{J}, \texttt{L}, \texttt{D}, \texttt{K})}
Let $s=|I|+1$ be the position of the mark. The ranks of the elements
in $I$ are known. For $i\in T\setminus I$ put $l=|D_i\setminus I|$.
The conditional mean rank of $i$ is at least $s+1+l$ and at most
$s+H_i$ by deletion. If $l=0$, we can replace $H_i$ here by
$\min\{H_i,1/l_i(I)\}$, by summing a geometric series.

We know $T_i$ exactly if $l=0$. Otherwise $T_i\ge s+l$, and its
conditional expectation is at most $s$ plus the sum of the upper
bounds on the remaining ranks of the missing maximal predecessors.
The wait is known for $i\in I$ and is at least one otherwise.
For a missing $i$ with $l=0$ we may also subtract the known $T_i$
from a lower bound on its conditional mean rank.

Suppose $i$ is missing and $l=0$. A further lower bound on the
contribution of the rank measured from the mark, per order of $I$, is
\[
                     h\lambda_I-\binom h2 B,\qquad 1\le h\le32,
\]
with either choice of $B$ in~\eqref{eq:mark-pair} for $x=i$.
Indeed, a minimal element has probability at most its first-place
probability of appearing at any given rank, by moving it to the
front. Sum the first $h$ bounds on the survival probability.
In particular the second choice of $B$ gives a negative term in
$\lambda_{I+i}$, which we keep.

We can also count only the remaining named elements. For an ideal
$J$ of $T$ put $R(J)=0$ if $i\in J$, and otherwise put
\[
 D=\min_{h\in B(J)}R(J+h),\qquad
 R(J)=1+D+\sum_{h\in B(J)}l_h(J)\bigl(R(J+h)-D\bigr).
\]
As in test \texttt{I}, induction shows that $R(I)$ is a lower bound
on the conditional mean rank after the mark. This is the option
denoted by \texttt{u}. For $l>0$ we use this improvement only for
the rank. For $l=0$ we use it for both the rank and the wait.

We employ the preceding substitutions in the following inequalities.
In each case, a positive term is replaced by a lower estimate and a
negative term by the negative of an upper estimate.
\begin{itemize}
\item Test \texttt{H} uses an upper bound on a height. In particular,
for a known label $i$ preceding a minimal element, Section~\ref{shift}
gives
\[
 h_i\le0.6666(i+1)+0.67933\cdot2.8+
                (0.67933-0.6666)\cdot14-0.0974 .
\]
\item Tests \texttt{G} and \texttt{J} use the next gap and the
displacement bound to give
\[
 h_i+0.0938w_i+0.44=M_i+1.0938w_i+0.44\le i+2.8.
\]
For \texttt{J} use also $w_i\ge h+1-\binom{h+1}2p_i$, by the
same survival estimate applied after the last predecessor.
\item Test \texttt{L} uses the gap between consecutive known labels,
at least $w_i$ if comparable and at least $0.6666$ otherwise.
\item Test \texttt{D} uses the bound
$1.2499h_x-0.2499M_y+0.33333+0.2083m\le h_y$
from Lemma~\ref{save}. In \texttt{K} we further replace $h_y$ by
an upper bound.
\end{itemize}

\subsection{The next label outside the record (\texttt{X}, \texttt{O})}
A certificate of type \texttt{Q} makes the additional assumption
that $b=r-1$ and the element $z$ with label $r+1$ is outside $T$.
Then $x=r$ satisfies $x\prec z$. Indeed, $z$ becomes available
upon deletion of $r$. Each $y\in F_b\setminus\{x\}$ has label at
least $r+2$, so $\Pb[y\bef z]\le q$. This permits us to treat
several possible predecessor sets of $z$ at once.

In test \texttt{X} we bound $\Pb[y\bef z]$ from below. Every
occurrence of $y$ before the mark contributes. If both $x,y$ are
missing, use the recursion in test \texttt{I}, with a change at
the first appearance of $x$. At that time $z$ is still missing,
so we assign value $l_y(J)$ if $y$ is then available at the
named ideal $J$, and zero otherwise. Finally, suppose $x\in I$,
$y\notin I$ and $y\in B(I)$. Put $J=I\setminus\{x\}$. This is an
ideal since $x$ is maximal in $T$. By the interchange in test
\texttt{M}, at least $l_x(J)\lambda_J$ of the mass per order of $I$
has a mark which does not lie above $x$. This holds for every order
of $I$ since the possible marks and completions depend only on $I$.
Such a mark differs from $z$, giving the lower bound
$l_y(I)l_x(J)\lambda_J$ on the contribution per order.

Test \texttt{O} uses $h_x+w_x\le h_z\le r+1+1.69$.
For $u=x$ or $u\prec x$, if $D_y\subseteq D_u$, then
\[
 \Pb[y\bef u]+c p_y\le \Pb[y\bef u]+\Pb[f(y)=f(u)+1]
                   \le \Pb[y\bef z]\le q.
\]
The first inequality follows from Lemma~\ref{aux-slot} applied
to the event $u\bef y$, which has probability at least $c$.
The second follows from $u\prec z$. We may therefore strengthen
test \texttt{I} by this amount. In the placement calculation below,
the position $r+1$ is reserved for an unnamed element. In the upper
bound on first probabilities in Section~\ref{rates}, we may use
$z$ as the earlier element, retaining just the guaranteed predecessors
$D_x\cup\{x\}$.

\section{Locating the remaining elements in the height order}\label{place}

So far, the elements of $F_b\setminus[r]$ have played a rather
special role. We know their predecessor sets exactly, but we have
used little information about their labels. We now show how to
estimate these labels without specifying all intervening elements.

\subsection{Bounds on the individual elements}
For each named element $i$ we keep intervals for $h_i,M_i,w_i,p_i$.
We start with the bounds in Section~\ref{records} and
Proposition~\ref{rank}, using $1\le w_i\le24$ and $1/31\le p_i\le1$.
For a known label $j$ we use $j-1.69\le h_j\le j+1.69$. For each
remaining element we use $r+1$ as a lower bound on its label,
or $r+2$ in case \texttt{Q}. The small loss in the constants here
allows us to use the intervals in the certificates without any
modification. We also apply Section~\ref{shift}.
In bounding the height of an earlier element by means of a later
minimal element or a child of $1$, we may use the greatest possible
label of the latter, since $0.67933>0.6666$.

We use the following inequalities, solving for either side whenever
this improves a bound.
\begin{enumerate}
\item We have $M_i\ge |D_i|$ and $M_i\ge h_x$ for all $x\prec i$.
In addition to the upper bound using maximal predecessors in
Section~\ref{ss:record-bounds}, we have
\[
 M_i\le\sum_{x\in D_i}h_x-\binom{|D_i|}2 ,
\]
since the ranks other than the greatest sum to at least the subtracted
quantity. The initial upper bound $100$ on $M_i$ is more than
sufficient. Indeed, the verifier allows at most $19$ names, hence
at most five maximal predecessors with labels at most $19$.
It follows that $M_i\le20.8(1+4q)<49$. We then use
\[
 h_i=M_i+w_i,\qquad (1+1/p_i)/2\le w_i\le1/p_i .
\]
\item For $i<j$ use $h_j-h_i\ge g_0(w_i,w_j)$ and, for each
$t=2,\ldots,15$ and $v\in\{i,j\}$, use
\[
 h_j-h_i\ge\min\left\{0.222220\mu_v+0.333330-qt,\
                       0.07254\mu_v+0.5-\frac{1}{4t}\right\}.
\]
Indeed, for incomparable elements apply the first bound
in~\eqref{eq:inverse} if $\ell\le t$ and the second otherwise.
For comparable elements the waiting time bound suffices.
An upper bound on the height of the next label now gives an upper
bound on the current height. It can be advantageous to keep $w_i$
in the form $h_i-M_i$ until the very last step. For example,
$h_j-h_i\ge0.387+0.0735(w_i+w_j)$ gives
\[
 1.0735h_i\le0.9265h_j+0.0735(M_i+M_j)-0.387.
\]
\item For $i<j$ with $D_j\subseteq D_i$ use Lemma~\ref{save}
and~\eqref{eq:nested}. In particular, by~\eqref{eq:H},
\[
 p_j\le\frac{q}{c(h_i-M_j+qm/2)}
\]
when the denominator is positive. For a lower bound on $h_i$ count
each predecessor with weight one and each other earlier label with
weight $c$, in addition to $i$ itself. For each known later element
$j$ add a lower bound on $\Pb[j\bef i]$, using the larger of the
two bounds from Section~\ref{nest} when applicable. For $i$ outside
$[r]$ we may restrict the first count to $[r]$ and the second to
later members of the same code class.
\item For $i\prec j$ we have
\[
 h_j\ge 2h_i-M_i+\sum_{\substack{v\ne j\\i\prec v}}\Pb[v\bef j].
\]
Indeed, each successor of $i$ preceding $j$ occurs between ranks
$S_i$ and $f(j)-1$, and $\Eb S_i=h_i+w_i$. In the sum we may keep
only known successors. For a known earlier successor we use $1$ if
it is a predecessor of $j$ and $c$ otherwise. For a known later
successor $v$ with $D_v\subseteq D_j$ we may use the first
bound in~\eqref{eq:nested}.
\end{enumerate}

The class \texttt{Envelope} makes nine passes, rounding outwards
to multiples of $10^{-6}$. These bounds can be used in
Section~\ref{tests}, in~\eqref{eq:rates}, and in the upper bound on
first probabilities in Section~\ref{rates}. In particular,
$\pi_i(D_i)\le p_i$ by monotonicity up to the appearance of the
last predecessor. More generally, Lemma~\ref{moment} gives
\[
 \frac{p_i}{1+\Eb|R_i\setminus J|}\le\pi_i(J)
                    \le(1+|J\setminus D_i|)p_i .
\]

\subsection{Two children of the first element}\label{ss:joint-open}
Suppose $1,2$ are the only minimal elements, and $3,4$ are the only
elements of code $1$. Several of the preceding inequalities can be
improved by considering the first few positions simultaneously.
We give the details of this calculation, implemented in
the class \texttt{starts}.

In this subsection only, put $p=\Pb[f(2)=1]$, $w=1-p$. After
deleting $1$, let $\rho,a,b'$ be the first-place probabilities of
$2,3,4$, respectively, and let $v$ be the probability of starting
with $34$, equal to that of starting with $43$. Put
$t=w\rho=\Pb[f(1)=1,\,f(2)=2]$. After deleting $1,2$ let $x,y$ be
the first-place probabilities of $3,4$ and put $z=1-x-y$.
Finally let $l=\pi_2(\{1,3,4\})$.

By Lemma~\ref{moment} and interchange,
\begin{align*}
 &p\le q,\qquad p\le\rho\le0.500002,\qquad
    a+b'+\rho=1,\qquad t\le p,\\
 &ab'\le v\le2ab',\qquad a\le x\le2a,\qquad b'\le y\le2b'.
\end{align*}
If code $2$ is absent, then $t=p$. In general, conditional on an
initial $2$, the probability of a second element other than $1$
is $(p-t)/p$. These alternatives remain available after deletion of
$1$, so $z\ge1-t/p$. Write
\[
 \eta_3=a-v-\rho x,\qquad \eta_4=b'-v-\rho y.
\]
After an initial $1$, these are the probabilities of $3$ followed
by an element of code $5$, and of $4$ followed by an element of
code $9$, respectively. Indeed, after $13$ the other possibilities
are $4$ and $2$, with the mass of $132$ equal to that of $123$.
The calculation for $14$ is the same. Thus both quantities are
nonnegative, and each vanishes when its code class is absent.
If both vanish, $2v=1-2\rho+\rho z$. If codes $5,9,13$ are all
absent, then $l=1$.

Writing $13$ for the set $\{1,3\}$ in the argument of $\pi$,
and similarly for the other sets, interchange gives
\begin{align*}
 \pi_2(13)&=\rho x/a,& \pi_2(14)&=\rho y/b',\\
 \pi_4(13)&=v/a,& \pi_3(14)&=v/b',\\
 \pi_4(123)&=vl/(\rho x),& \pi_3(124)&=vl/(\rho y).
\end{align*}
Consequently $l\ge\max\{\rho,\rho x/a,\rho y/b'\}$ and
$xy\le vl/\rho\le2xy$. Also, $v\le(1-\rho)\min\{a,b'\}$, since
$2$ has probability at least $\rho$ of being next after either
$13$ or $14$.

We claim that
\begin{align*}
 q&\ge w(a+v+\eta_4 v/b'),\\
 q&\ge wb'+(p+t+2tz)y,\\
 q&\ge p-t+2tz+3txz
       \quad\text{if there is exactly one further minimum after }1,2.
\end{align*}
For the first inequality, bound $\Pb[3\bef2]$ from below by
counting the starts $13,143$, and $14$ followed by an element of
code $9$ and then $3$. In the last case the conditional probability
of $3$ is at least $v/b'$.

For the second inequality, count $4\bef3$. The start $14$ always
qualifies. After either $12$ or $21$, count $4$ or an extra minimal
element followed by $4$. This gives at least $2t(y+zy)$.
In extensions beginning with $2$ but without $21$, wait for $1$.
Neither child has yet appeared, and $4$ has probability at least
$y$ of coming next. This adds at least $(p-t)y$, proving the second
inequality. In particular $b'\le q$, since $y\ge b'$.

For the third inequality, count the extra minimum preceding $4$.
It has label greater than $4$. Every extension beginning with $2$
but without $21$ qualifies, as do the starts $12,21$ followed by
this minimum and $123,213,132$ followed by it. Apply monotonicity
after $3$ in the last three cases.

Finally, summing survival probabilities for $2$ gives
\[
 h_2\le1+w+w\min\left\{\frac{1-\rho}{\rho},
    1-\rho+\frac{2v}{l}+\frac{\eta_3}{\rho x/a}
                       +\frac{\eta_4}{\rho y/b'}\right\}.
\]
For the first estimate, use the probability $\rho$ at every step
after $1$. For the second, distinguish the possible third entries
when $2$ is still missing. After $134$ or $143$ the residual mean
is at most $1/l$. After $13$ followed by code $5$, or $14$ followed
by code $9$, it is at most $a/(\rho x)$ or $b'/(\rho y)$, respectively.

We cover the ranges of $p,\rho,b'$ by closed intervals of length
$0.0025$, starting at $0.15$, the left endpoint for $p$, and $0.08$,
respectively. The bounds $p\ge0.15$ and $b'\ge0.08$ follow
from~\eqref{eq:rates} at the known labels. In each resulting box
we apply the preceding inequalities by interval substitution,
making at most five passes.
In particular $b'(1+t+2tz)\le q$ permits us to stop increasing $b'$
as soon as the lower bounds violate this inequality. A code class
can be declared absent only when the cut includes all its possible
predecessors.

\subsection{Counting crossings}\label{ss:crossings}
We next give lower bounds on the contribution of later labels to
the sum of the heights of earlier ones. The
routine \texttt{sumcut} applies these estimates after passes two,
five and eight of \texttt{Envelope}, using \texttt{lowerVote} for
individual comparisons and \texttt{crossings} for~\eqref{cr} below.

First, let $i<j$ be incomparable, $G=h_j-h_i$ and $p=\Pb[j\bef i]$.
Then
\begin{equation}\label{eq:crosspair}
 p\ge (2.5-G)/5.5,\qquad p\ge(t-G)/2^t\quad(3\le t\le10,\ t\in\mathbb Z).
\end{equation}
Indeed, put $\ell=p/\Pb[f(j)=f(i)+1]$. By Lemma~\ref{geom:mad},
\[
 G\ge t-p\ell(1+1/\ell)^t,\qquad G\ge\ell(\log(1/p)-1).
\]
On $[1,2^{t-1}]$ the convex function $\ell(1+1/\ell)^t$ is at most
$2^t$, as is seen at the endpoints. For $\ell\ge2^{t-1}$ observe
that $2^{t-1}(\log(1/p)-1)-t+2^t p$ decreases on $(0,q]$ and is
positive at $q$, using $\log(1/q)>1.0986$.

For the first bound in~\eqref{eq:crosspair}, the interchange argument
in Lemma~\ref{lem:one}, before replacing $p$ by $q$, gives
$G\ge 2.5-p(\ell+2.5+2/\ell)$. This suffices on $[1,2]$.
On $[2,2.25]$ and $[2.25,4.25]$ use $t=3,4$, respectively.
At the two endpoints in each case,
$q(\ell(1+1/\ell)^t-5.5)\le t-2.5$, so convexity suffices.
For $\ell\ge4.25$ and $p\ge0.29$ use $G\ge0.49+0.0986\ell$.
For $p\le0.29$ the difference
$4.25(\log(1/p)-1)-2.5+5.5p$ is decreasing and positive at $0.29$,
using $\log(1/0.29)>1.22$. The latter bound follows, for example,
from the first three terms of the series for
$2\operatorname{arctanh}((1-0.29)/(1+0.29))$.

Suppose now that all elements of $D_j$ have smaller labels than $i$.
The probability $z$ that $D_j$ is completed before $i$ is at least
$c^{|(\Max D_j)\setminus D_i|}$ by positive association with $i$
pinned, as in Section~\ref{rates}. Conditional on this event, the
probability that $j$ comes immediately after completion is at least
$b=\pi_j(D_j)$ by deletion. If $D_j\subseteq D_i$ we may use
$b=p_j$. For $l=1+\#\{v\in D_i:D_j\subseteq D_v\}$, the bound on
$l$ successive opportunities gives
\[
 p\ge z\bigl(1-(1-b)^l\bigr).
\]
In the case $b=p_j$ this is the first inequality in~\eqref{eq:nested}.
Moreover, for $H=(h_i-M_j)_+$ the conditional mean of $f(i)-T_j$
is at least $H/z$, since $f(i)-T_j\le0$ on the complementary event.
Applying~\eqref{auxiliary} under the same conditioning gives
\[
                       p\ge\frac{zbH}{z+bH}.
\]
The right hand side is increasing in both $z$ and $bH$.
For $\pi_j(D_j)$ we use the lower bound in~\eqref{eq:rates}.
If $D_j\subseteq D_i$, we may also use
$p\ge2t\Eb\sqrt C-t^2(2w_j-1)$ with the notation and the range of
$t$ in Section~\ref{slot}.

Now let $J=[l,i]$ be an interval of labels. We have
\[
 \sum_{x\in J}h_x\ge
 \sum_{x\in J}\left(x-q\,|[l-1]\setminus D_x|\right)
 +\sum_{y>i}\sum_{x\in J}\Pb[y\bef x].
\]
Indeed the comparisons within $J$ cancel in the sum, and each
earlier label outside $J$ precedes $x$ with probability at least
$c$, or with probability one for a predecessor. We may keep any
named later elements in the double sum. For a fixed $y$ let $m$
count the elements $x\in J$ with $D_y\subseteq D_x$. The contribution
of just these elements is at least
$\sum_{t=1}^m(1-(1-p_y)^t)$. To see this, order the $m$ elements
by their appearance in the extension. The probability that at least
$t$ of them precede $y$ is at most $(1-p_y)^t$ by~\eqref{aux-block}. Take the better of the
resulting sum and the sum of the individual lower bounds, retaining
separate estimates on the remaining elements.

For $l=1$ we have a further bound on the inner sum,
\begin{equation}\label{cr}
 \sum_{x=1}^i\Pb[y\bef x]\ge\Eb(i+1-f(y))_+\ge
 t(i+1/2-M_y)-t^2(w_y-1/2)-p_y/8,\qquad 0\le t\le1.
\end{equation}
Indeed, at most $f(y)-1$ of the first $i$ labels can precede $y$.
For the second inequality erase $y$ and put $R=J_y$. Sum the signed
excesses $i+1-T_y-j$ on the first $\lfloor tR\rfloor$ slots and add
the fraction $\theta=tR-\lfloor tR\rfloor$ of the next excess if
$\theta>0$. Dividing by $R$ gives
\[
 t(i+1/2-T_y)-t^2R/2-\theta(1-\theta)/(2R).
\]
This is a lower bound for the average of the positive parts. Now
use $\theta(1-\theta)\le1/4$ and take expectations, applying
\eqref{eq:early} and~\eqref{eq:wait}. Substituting $w_y=h_y-M_y$
in~\eqref{cr} leaves nonpositive coefficients of $h_y,M_y,p_y$,
so upper bounds on all three suffice.

To recover a lower bound on $h_i$ from a lower bound on the sum,
bound the first few summands individually from above. For each
remaining $h_j$ use $h_i$ minus a lower bound on the gap from $j$
to $i$, adding known gaps along the way. The same argument applies
when some of the labels through $i$ are unnamed, by using
\eqref{cr} for the named elements still to come and $0.6666$ as
the lower bound on successive gaps.

\subsection{Placing the remaining elements}\label{ss:placing}
We return to a fixed projection $T$ and use the notation
$B=T\setminus[r]$. Recall that $|B|\le4$. If $B=\varnothing$
there is nothing to do. Every $x\in B$ has label at most
$\lfloor H_x+1.69\rfloor$. Let $L$ be the largest of these bounds,
increased to $r$ if necessary. If $L<r+|B|$ we have a contradiction.
As before, we may adjoin a chain at the top to ensure that label
$L+1$ exists. In case \texttt{Q}, position $r+1$ is unavailable
to members of $B$, so we need $L\ge r+|B|+1$.

How can we apply the bounds for two consecutive heights without
specifying all the elements between two members of $T$?
Consider the word in positions $r,\ldots,L+1$ in the height order.
The first symbol is $r$ and each element of $B$ occurs once
before the last position. For every other position write $*u$,
where $u\in F_b$ is any element strictly below its occupant.
Such a $u$ always exists. If $u\in B$ it must already have
appeared. Repetitions of $*u$ are allowed and impose no comparison
between the corresponding elements. We retain the order within
each class of equal codes. For a named element we know its
predecessor set exactly, and for $*u$ we know at least the
predecessors $D_u\cup\{u\}$.

The routine \texttt{schedule} considers states $(i,J,x)$, where $x$
is the symbol at position $i$ and $J$ is the set of elements of $B$
already used strictly before $i$. We keep an upper bound on the height
at $i$. For a named $x$ whose predecessor set is one of the origins
in Lemma~\ref{shifted}, we keep two further quantities.
Let $z$ denote the element at position $i+1$.

First we bound
\[
                 h_z+\Eb(T_x-f(z))_+=M_x+K,
 \qquad K=\Eb(f(z)-T_x)_+.
\]
The excess over $h_z$ is zero if $z$ follows all of $D_x$. For a
greatest predecessor $u$ it is at most $qh_u$, by stopping at $z$
when $z\bef u$ and using deletion. If $u=1$ and $1,2$ are the only
minimal elements, then $\Pb[z\bef1]\le q^{l+1}$ when $z$ has $l$
guaranteed predecessors. Indeed, until $1$ appears its conditional
probability of coming next is at least $c$. For $D_x=\{1,2\}$ we
use this argument only when all other elements are above $1$,
so only $2$ can be missing and $qh_2$ suffices.

For the third quantity, suppose $h_z\le Z_0$ and $M_x\le V$.
Take the smaller of the preceding upper bound and
\[
                     Z_0+q\bigl(V-0.18(Z_0-V)_+\bigr)_+ .
\]
By Section~\ref{shift}, this improvement is valid in the inequalities
for \emph{earlier} heights. We keep the second quantity separately
because only the ordinary bound is justified in $c\mu_x\le K$.

Starting at the last position with all names used and upper bound
$L+1+1.69$, we work backwards. For each possible transition to a
retained suffix, apply the following rules.
\begin{itemize}
\item Intersect $[i-1.69,i+1.69]$ with the known height interval for
a named element. For $*u$ use also $h_u+w_u$ as a lower bound.
With $l$ guaranteed predecessors the height is at least
$1+c(i-1)+ql$, by counting earlier elements. We also have the
lower bound $h_r+0.6666(i-r)$.
\item Use the two neighboring gap bounds, with wait at least one
for an unnamed element. For the transition from $x$ to $*x$ the gap
is at least $w_x$. If the next symbol $y$ is named and its
predecessors are contained in the guaranteed predecessor set at
$x$, apply Lemma~\ref{save} with $m$ bounded below by the corresponding
guaranteed count, and Section~\ref{slot} with this same guaranteed
ideal. Here $x$ cannot be a predecessor of $y$, since $D_y\subseteq[b]$.
\item If the third quantity at $y$ is available, apply
Lemma~\ref{shifted} and its refinements to bound the height at $x$.
For example, if $D_y$ is empty or has a greatest element, with third
quantity $Z'$ and $M_y\le V$, $p_y\le A_y$, the upper bound is
\[
 0.67933Z'+0.32067V-0.0974-0.167m-m\pos{q-(m+1)A_y}/2 .
\]
Here we use the hypotheses on $x,y$ from Lemma~\ref{shifted}.
Whenever the second quantity at $x$ is available it must be at
least $M_x+c/p_x$.
\end{itemize}

We discard a transition only if the necessary intervals are
inconsistent. We take the maxima of the three quantities separately
over the remaining transitions. It follows by backwards induction
that every word arising from a poset survives, since taking separate
maxima can only weaken the restrictions at each step. We then take
extrema over all retained occurrences of each named element.
Besides improving the height intervals, the second quantity gives
a lower bound on $p_x$, and the third bounds the heights of all
earlier labels to which Lemma~\ref{shifted} applies. Including
suffixes that cannot be reached merely weakens these bounds.
The calculation is performed after the third and sixth interval passes.

\section{Exhaustion of the initial segments}\label{coverage}

\subsection{Extending a record}
We start with $2,3,4$ or $5$ elements in $F_0$. Indeed, a unique
minimal element would be isolated in the incomparability graph.
Suppose we are at stage $k$. We remove the element of label $k+1$
in the height order. All the other elements of $F_k$ remain
available. A newly available element has as its predecessor set
an ideal of $[k+1]$ containing $k+1$. We take every multiset of
such ideals for which the new frontier has size at most five, and
every choice of the next label from the old and new elements.
We sort the remaining codes as in Section~\ref{records}.

We discard a record containing six pairwise incomparable elements.
We also discard a nonempty new frontier all of whose members have
the whole prefix as predecessor set. In that case every remaining
element lies above the entire prefix and the incomparability graph
is disconnected.

There is one detail to check here. We have placed no lower bound on
the order of $P$ other than $n\ge4$. Thus we must allow for the
possibility that $k+1$ is the last element. This can occur only for
a one-element frontier. Before expanding such a record we examine
the whole candidate on $k+1$ elements, discarding it if $k+1<4$.
Otherwise we count its extensions as follows. Let $A(J)$ count
linear extensions of the ideal $J$ and $B'(J)$ those of its
complement. Both arrays are obtained by single-element deletions
starting at the respective empty sets. For $i<j$ the number of
extensions in which $j$ precedes $i$ is
\[
 \sum_{\substack{J\text{ ideal},\ i,j\notin J\\J+j\text{ ideal}}}
 A(J)B'(J+j),
\]
since $J$ is the set preceding $j$. A count greater than $q e(P)$
contradicts the prescribed height order.

\subsection{Exclusions}
In addition to the slot test of Section~\ref{aux-tail}, we apply
Lemma~\ref{split} at stage three. All elements of code $0,1,2,3,5$
are then named. Thus we can check the hypotheses and class sizes
in this lemma and the code of the fourth label without assuming
any further order of the remaining names.

There are two kinds of certificates. For a certificate of type
\texttt{P} with cut $b\le k$, the routine \texttt{coverage.py}
requires an exact match to the projection $[k+1]\cup F_b$.
A certificate of type \texttt{Q} applies one step later. At stage
$k\ge1$ it must match the parent $[k]\cup F_{k-1}$ exactly, and
we require $d_{k+1}\ge2^{k-1}$. This last condition says precisely
that $k\prec k+1$, as required in Section~\ref{tests}. We recover
the parent by deleting all codes that became available upon
removal of $k$ and sorting the remaining names.

\subsection{Checking a certificate}\label{ss:how-cert}
Each header gives the type \texttt{P} or \texttt{Q}, the predecessor
codes separated by commas, the cut $b$ and the known prefix length
$r$. In the certificate the indices of elements start at zero.
The ideals of the named poset are listed in increasing order of
their binary codes. Each header is followed by a tree in preorder.
An entry \texttt{S} gives an ideal index, an element and a threshold
in millionths. The two children impose, respectively, an upper and
a lower bound on the same $\pi_i(J)$ at this threshold. Equality
is allowed on both sides. An entry \texttt{E} requires inconsistent
intervals. At an entry \texttt{L} the verifier must exhibit a
nonnegative integer combination of the tests of Section~\ref{tests}.
The entry \texttt{W} in the decoded file denotes the same type of
leaf with the integer combination already supplied. Both require
the same check. A subtree whose intervals are already inconsistent
can be discarded.

For each ideal the number of its linear extensions is the sum of
the counts obtained by deleting one maximal element. The same
recursion counts inversions, occurrences of $f(i)=T_i+1$, rank sums
and sums of last predecessor ranks. For two missing elements the
default comparison uses the backwards recursion in test \texttt{I}.
An entry \texttt{r} specifies the alternative and its parameters.
In a rank test \texttt{t} specifies the corresponding improvement
of the residual rank. A negative value in place of a probability
upper bound specifies the interchange with the mark. Lower-case
entries of \texttt{M} and \texttt{B} specify endpoints for lower,
upper and mark inequalities. Test \texttt{C} records the chosen
subset of outgoing elements and the denominator.

The supplied endpoints are merely suggestions. They are adjusted
outwards if necessary to enclose the current intervals. In
\texttt{B} we choose an enclosing pair of bounds of the required
orientations. In \texttt{C} the upper probability and denominator
can only be increased. All constants are recomputed with the
resulting endpoints. For example, if a deletion increases a first
probability by at most a factor $m$, and the lower bound after
deletion is $L$ millionths, then the lower bound before deletion
is $\lfloor L/m\rfloor$ millionths. The probabilities themselves
need not lie on the grid.

The verifier accumulates lower bounds on the coefficients of $W_J$
and $\lambda_J$. We then eliminate the $W_J$ in increasing order
of the ideals using~\eqref{eq:stopped}. This preserves lower bounds
since every coefficient in the substitution is nonnegative.
A linear leaf passes precisely when the resulting lower bounds
are \emph{strictly positive} for every admissible $\lambda_I$.
Indeed the linear combination must be nonpositive, whereas
$\lambda_I\ge0$ and $\sum_I e(I)\lambda_I=1$.

All divisions for lower bounds after multiplication by the integer
weights are rounded down, including those with negative numerator.
For a nonnegative rank or wait, one can first round the multiplier
down and then substitute a possibly signed lower estimate. Similarly,
for a negative multiple of a vanguard probability we round the
multiplier towards minus infinity before substituting an upper
bound on the probability. In the comparison estimate, powers and
subtracted costs are rounded up at scale $10^{15}$. In test
\texttt{C}, for a node of weight $a$ and denominator $d$, we have
$aG_K\ge\lfloor a/d\rfloor dG_K$ since $G_K\ge0$. Only after this
rounding do we use the lower bound on $dG_K$, which may have
either sign. Signed arithmetic is checked for overflow, and any
overflow terminates the verification.

\subsection{Completion of the proof}
\begin{proof}[Proof of Theorem~\ref{connected}]
Table~\ref{tab:frontier} gives the counts in the exhaustive
calculation. The entries under \texttt{P} and \texttt{Q} count
records excluded by the corresponding certificates. The next two
columns count applications of Lemma~\ref{split} and the slot test.
All remaining records are expanded. Since distinct expansions can
give the same record, the final column counts distinct records only.

\begin{table}[htbp]
\centering
\caption{Exhaustion of the records by stage.}\label{tab:frontier}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$k$ & Incoming & \texttt{P} & \texttt{Q} & Lemma~\ref{split} & Slot & Expanded & Next\\
\midrule
0&4&0&0&0&0&4&24\\
1&24&4&0&0&0&20&232\\
2&232&143&0&0&0&89&1\,244\\
3&1\,244&798&0&71&0&375&6\,095\\
4&6\,095&5\,041&0&0&0&1\,054&19\,107\\
5&19\,107&16\,921&0&0&0&2\,186&46\,924\\
6&46\,924&44\,784&0&0&0&2\,140&39\,913\\
7&39\,913&39\,231&0&0&2&680&18\,949\\
8&18\,949&15\,658&3\,019&0&2&270&6\,765\\
9&6\,765&5\,909&846&0&0&10&237\\
10&237&229&8&0&0&0&0\\
\bottomrule
\end{tabular}
\end{table}

In all, $139\,494$ records occur and $72\,419$ distinct certificates
are used, since one projection can exclude several records.
There are $71$ applications of Lemma~\ref{split} and four of the
slot test. The only possible finite end requiring a separate check
has three elements, contrary to the hypothesis. At stage ten the
$237$ remaining records are excluded by $229$ direct and eight
conditional applications of the certificates.

Suppose now that $\delta(P)\le q$. The record of $P$ occurs in the
initial set. By construction, if it occurs at any stage,
then its actual stopped probabilities satisfy all the inequalities
of that record. Thus none of the exclusions applies, and unless the
poset has ended, its next record must occur at the next stage. We
have ruled out every finite end, and the last stage leaves no record
to extend. This contradiction proves the theorem.
\end{proof}

\section{The vanguard probability approach}\label{sec:vanguard}

We turn to the proof of Theorem~\ref{t:vanguard-probability}.
One might hope that given an antichain of size~$30$, we can
always find a balanced pair \emph{in this antichain}. This is
false even if we require every element of the antichain to be
minimal. Indeed, take the disjoint union of $30$ chains of lengths
$1,3,3^2,\ldots,3^{29}$, and consider their minimal elements.
For two chains of lengths $a>b$, the first element of the longer
chain precedes that of the shorter chain with probability
$a/(a+b)\geq 3/4$, as can be seen by taking a uniform shuffle
of the two chains. Thus none of the $\binom{30}{2}$ pairs is balanced.

It turns out that we need very little information about the
antichain. Once we have found an element $x$ in a $30$-element
antichain with $p_x\leq 1/30$, we can forget the other $29$ elements.

\subsection{The antichain inequality}
Recall from~\eqref{eq:early} that $p_x=e(P\setminus\{x\})/e(P)$.

\begin{prop}[{\rm Edelman--Hibi--Stanley~\cite{EHS89} and Stachowiak~\cite{Sta89a}}]\label{prop:anti}
For every antichain $A$ of every finite poset,
$\sum_{x\in A} p_x\leq 1$.
\end{prop}

\subsection{Two neighbors suffice}\label{ss:two}
We return to the notation of Section~\ref{sec:dist}. We need the
following estimate for the gaps on either side of an element of
small vanguard probability.

\begin{prop}[{\rm\defna{A large gap on either side}}]\label{prop:gap}
Suppose $\delta(P)\leq q$. If $p_i\leq1/30$, then
\[
             h_i-h_{i-1}>2.67\qquad\text{and}\qquad
             h_{i+1}-h_i>2.67\,.
\]
\end{prop}

To see why we use \emph{both} neighbors of $v_i$, note that
Theorem~\ref{geom:main} allows a single gap to be as large as
$1+2D_*\leq 4.27864$. On adding the two gaps, the height of
$v_i$ cancels and we are left with just two displacements.

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Let $p_i\leq 1/30$. For a comparable neighbor, the gap is at least
$w_i\geq 31/2$ by~\eqref{eq:wait}. The same holds at an artificial
endpoint. In the other case let $D$ be the difference of the two ranks,
with the rank of the point of smaller height subtracted from the other
one. There are two bounds on the atoms of~$D$. The first,
from~\eqref{tails}, is most useful near zero. The second, from
\eqref{eq:cap}, is the uniform bound $1/30$.

For integers $j,k\geq0$, summing the first $k$ tails gives
\[
  \Eb\pos{D-j}\ \geq\ \sum_{s=0}^{k-1}\Pb[D>j+s]
      \ \geq\ \sum_{s=0}^{k-1}(1-qr^j-s/30).
\]
Subtract $\Eb\pos{j-D}$ and add $j$. By~\eqref{tails},
\begin{equation}\label{eq:packed}
  d\ \geq\ j+k-\frac{k(k-1)}{60}-q(\ell+k)(1+1/\ell)^j\,.
\end{equation}
For fixed $j,k$ the right side is concave in~$\ell$, by expansion in
inverse powers. Starting at $1$, use the successive right endpoints
and the corresponding choices of $j,k$ in the following table.
\[
\begin{array}{c|rrrrrrr}
\toprule
 \ell_{\rm right}&12.989&16.711&17.707&18.175&19.344&22.021&23\\
 j&0&8&10&11&12&15&22\\
 k&21&14&13&12&12&9&6\\
\bottomrule
\end{array}
\]
Direct substitution at both ends of each interval gives a value
strictly larger than $2.67$. For $\ell\geq23$ use
$d\geq0.49+0.0986\ell\geq2.7578$ from~\eqref{eq:input}.
Applying the argument on each side proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:vanguard-probability}]
Suppose that $w(P)\geq30$ and $\delta(P)\leq q$. By
Proposition~\ref{prop:anti}, some element $v_i$ of a $30$-element
antichain satisfies $p_i\leq 1/30$. Combining
Proposition~\ref{prop:gap} and Theorem~\ref{geom:main}, we obtain
\[
 5.34\ <\ h_{i+1}-h_{i-1}\ \leq\ 2+2D_*\ \leq\ 5.27864\,,
\]
a contradiction. This also covers $i=1,n$, since the displacements
at the two artificial endpoints are zero.
\end{proof}

We used the width assumption only to find an element with
$p_i\leq 1/30$. Thus the same argument gives the following corollary.
\begin{cor}\label{cor:vanguard}
If $\delta(P)\leq q$, then $p_x>1/30$ for every $x\in X$.
\end{cor}

The assumption on $\delta(P)$ is essential here. Indeed, take
a chain of length $2k$ together with an isolated element~$x$.
The $j$-th element of the chain has height $j+j/(2k+1)$, while
$h_x=k+1$. Thus
\[
 D_*=\frac{k}{2k+1}<\frac12\,,\qquad p_x=\frac1{2k+1}\,.
\]
In particular, an upper bound on $D_*$ alone, even one as small
as $1/2$, does not suffice.

\section{Computer verification}\label{sec:verify}

There are two computations in the proof. The first gives the three
bounds in~\eqref{eq:passes}. The second excludes the initial segments
in Table~\ref{tab:frontier}. We give the details of how to reproduce
them, since the nature of the two computations is quite different.

The two Python files used in the computer verification,
\texttt{verify-width-30.py} and \texttt{verify-width-5.py},
are available on the second author's webpage at
\begin{center}
	\url{https://sites.math.rutgers.edu/~sc2518/python/}
\end{center}
Each file contains its own source code and all its numerical inputs.
Both can be run offline using a 64-bit installation
of Python~3.10 or later with assertions enabled and either PowerShell~7.4
or later on .NET~8 or later, or the .NET SDK~8 or later. No additional
Python packages are needed. The commands are
\begin{center}
\begin{tabular}{@{}l@{}}
\texttt{python3 verify-width-30.py}\\
\texttt{python3 verify-width-5.py -j 8}
\end{tabular}
\end{center}
The number $8$ in the second command is the number of worker threads
and may be changed. For this computation allow at least $1.5$~GiB
of temporary space. The Python installation must include \texttt{lzma}.

\subsection{The displacement bound}
The short numerical inequalities in Sections~\ref{sec:dist}--\ref{displacement}
and~\ref{sec:vanguard} are checked by rational arithmetic. For example, to bound $e^x$
from above for $0\leq x\leq 6$, we add
$x^{37}/(37!(1-x/38))$ to the Taylor sum through degree $36$.
For the recurrence, distances and probabilities are expressed in
millionths, their products in units of $10^{-12}$ and the sums in
units of $10^{-5}$. The program constructs the grids and recomputes
all three maxima. The option \texttt{-{}-trace} prints the running
maxima. The first computation may also be run with
\texttt{-{}-runtime cpp} using a C++20 compiler with support for
checking undefined behavior. The option \texttt{-{}-constants}
alone omits the recurrence.

\subsection{The initial segments}
The second file contains three groups of trees. Their names merely
distinguish the groups. In particular, the same tests are applied
to all three. The numbers of trees, linear leaves, interval
contradictions and coefficient inequalities are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Group & Trees & Linear leaves & Contradictions & Coefficients\\
\midrule
Opening & $49\,766$ & $783\,386$ & $17\,223$ & $64\,966\,804$\\
Joint & $8\,816$ & $199\,356$ & $482$ & $17\,390\,408$\\
Exclusive & $13\,837$ & $324\,685$ & $1\,076$ & $30\,890\,544$\\
\midrule
Total & $72\,419$ & $1\,307\,427$ & $18\,781$ & $113\,247\,756$\\
\bottomrule
\end{tabular}
\end{center}

To inspect the individual files, use
\texttt{python3 verify-width-5.py -{}-extract DIR}, where
\texttt{DIR} is a new directory. The verification uses the same files
in a temporary directory. The program first checks the hashes of the
six compressed inputs against \texttt{inputs.json}.
The files \texttt{constants.py} and \texttt{scalars.py} check the
scalar inequalities by rational arithmetic. For logarithms we use
the expansion of $\log x$ in odd powers of $(x-1)/(x+1)$, bounding
the remainder by a geometric series.
The routine \texttt{rank} in \texttt{Verifier.cs} also checks the
two bounds $1.78424$ and $1.68869$ from a separate calculation for
width at most five. These additional checks are redundant here, since
we proved the stronger estimate in Proposition~\ref{rank}.

\subsection{Reconstructing an integer certificate}
It would be rather wasteful to store an integer linear combination
for every leaf. In most cases we store only a list of candidate tests.
The tests occurring in a tree are recorded in a common dictionary,
and each leaf specifies which of them to use. For the exceptional
leaves we store the integer combinations themselves.
The routine in \texttt{decode.py} restores these lists and combinations.
The main program checks the resulting hash against \texttt{inputs.json}.

Let $v_{I\ell}$ be the coefficient of $\lambda_I$ in test $\ell$
divided by $e(I)$, after a positive rescaling of each column.
To see how one searches for a certificate, consider the linear program
\[
 \max\sum_\ell y_\ell,\qquad
 y_\ell\geq 0,\qquad
 \sum_\ell (1-v_{I\ell})y_\ell\leq 1
 \quad\text{for every admissible }I.
\]
Indeed, if the sum is greater than one, then
$\sum_\ell v_{I\ell}y_\ell>0$ for every such $I$.
The routine \texttt{reconstruct} may also propose further tests using
the current dual variables. It reverses the rescaling and rounds the
proposed multipliers to integers. This is the only use of floating-point
arithmetic in the search for these combinations. No assertion about
the optimum of the linear program is needed.

For both kinds of input, the routine \texttt{accept} starts with
fresh arrays and checks the proposed integer combination by the
procedure in Section~\ref{coverage}. A failure to find a certificate
leaves the case open. Only after every tree passes this check are its
headers used in \texttt{coverage.py}. The latter program starts with
the empty initial segment and constructs every row of
Table~\ref{tab:frontier}. It requires every header to be used and
the last set of continuations to be empty. A successful run ends with
\begin{center}
\small\texttt{Coverage complete. No retained or unclassified cases.}
\end{center}
The options \texttt{-{}-sample} and \texttt{-{}-check-inputs} are for
diagnostic purposes only. Neither verifies Theorem~\ref{connected}.

\end{document}